\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\IfFileExists{newtxtext.sty}{%
  \IfFileExists{newtxmath.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}%
}{\usepackage{txfonts}}
\usepackage{mathrsfs}
\DeclareFontFamily{U}{rsfs}{\skewchar\font127}
\DeclareFontShape{U}{rsfs}{m}{n}{<-6.5>rsfs5 <6.5-8.5>rsfs7 <8.5->rsfs10}{}
\usepackage{microtype,enumitem,booktabs}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{fancyhdr,tikz,needspace}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{182F45}
\definecolor{link}{HTML}{145855}
\usepackage[unicode,colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdftitle={Relative periods and intersection formulas for flat surfaces},pdfauthor={Chengdong Zhao}]{hyperref}
\renewcommand{\subsectionmark}[1]{}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\cA}{c_{\mathrm{area}}}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\DD}{\mathcal D}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ud}{\,\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\ddc}{\dd\dd^{c}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\cO}{\mathcal O}
\newcommand{\Xbar}{\overline X}
\newcommand{\CC}{\mathbb C}
\newcommand{\Ecal}{\mathcal E}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\ol}{\overline}
\newcommand{\Hod}{\mathrm{Hdg}}
\newcommand{\proj}{\mathbb P}
\newcommand{\hC}{\widehat C}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\dM}{\mathrm d M}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\pair}[1]{\langle #1\rangle_B}
\newcommand{\trform}{\beta_{\rm tr}}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Mb}{\overline{\mathcal M}}
\newcommand{\HH}{\mathcal H}
\newcommand{\N}{\mathcal N}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\M}{\overline{\mathcal M}}
\newcommand{\cT}{\mathcal T}
\newcommand{\irr}{\mathrm{irr}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\pic}{\operatorname{Pic}}

\title{\vspace{-11mm}\bfseries Relative periods and intersection formulas\\[2pt]for flat surfaces}
\author{Promoted by Chengdong Zhao\\[1pt]\small Generated by GPT-6.3 Astra}
\date{\vspace{-5mm}}
\begin{document}
\maketitle
\vspace{-5mm}

\begin{abstract}
For each labelled component of a primitive quadratic stratum
we prove the intersection formulas of Chen, M\"oller and Sauvaget
for the Lyapunov sum on the base curve and the area Siegel--Veech
constant. We obtain the conjectured volume coefficient for
Gaussian integral periods on anti-invariant relative cycles and
compute the change of lattice for all relative cycles.
On the compactification of marked orientation covers we compute
the cohomology class of the form transverse to the Teichm\"uller
disks. The proof uses cancellation in a determinant of relative
period forms at toric rank one and a rank bound for flows on
the dual graph at vertical divisors.

On a full orientation-cover locus with a positive even zero
and no ordinary marks downstairs, one lift of each even zero
gives both dynamical formulas upstairs. For the orientation
covers of $\QQ_2(2,2)$ we exhibit a sublocus with one relative
direction on which every admissible single endpoint fails.
In each genus $g\ge3$ we construct elliptic double covers on which
every such endpoint overestimates the Lyapunov sum by $(g-2)/4$.
This disproves Conjecture~4.3 of Chen, M\"oller and Sauvaget.
For branch values $a_i z+t_i$ with integral slopes not all equal
and torsion translations, the cotangent class at $Nz$ on the
auxiliary curve $(E,0,Nz)$ recovers both invariants on a common
correspondence for sufficiently divisible $N$.
\end{abstract}

\section{Introduction}

A zero of even order of a quadratic differential has two lifts
to the orientation cover. The period between them can vary
while the absolute periods stay fixed. In the intersection
formulas conjectured by Chen, M\"oller and Sauvaget
\cite[Conjectures~1.1 and~1.9]{CMS}, the cotangent class at
the zero accounts for this relative direction.

On a locus of Abelian differentials one can often take relative
coordinates by integrating along paths from a common reference
zero to other zeros. Chen, M\"oller and Sauvaget propose using
the cotangent classes at the chosen endpoints in the formulas
for the Lyapunov sum and the area Siegel--Veech constant
\cite[Conjecture~4.3]{CMS}. On the full orientation-cover locus
the involution supplies pairs of lifts. On a smaller locus
several pairs may move together. A single path can then detect
the entire relative motion even though its endpoint misses
some of the collisions that occur at the boundary.

For example, let $(E;u,v)$ vary over a connected full level-four
modular curve, with $u,v$ a basis of $E[4]$. Each double cover
branched at $0,u,z,z+v$ has genus three. As $z$ varies, the
four collision parameters are $0,u,-v,u-v$. Each zero sees
just two of them. The Lyapunov sum is $7/4$, while the
intersection ratio at every zero is $2$. This discrepancy
involves no choice of boundary class.

The parameter space matters here. On a fixed framed elliptic
curve the four square roots of the branch line bundle are
disjoint sections $R=z+\rho$, with $2\rho=u+v$. As the framed
elliptic curve varies, the action of $\Gamma(4)$ on these halves
in $E[8]$ puts all four roots in one orbit
(Lemma~\ref{transitive}). This allows us to compute the
two numbers by averaging over the roots.

\subsection{Quadratic strata}

Let $B$ be a connected component of the projectivization of a
stratum $\QQ_g(d)$ of nonzero quadratic differentials which are
not squares of Abelian differentials. We label the singularities
and allow labelled ordinary points. The pointed curve is stable.
Write
\[
 d=(2m_1,\ldots,2m_r,n_1-2,\ldots,n_s-2),\qquad
 m_i\in\Z_{\ge0},\quad n_j\in 2\Z_{\ge0}+1,
\]
where $\sum d_i=4g-4$. Thus $s$ counts all odd orders, including
simple poles, and $r$ includes the marks of order zero. Put
\[
 a=2g-2+s,\qquad D=a+r,\qquad \Psi=\psi_1\cdots\psi_r .
\]
The anti-invariant absolute cohomology of the orientation cover
has real dimension $a$, an even integer at least two. The affine
stratum has complex dimension $D$.

Take the incidence closure $\bar B$ in the projective bundle of
stable quadratic differentials with at most simple poles at the
marks. Twisting by all the marks gives a vector bundle by
duality and stability. At marks of nonnegative order the pole
coefficients vanish on the closure by continuity.
Write $\zeta=c_1(\cO(1))$ for the class dual to the line of
quadratic differentials. The cotangent classes $\psi_i$, the
first Hodge class $\lambda^+$ and the full boundary class $\delta_C$ of the base curve $C$
come from $\ol{\mathcal M}_{g,r+s}$. Our intersections include
stack multiplicities. For a divisor class $\gamma$ put
\[
   \pair{\gamma}=\int_{\bar B}\zeta^{a-2}\Psi\,\gamma .
\]

When all orders are odd, $\Psi=1$. Chen, M\"oller and Sauvaget
proved the volume formula in this case and the two dynamical
formulas for principal strata \cite[Theorems~1.2 and~1.6]{CMS}.
Nguyen \cite[Theorem~1.3]{Ng} obtained a volume formula for
absolutely rigid linear subvarieties. For an even zero the
top power of the differential class alone can vanish, as
one sees already on the sphere \cite[Lemma~5.4 and
Theorem~6.1]{NgS}. In Section~\ref{sec:a4} we compute the
nonzero intersection obtained by inserting the cotangent class.
See also Chen and Mullane \cite[Problem~3.9]{CM} for the volume
question.
Costantini, M\"oller and Schwab \cite[Proposition~1.6]{CMSL}
verified the conjectural volume formula by intersection
calculations through projective dimension six.
For general cone angles, see Sauvaget
\cite[Section~1.7, Conjecture~1.11]{SauAngles}.
In our quadratic case the normalized angle $1+d_i/2$ is
integral precisely at the markings contributing to $\Psi$.
We compare only the insertions. In \cite[(20)]{SauAngles} the
printed product runs from $m+1$ to $n$, although the first $m$
angles are integral. With the exponent of $\xi$ printed there,
codimension requires $m$ cotangent factors. We use those at
the first $m$ marks, in line with the single insertion in
\cite[(22)]{SauAngles}. We specify the period lattice below.

We take $2D$ times the measure of the cone up to area $1/2$
downstairs, with orbifold weights. On the orientation cover $\hC$
let $\widehat\Sigma$ consist of all lifts of the marked points.
Put $\Gamma_{\rm rel}=H_1(\hC,\widehat\Sigma;\Z)$ and
$\Gamma_{\rm rel}^-=\ker(1+\iota_*)$ for the deck involution
$\iota$. In each row we normalize Lebesgue measure so that the indicated
lattice has covolume one.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Cycles with periods in $\Z[\ii]$ & Period lattice & Volume\\
\midrule
$\Gamma_{\rm rel}^-$ & $\Lambda_{\rm per}$ & $\Vol$\\
$\Gamma_{\rm rel}$ & $\Lambda_{\rm all}=2\Lambda_{\rm per}$ & $\Vol_{\rm all}$\\
\bottomrule
\end{tabular}
\end{center}
\begin{theorem}\label{main}
For each labelled component,
\begin{equation}\label{cms}
 \Vol=\frac{2^{r-s+3}(2\pi\ii)^a}{(D-1)!}\,\pair{\zeta},
 \qquad \Vol_{\rm all}=4^{-D}\Vol .
\end{equation}
\end{theorem}

The first formula gives the numerical coefficient of
\cite[Conjecture~1.1]{CMS}. It is the coefficient obtained from
the explicit density of equation~(20) of that article in
the case $r=0$. With all marked lifts retained, the relative
cohomology lattice in the published equation~(15) gives the
second volume. Section~\ref{sec:conventions} compares
these conventions. For instance, $\QQ_0(-1^4)$ has volumes
$2\pi^2$ and $\pi^2/8$, respectively.

Rescaling the measure by a constant leaves the two dynamical
invariants unchanged. Let $L^+$ denote the sum of the $g$
nonnegative Lyapunov exponents on the cohomology of the base
curve for Masur--Veech probability. Set $L^+=0$ for $g=0$.
We use the unit-area convention of Eskin, Kontsevich and Zorich
\cite{EKZ} for the area Siegel--Veech constant $\cA$.
\begin{theorem}\label{dynamics}
On the same component,
\begin{equation}\label{ratios}
 L^+=-2\,\frac{\pair{\lambda^+}}{\pair{\zeta}},
 \qquad
 \cA=-\frac{1}{2\pi^2}\,\frac{\pair{\delta_C}}{\pair{\zeta}} .
\end{equation}
\end{theorem}

On a union of components of one signature we sum the pairings
before taking the ratios. By Theorem~\ref{main} this gives the
volume-weighted means, hence the two identities of
\cite[Conjecture~1.9]{CMS}.

The first interaction between relative periods occurs with two
even zeros. For each zero the difference of its lifts defines
an Abel--Jacobi section. Let $Q_{ij}$ be the two-form obtained
by pairing the motions of sections $i$ and $j$. Up to a constant,
the relative factor in our integral is
\[
                       Q_{11}Q_{22}-Q_{12}^2 .
\]
The minus sign comes from interchanging two one-forms in a
symplectic average. The same sign matters a second time at the
boundary, where an individual product can give a nonzero
local cutoff integral.

For $r$ markings of even order the average gives $\det Q$. On the space
of marked covers let $\xi$ be the first Chern class of the dual
of the line of one-forms, so that $\zeta=2\xi$ after pullback.
We compare the class of the extended determinant with the
determinant of the classes of its entries. For the volume the
pairing contains $\xi^{a-1}$. This power vanishes on boundary
strata of positive anti-invariant toric rank. For the Hodge
integral one factor of $\xi$ is replaced by $\lambda^+$, and
we must still treat rank-one degenerations. The alternating
terms of the determinant cancel the resulting boundary integral
in Section~\ref{sec:jump}. At higher toric rank the power
$\xi^{a-2}$ already kills the discrepancy.

The remaining terms involve vertical divisors. A rank bound for
the flows on the dual graph limits the powers of the normal
classes. Before we insert a test divisor, the highest level
falls short of its dimension by at least two, while the whole
product falls short by just one. Some lower level must therefore
carry a product of degree greater than its dimension.

This argument determines the transverse class itself.
Kontsevich and Zorich \cite[Section~7]{KZ97pre} described the
form transverse to the Teichm\"uller disks and discussed
the rationality of its class on Abelian strata.
For eigenforms in genus two, Bainbridge
\cite[Theorem~8.1 and Sections~8--10]{BainF}
extended the measured foliation as a closed current and
studied its intersections with closed leaves and boundary curves.
We consider the quadratic analogue. On our marked compactification the
extended form represents a rational multiple of $\xi^{a-2}\Psi$.
Corollary~\ref{transverse} gives the multiple and the normalization
for probability measure. By Corollary~\ref{positive}, the probability
class pairs nonnegatively with every effective divisor on this
model, and pairs to zero with every vertical divisor.

\subsection{Relative paths}

Let $\N$ be an affine invariant submanifold of Abelian
differentials on a curve $Y$ with labelled zeros. Projection
of its tangent space to absolute periods has image of complex
dimension $a$ and kernel of complex dimension $r$. For a full
orientation-cover locus without ordinary markings downstairs
these agree with the previous dimensions. Indeed the absolute
image is the complexification of the real anti-invariant space.
Forgetting a pair over an ordinary marking would remove one
relative direction.

When using the stable source curve we assume that its
marked type is stable. For the orientation cover of
$\QQ_0(-1^4)$ the unmarked source has genus one, so we keep
a regular ramification point if a stable source is needed.

Write $S$ for the closure of $\PP\N$ in the incidence variety
compactification. On $S$ put $h=-\xi$, where $\xi=c_1(\cO(1))$
is the first Chern class of the dual of the line of one-forms.
Thus $\zeta=2\xi=-2h$ on the orientation-cover correspondence.
Let $\lambda_Y$ be the
first Chern class of the full Hodge bundle and $\delta_Y$
the total nodal class of the stable marked source. A node
with equation $xy=t^m$ contributes order $m$. We return to
other boundary conventions in Section~\ref{sec:alt}.

Denote the sum of the nonnegative Lyapunov exponents by $L$,
and set $K=4\pi^2\cA$ for the area-one source. For a class
$A$ of codimension $r$ put
\begin{equation}\label{source}
 I_A(\gamma)=\int_S h^{a-2}A\gamma,\qquad
 K[A]=\frac{I_A(\delta_Y)}{I_A(h)},\qquad
 L[A]=\frac{I_A(\lambda_Y)}{I_A(h)}
\end{equation}
when $I_A(h)\ne0$.
The convention $h=-\xi$ absorbs the signs in
\cite[(38) and (39)]{CMS}. There $A$ is the product of the
cotangent classes at the $r$ endpoints other than the reference
zero. The paths are required to give a basis of the dual of the
relative kernel. With the endpoints fixed, changing a path
adds an absolute period and leaves both its restriction to
the kernel and the cotangent class unchanged.

For full Abelian strata, Chen, M\"oller, Sauvaget and Zagier
\cite[Theorem~1.4, (8)]{CMSZ} express the area constant using
the nonseparating boundary. Van Ittersum and Sauvaget
\cite[Theorem~3.2, published version]{vIS} give the componentwise
version.
In Section~\ref{sec:orientation} we explain why the total
boundary gives the same pairing there and how the Hodge formula
follows.

When $r=0$ there is no choice of endpoints. Chen, Goujard and
M\"oller \cite[Theorem~1.1 and Corollary~1.2]{CGM} proved both
formulas for affine invariant submanifolds in this case.
For the Gothic locus, Chen \cite{ChenGothic} had computed the
intersections and compared the Lyapunov sum with numerical
data. The area formula for this locus follows in
\cite[Corollary~1.3]{CGM}. For the questions in positive
relative dimension see Chen and Mullane
\cite[Problems~3.11 and~3.12]{CM}.

Theorems~\ref{main} and~\ref{dynamics} give a choice of
endpoints for full orientation-cover loci. Suppose that there
are no ordinary markings downstairs and at least one positive
even zero. Choose one lift of each even zero. By
Corollary~\ref{adapted} one can choose a common reference zero
so that the paths to these lifts give integral coordinates on
the saturated relative lattice. Both ratios are correct.
The Lyapunov sum upstairs now includes both eigenspaces.

For the orientation covers of $\QQ_2(2,2)$ the true pair
$(K,L)$ is $(18,2)$. Two integral bases using different
endpoints give $(18,2)$ and $(28,3)$
(Section~\ref{sec:bridges}). One choice still works. The
following examples have just one relative direction, and
every admissible choice fails.
\par\Needspace{8\baselineskip}
\begin{theorem}\label{counter}
For every $g\ge3$ there is a connected affine invariant
submanifold of $\HH_g(1^{2g-2})$ with $(a,r)=(2,1)$ on which
\[
 \begin{array}{c|cc}
   &K&L\\ \hline
 \text{affine probability}&15&(g+4)/4\\
 \text{intersection ratios at any zero}&15+2(g-2)&(g+1)/2
 \end{array}
\]
All denominators are nonzero. Every zero can be used as an
endpoint with a suitable reference zero, even if the path is
required to give a primitive integral coordinate.
\end{theorem}

The error in the Hodge ratio is $(g-2)/4$. This alone disproves
\cite[Conjecture~4.3]{CMS}, independently of the interpretation
of the boundary class in the area formula. Even a linear
combination of the cotangent classes at the zeros gives the
same erroneous pair whenever the denominator is nonzero.

Here is the count behind the error. There are two groups of
$g-1$ branch values, one fixed and one moving. We choose
the translations so that the four roots defining the double
covers lie in one monodromy orbit. After averaging over the
roots, each collision section enters the Hodge class with
coefficient $1/4$. A single endpoint sees $g-1$ of the
$(g-1)^2$ sections. The missed sections account for the entire
error, as we show just after \eqref{flat}.

\subsection{The boundary contribution}

For zeros of orders $\mu=(k_1,\ldots,k_n)$ upstairs, put
\[
 \kappa_\mu=\sum_i\frac{k_i(k_i+2)}{k_i+1},\qquad
 \mathcal D_\mu=12\lambda_Y-\delta_Y-\kappa_\mu h .
\]
For the measures considered below, the relation of Eskin,
Kontsevich and Zorich
\cite[Theorem~1]{EKZ} gives $12L-K=\kappa_\mu$. Thus
\begin{equation}\label{diagnostic}
 12\big(L[A]-L\big)-\big(K[A]-K\big)
                   =\frac{I_A(\mathcal D_\mu)}{I_A(h)} .
\end{equation}
The right side tests a single linear combination of the two
errors. On the multi-scale compactification $\mathcal D_\mu$
is a sum of vertical classes \cite[Proposition~6.3]{CCM}.
For the insertion in Corollary~\ref{adapted} each vertical
divisor on the marked cover model pairs to zero. For any
endpoint in Theorem~\ref{counter} the right side is $g-2$.
We will compute it by counting the collisions missed by that
endpoint.

Consider double covers of a varying elliptic curve $E$ with
branch values
\begin{equation}\label{points}
               P_i(z)=a_i z+t_i,\qquad 1\le i\le b,\qquad b=2g-2,
\end{equation}
where $z$ varies on $E$, the integers $a_i$ are not all equal
and the $t_i$ are torsion sections. Equal slopes must have
distinct translations. We exclude collisions on the open
locus and pull the differential back from $E$. The formulas
hold on each connected component of the covering data. When
the four square roots of the branch line bundle form a single
monodromy orbit, integration on that component already takes
the normalized trace over them.

Choose a full level $N$ divisible enough to split the torsion
data, the halves of $\sum_i t_i$ and all collision parameters
as in Section~\ref{sec:family}. The auxiliary pointed curve
$(E,0,Nz)$ defines a map $\varphi_N$ to $\M_{1,2}$ on the
normalized common graph $\mathcal G_N$ over the chosen space of
square roots described in
Section~\ref{sec:collision}. On this correspondence set
\begin{equation}\label{theta}
                 \Theta_N=\varphi_N^*\psi_2 .
\end{equation}
We use \eqref{source} there with all source classes pulled
back. For insertions from $S$ the projection formula preserves
both ratios.

Write $\cT_i$ for the collision parameters involving the $i$th
branch value, $D_t$ for the section $z=t$, and
$H_U=h_E+\sum_{t\in U}D_t$ on the elliptic surface, where
$h_E$ is the elliptic Hodge class. With pullbacks to the
correspondence understood, the three cotangent classes are
\[
 \begin{array}{ll}
 \text{zero on the source} & 2\psi_i^Y=H_{\cT_i},\\
 \text{original branch value on }E & \psi_i^E=H_{\cT_i},\\
 \text{second mark on }(E,0,Nz) & \Theta_N=H_{E[N]} .
 \end{array}
\]
Thus the first two give identical ratios. The last one
samples a full grid of torsion points. We use it on the
correspondence, without assuming that it descends to $S$.
\par\Needspace{7\baselineskip}
\begin{theorem}\label{correction}
For every family \eqref{points} and every connected component
as above, the class \eqref{theta} satisfies
\[
                K[\Theta_N]=K,\qquad L[\Theta_N]=L .
\]
\end{theorem}

The distinction between the source and the target matters
in the Hurwitz space example cited after
\cite[Conjecture~4.3]{CMS}. Chen, M\"oller and Zagier use
cotangent classes at branch values on the pointed elliptic
target \cite[proof of Theorem~4.2, Theorem~4.3 and the
paragraph following it]{CMZ}. When the slopes in \eqref{points}
are zero and one, composition with multiplication by $N$
puts the branch values over $0$ and $Nz$ on the open set
where $Nz\ne0$, giving precisely
the target class \eqref{theta}. For other slopes $Nz$ need
not be a branch value of the composite map.

A source cotangent class records the collisions involving
its own mark. The class $\Theta_N$ records all collision
parameters and also samples the monodromy of cylinders at
the cusps. The calculation in Section~\ref{sec:cusp} separates
these effects in Proposition~\ref{test}.
In Theorem~\ref{counter} it suffices to include each collision
parameter once. In general the right side of \eqref{diagnostic}
can vanish while both ratios are wrong. In Section~\ref{sec:single} we give
two genus-three loci with the same matrix of pairwise
intersections of $\xi,\lambda_Y,\delta_Y,\psi_1,\ldots,\psi_4$.
For the two loci of Theorem~\ref{tworoots} the insertion
using all collision parameters gives $(15,7/4)$ in both cases.
The actual pairs are
\[
              (123/8,57/32)\qquad\text{and}\qquad(117/8,55/32).
\]
For each positive integer $d$, Proposition~\ref{many} gives
$d$ distinct pairs with a common intersection matrix.
For the four branch values $0,U,z,z+W$ with $U,W,U+W,U-W$
nonzero torsion points, we find the sharp bounds
$14\le K\le78/5$ and determine all cases of equality
(Proposition~\ref{bounds}).

The passage to the full orientation cover in
Section~\ref{sec:orientation} uses the vanishing of vertical
intersections in Section~\ref{sec:boundary}.
For the counterexample one can pass from \eqref{source} to
Lemma~\ref{double} and then read Section~\ref{sec:family}
through the proof of Theorem~\ref{counter}. The argument uses
neither the analytic extension for quadratic strata nor the
general nodal formula for a single root. We use real cohomology throughout unless a lattice or
another coefficient field is specified.

\section{Relative periods and the volume form}\label{sec:forms}

On the orientation cover a path between the two lifts of an even
zero gives both a relative period and a point of the Jacobian.
The integral cycles determine the normalization of the volume.
The motion of the Jacobian points gives a symmetric matrix of
two-forms whose determinant enters the volume and Lyapunov integrals.

\subsection{The marked orientation cover}

Write $\pi:\hC\to C$ for the connected double cover on which $\pi^*q=\omega^2$, and
$\iota$ for its involution. For the canonical cover and its
construction in families see \cite[Section~2.1]{BCGGMk}.
Above an odd order the cover is ramified. Above an even order we label the two points $P_i^+,P_i^-$. The set
$\widehat\Sigma$ of marked lifts includes the ramification points over simple poles and both lifts of
each ordinary marking. A fixed lift adds no anti-invariant direction,
but it can affect integrality on all relative cycles.
Riemann--Hurwitz gives $\hat g=2g-1+s/2$. Thus the absolute minus
space has real dimension $2(\hat g-g)=a$ and its complexification
has complex dimension $a$. It contains the independent classes
of $\omega$ and $\bar\omega$. The relative sequence adds one
dimension for each pair of lifts.

We retain the ordering of the lifts and the involution. Write $X$ for the
space of such projective covers over $B$, taking all components. Its generic
stack degree is $d_X=2^{r-1}$ by \cite[Lemma~7.2]{CMSL}. The degree $2^r$ quoted in \cite[p.~1743]{CMS}
counts the choices of labels before we divide by the simultaneous
deck action. For $r>0$ this involution acts freely on the choices. For
$r=0$ it contributes a stabilizer of order two, as noted
in \cite[p.~1743]{CMS}. This quotient also computes the degree
over an object with extra automorphisms, since the fiber fixes
the identification with that object.

Let $\mathcal A$ be the smooth proper stack of projectivized
multi-scale Abelian differentials of the resulting type, with
all markings labelled. We use $\proj\Xi$ with its finite chart
groups, as in \cite[Theorems~1.2--1.3]{BCGGM}. Let $\Xbar$ be the
normalization of the closure of the marked canonical-cover locus
in $\mathcal A$. This is the construction of
\cite[Sections~3.5 and~7.1]{CMSL}. We spell out its local form
when horizontal nodes and several levels occur together.
Proposition~3.2 of that article treats graphs without horizontal
nodes. The opening of its Section~7.1 describes the identification
of the horizontal parameters on canonical covers.

For general linear subvarieties the local equations can involve
several horizontal nodes \cite[Theorem~1.6 and Corollary~1.8]{BDG}.
Here we can use the involution to describe the branches separately.

\begin{lemma}\label{mixed}
The normalization $\Xbar$ is smooth. Before the finite quotient
its reduced boundary has normal crossings, with one parameter
for each level passage and one for each orbit of horizontal nodes.
Each ambient boundary coordinate restricts with order one.
For two exchanged horizontal nodes the product of their two
coordinates restricts with order two. These assertions hold
also when both kinds of nodes occur.
\end{lemma}

\begin{proof}
We first identify the normalization by retaining the involution.
The local coordinates will then follow from its normal action.

\smallskip\noindent\emph{The branch with its involution.}
Let the generator $\epsilon$ of $C_2$ act by the permutation
$\sigma$ exchanging the two labels in each ordered pair. All other
labels are fixed. Consider the stack of pairs
\[
 (x,\phi),\qquad x\in\mathcal A,\qquad
 \phi:x\xrightarrow{\sim}\sigma x,\qquad
                  (\sigma\phi)\circ\phi=1 .
\]
To construct it, put $\mathcal A_\sigma=[\mathcal A/C_2]$. In the
unrigidified order-two inertia of $\mathcal A_\sigma$ take the open and closed part
whose automorphism maps to $\epsilon$ under $\mathcal A_\sigma\to BC_2$.
Pull this part back along the finite \'etale torsor
$\mathcal A\to\mathcal A_\sigma$. Fixing the lift $x$ gives exactly
the isomorphism $\phi$ above. We retain the automorphisms of
the pair. This construction also applies when $r=0$, in which
case the action on the labels is trivial.

The stack of pairs is smooth by
\cite[Propositions~3.1.2--3.1.3 and Corollary~3.1.4]{AGV}
and \'etale base change. The map to $\mathcal A$ is representable,
finite and unramified, since the inertia map is a base change
of the finite unramified diagonal of $\mathcal A_\sigma$.
More explicitly, choose
a smooth local chart $U$ with the action of the stabilizer
$G$ of the image of $x$ in $\mathcal A_\sigma$. The choice of $\phi$
gives an element $\tau\in G$ of order two mapping to $\epsilon$.
The stabilizer of $x$ in $\mathcal A$ is
$G_x=\ker(G\to C_2)$. The local model at the pair is
\[
                  [U^\tau/C_{G_x}(\tau)] .
\]
Here $C_{G_x}(\tau)$ consists of the elements of $G_x$ that
commute with $\tau$. After base change to a chart of $\mathcal A$,
the different lifts give separate fixed germs.

Every marked canonical cover gives such a pair. Let $\mathcal F$
be the union of the connected components meeting $X$. Each is
smooth and irreducible, so its open locus of smooth curves is
dense and connected. There the sign on the differential line and the
topological type of the involution are locally constant. The sign
is $-1$, the fixed points are the marked ramification points,
and the quotient belongs to $B$. Indeed the square descends
with the prescribed orders, and connectedness of the cover
excludes a global square. Thus the interior of $\mathcal F$
is precisely $X$.

We verify that $\mathcal F$ gives the stated normalization,
including the generic stabilizers. The diagonal in
$\mathcal F\times_{\mathcal A}\mathcal F$ is closed by finiteness
and open by unramifiedness. Its complement is therefore finite
over $\mathcal A$. If this complement dominated an image
component, a general point of that component in an \'etale chart
would have two different lifts defining the same smooth image
germ. Restore the scale of the differential. The tangent space
of the lifted cone is the full minus relative space for either
involution, since in marked periods the action fixing the
one-form is $-\phi^*$ \cite[Section~2]{CMZA}. The relative
sequence and averaging give the same absolute minus space for
both lifts. Its symplectic orthogonal is the plus space, so the
two involutions agree on absolute cohomology. In genus at least
two this implies equality of the automorphisms by the canonical
map and the action of the hyperelliptic involution. In genus one
their quotient is a translation fixing a marked point, hence
trivial. This contradicts distinctness over the given labelled
object. The finite map is thus a monomorphism over a dense open
of its reduced image and an isomorphism there. Normality yields
$\mathcal F=\Xbar$, as in the description following (41) in
\cite[Section~7.1]{CMSL}. This argument uses generic uniqueness.
Even over a smooth curve, an automorphism preserving the labels
and the differential line need not commute with the chosen
involution.

\smallskip\noindent\emph{Boundary coordinates.}
Work on $U$ before taking the finite quotient. For a preserved
boundary branch average a defining function with its normal
character, retaining its nonzero linear term. For two exchanged
branches choose one defining function and transport it to the
other. Complete these functions to coordinates by averaging
lifts of a complementary eigenbasis in the cotangent space.
This linearizes $\tau$ while keeping the normal crossing divisor
coordinatewise. The character on a preserved normal must be
$+1$. Otherwise the fixed germ would be contained in the boundary,
contrary to density of the interior. A pair of exchanged
coordinates restricts to one coordinate on their diagonal.

The order of the levels is preserved. Thus the reduced boundary of
$\Xbar$ has one independent local parameter per level passage
and one per orbit of horizontal nodes. For a horizontal orbit with parameter $x_j$, the smoothing
function at each of its nodes is $t_e=u_e x_j$ on this chart
before taking the finite quotient. Absorbing the unit $u_e$ into
one branch coordinate gives the common plumbing $uv=x_j$
of \cite[(18)]{CMZA}. For an exchanged
pair each branch parameter restricts with order one, whereas
their product has order two. The cutoff in Section~\ref{sec:jump}
uses the reduced boundary. In the period matrix we count both
nodes, and for a vertical node we retain the actual order of its
smoothing function along each passage.

This distinction also applies in the presence of ghost
automorphisms. The twist quotient $K_\Gamma$ acts faithfully on
the direct sum of the passage normals by diagonal roots of unity
\cite[Sections~6.4--6.5 and Remark~14.11]{BCGGM}. Conjugation by $\tau$
preserves this kernel of the action on the underlying marked curve
and acts trivially on its normal representation. Hence $K_\Gamma$
centralizes $\tau$. Among lifts differing by a ghost, at most one
acts trivially on every passage normal. We keep the chart group
when taking the fixed branch. In particular integration on this
chart still divides by the order of the stabilizer of the pair.
\end{proof}

\smallskip\noindent\emph{An example with extra automorphisms.}
Start in $\QQ_2(2,2)$ and write $D'$ for its orientation cover,
with involution $\sigma'$ and four simple zeros $Z'$ in two pairs.
On $D'\setminus Z'$ take a character with values in $\mathbb F_3$
sending the small loops in each pair to $1,-1$. Such values extend
since their sum is zero. Applying $(1-\sigma'^*)/2$ preserves these
values and makes the character anti-invariant. The resulting
connected cyclic triple cover $Y'\to D'$ is totally ramified at
the four zeros. Let $h'$ generate its deck group. Invariance of
the kernel gives a lift $j'$ of $\sigma'$ with
$j'h'(j')^{-1}=(h')^{-1}$. Its square is a deck transformation
fixed by inversion, hence trivial. Both $j'$ and $h'j'$ act freely
since $\sigma'$ does. They negate the pulled-back form and exchange
the same pairs of labels. The cover $Y'$ has genus eleven and
four zeros of order five. Both quotients belong to $\QQ_6(10,10)$
and are isomorphic by conjugation with $(h')^2$. Yet the two lifts
are distinct over the identity of the labelled Abelian object.
In particular $h'$ preserves that object but is not an automorphism
of the pair with $j'$. Thus the two objects are isomorphic as
pairs, although they define distinct points of the fiber with the
identification of the underlying object fixed.

 \smallskip\noindent\emph{The quotient curve.}
The involution acts on the family of stable marked curves by
forgetting the multi-scale data. Equivalently, its extension from
the interior is unique by the finite isomorphism space of stable
marked curves and normality of the base.

The stable differential and the quotient curve give a proper map $\Xbar\to\bar B$. On
$\Xbar$ let $\xi$ be the first Chern class of the dual of the line of
\emph{one-forms}. We use the same symbol for a class and its pullback. Then
\begin{equation}\label{pull}
          \zeta=2\xi,\qquad \psi_{P_i^+}=\psi_{P_i^-}=\psi_i .
\end{equation}
We verify these relations on the entire compactification. The
involution negates the one-form on every level
\cite[Lemma~7.1]{CMSL}. Indeed, along a smoothing disk one may
divide the identity $\iota^*\omega=-\omega$ by the common scale
of a level and take the limit on its components. No component
can be fixed pointwise, even if its stable differential vanishes.
An isolated fixed point on
the smooth locus has derivative $-1$ along the fiber, so it extends
locally as a fixed section by the implicit function theorem. All
fixed points on nearby smooth fibers are already accounted for by
the marked sections over odd orders. Thus there is no further
ramification away from the nodes. The two sections over an even
order are unramified. At an odd marking of order $n_j-2$ the
one-form on that level has order $n_j-1$ and its square descends to order $n_j-2$,
including a simple pole for $n_j=1$.

At a fixed node use a chart $xy=t$, with $t$ the smoothing
function on the base. The involution preserves the local nodal
locus $x=y=0$ and is over the identity of the base, so fixes
that locus pointwise. The total space $xy=t$ is regular in codimension one,
since its possible singularities lie in $x=y=t=0$. Being a
hypersurface in a smooth chart it is Cohen--Macaulay, hence
normal by Serre's criterion. The permutation of the
branches is the same over all the local components of $t=0$.
Indeed the two punctured branches, given by $x=0$, $y\ne0$ and
$y=0$, $x\ne0$, are each connected after shrinking the chart.
Over each component of
$t=0$ the function $x$ vanishes on one branch with multiplicity the
order of $t$ along that component. Comparing divisors therefore gives
$\iota^*x=u x$ if the branches are preserved and $\iota^*x=u y$
if they are exchanged, with $u$ a unit in either case.

An exchange would force $\iota^*y=x/u$ and $\iota^*u=u$. Thus in
the new coordinates $x/\sqrt u$ and $\sqrt u\,y$ the two branches
are interchanged by swapping the coordinates. Their equality gives
two fixed points in the smoothed annulus, contradicting disjointness
of the marked sections from the nodes. On the other hand, at a
horizontal node the one-form on its own level has nonzero residues.
Preserving each branch would preserve its residue, whereas the
involution negates the one-form. Thus horizontal nodes come in pairs.

The remaining fixed nodes are vertical. On each branch the
involution has derivative $-1$, since a finite-order automorphism
of a smooth curve germ with derivative one is the identity. Thus
$u=-1$ at the node and $a'=(1-u)/2$ is a unit. Since
$\iota^*u=u^{-1}$, the action in the new coordinates $a'x,y/a'$
is simultaneous negation. Calling these coordinates $x,y$ again,
the quotient has $U=x^2$, $V=y^2$, $UV=t^2$ and
$\dd U/U=2\dd x/x$.
The square of the Abelian differential therefore descends in the squared
dualizing bundle. On removing the markings and the branches of the nodes, the Euler
characteristic on each component upstairs equals the covering degree
times that on its image. It is negative by stability upstairs.
Thus the quotient family is stable and the cotangent lines in
\eqref{pull} require no stabilization correction. The stable one-form is
nonzero on the top level, so the map of tautological lines acquires no vertical
factor.

\subsection{The period forms and the lattice}

Use the flat connection $\nabla$ and a local holomorphic choice of scale for $\omega$. Set
\[
 V=H^1(\hC,\R)^-,\qquad S(u,v)=\int_{\hC}u\wedge v,\qquad
 H(z,w)=\frac{\ii}{2}S(z,\bar w),\qquad z=[\omega],\quad \mathfrak{a}=H(z,z).
\]
The Hermitian form $H$ has signature $(a/2,a/2)$, and $\mathfrak{a}$ is the area upstairs. On
$V^*$ the intersection form is $J=-S^{-1}$. In dual symplectic frames both matrices
have upper right block $I$. We take
\[
 \dd^c=\frac{\ii}{4\pi}(\bar\partial-\partial),\qquad
 \ddc=\frac{\ii}{2\pi}\partial\bar\partial,\qquad
 \chi=\ddc\log \mathfrak{a} .
\]
Thus $\chi$ is the Chern form of the dual tautological line. It involves only
absolute periods. Let
$\Lambda^+$ be the first Chern form of the determinant of the invariant Hodge bundle
with its Hodge metric. This is also the Hodge curvature downstairs since pullback
multiplies the metric by a constant.

For the two lifts $P_i^+,P_i^-$, choose a local path from minus to plus and write
$Z_i=\int_{P_i^-}^{P_i^+}\omega$. Evaluation of the path on all holomorphic
differentials determines a unique class in real homology, by the real-linear
isomorphism with the dual of holomorphic differentials. Let $b_i$ be its
anti-invariant projection. Changing paths adds a flat class. The corresponding
Abel--Jacobi point on the full Jacobian is anti-invariant, so the invariant part of
any real lift is locally flat. Indeed, twice this part is a lattice element. Thus
\[
 Z_i=b_i(z),\qquad \alpha_i=\nabla b_i\in\Omega^1(X,V^*),
 \qquad \dd^\nabla\alpha_i=0 .
\]
Put
\[
 \theta_i=\frac{\ii}{2\mathfrak{a}}\alpha_i(z)\wedge\alpha_i(\bar z),\qquad
 Q_{ij}=J(\alpha_i\wedge\alpha_j)=\sum_{b,c} J_{bc}\alpha_i^b\wedge\alpha_j^c .
\]
Set $\dM=\chi^{a-1}\prod_i\theta_i$. This is a signed top
form, with sign $(-1)^{a/2}$ in the complex orientation. The
constant in \eqref{one} accounts for this sign. The matrix $Q$ is symmetric with closed two-form
entries. In its determinant we multiply entries by the wedge product. An empty
product and the empty determinant both mean one. Holomorphicity of the Abel--Jacobi
integrals against a holomorphic Hodge frame implies that $\alpha_i(v)$ on a vector
$v$ of type $(1,0)$ annihilates the conjugate Hodge space. This annihilator is
isotropic. Thus $Q_{ij}$ has type $(1,1)$, $Q_{ii}$ is semipositive, and
$\alpha_i(z)$ has type $(1,0)$. We give explicit positive norm comparisons in Section
\ref{sec:analysis}. Since $\alpha_i(z)=\dd Z_i-b_i(\dd z)$, modulo absolute
differentials $\alpha_i(z)=\dd Z_i$. In a chart with one absolute coordinate equal to
$1$, the remaining absolute coordinates and the $Z_i$ are period coordinates on $X$.
Indeed the relative tangent space before projectivization is
$H^1(\hC,\widehat\Sigma;\CC)^-$. The anti-invariant projections of
the chosen paths have boundaries $P_i^+-P_i^-$, a basis of the
minus part of the reduced homology of the markings over $\R$.
The integral version of this assertion requires care. For the
projective density in Hodge coordinates in the absence of
relative directions see also \cite[Sections~3--4]{KNg}.

\smallskip\noindent\emph{Integral periods.}

Write
\[
 \Gamma_{\rm rel}=H_1(\hC,\widehat\Sigma;\Z),\qquad
 \Gamma_{\rm rel}^-=\ker(1+\iota_*:\Gamma_{\rm rel}\to\Gamma_{\rm rel}).
\]
For $\Vol$ we give covolume one to the lattice of anti-invariant
complex period functionals taking Gaussian integer values on
$\Gamma_{\rm rel}^-$. We multiply the cone measure up to area
$1/2$ downstairs by $2D$.

\par\Needspace{7\baselineskip}
\begin{lemma}\label{lattice}
In this convention,
\begin{equation}\label{one}
 \Vol=\frac{2^{2g}(2\pi\ii)^a}{(a-1)!\,d_X}\int_X\dM .
\end{equation}
\end{lemma}
\begin{proof}
Two factors enter the density in $(z,Z)$. The intersection matrix
on absolute cycles determines the area form, and the image of
the relative boundary map determines the covolume in the $Z$-coordinates.

\smallskip\noindent\emph{The absolute lattice.}
Use as $z$-coordinates the periods on an integral basis of $H_1(\hC,\Z)^-$. Define
$b_\pi=g$ when $s>0$ and $b_\pi=g-1$ when $s=0$. The absolute anti-invariant intersection
lattice has determinant $2^{2b_\pi}$. Indeed the invariant integral cohomology is the
saturation of the pullback of base cohomology. The latter has determinant $2^{2g}$
and index one for ramified covers and two for connected unramified covers. By
elementary divisors this index equals the index of the image of integral first
homology under projection. With a branch point one can adjust the lifting monodromy
of a loop by a small loop at a branch point without changing its class downstairs.
Without branch points the image is the index-two kernel of the nonzero mod-two
character. Here the lifting criterion on homology is valid because the
monodromy character factors through abelianization. The invariant lattice
and its primitive orthogonal complement have the
same absolute discriminant by unimodularity. Poincar\'e duality now gives the
assertion. In the period coordinates $S$ has matrix $-J^{-1}$
with $\det J=2^{2b_\pi}$. Multiplication by $\ii/2$ therefore gives
\begin{equation}\label{deth}
 \det H=(-1)^{a/2}2^{-a-2b_\pi}.
\end{equation}

\smallskip\noindent\emph{The endpoint index.}
To compute the boundary of the integral minus lattice, we first show that
\begin{equation}\label{chain}
         \Gamma_{\rm rel}^-=(1-\iota_*)\Gamma_{\rm rel}.
\end{equation}
Choose a cell decomposition downstairs with precisely the marked
vertices. Its open edges and faces lift in pairs.
Loops and repeated sides of a face are allowed, so one marked
vertex suffices. Orient the two members of each pair compatibly.
For a representative $c$ of an
anti-invariant class write $(1+\iota_*)c=\partial T$. Then $(1-\iota_*)T$ is a
two-cycle since the involution squares to one. It is
anti-invariant and hence zero, since there are no three-cells and
the connected surface has invariant fundamental class. By pairing faces $T=(1+\iota_*)T'$. Pairing edges
gives $c-\partial T'=(1-\iota_*)c'$, and every edge is a relative cycle since all
vertices are marked. For odd orders this is the argument of
\cite[Section~2.1, Lemma~2.1]{ZZ}. Here the set of vertices also
allows free pairs, even when the cover has no ramification.

Since the cover is connected, every degree-zero divisor on $\widehat\Sigma$ occurs as
the boundary of a relative chain. By \eqref{chain}, in the basis
$P_i^+-P_i^-$ the subgroup $\partial\Gamma_{\rm rel}^-$ is
all of $\Z^r$ when there is a fixed lift, and the sublattice of vectors with even
coordinate sum when there is none. Indeed, endpoint coefficients $u_i,v_i$ give
$u_i-v_i$ after applying $1-\iota_*$. Fixing these differences determines the sum of
the paired coefficients modulo two. A fixed lift can absorb the
entire degree. In the unramified case $a=2g-2\ge2$, so the total
order $4g-4$ is positive and there is at least one pair.
If the sum of the prescribed differences is even, adding the same
integer to both entries of that pair makes the total degree zero.

The kernel of the boundary map on $\Gamma_{\rm rel}^-$ is the
absolute minus lattice. Adjoining lifts of an endpoint basis to an
absolute basis gives a block triangular change of period coordinates.
Its relative block has determinant of absolute value $e$, the endpoint index. Indeed
a relative cycle and the linear combination of the chosen paths
with the same boundary differ by an absolute cycle, whose evaluation
uses only the $z$-coordinates. The two factors are therefore as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Cover & $\det J$ & Endpoint index $e$ & $e^2\det J$\\
\midrule
Ramified & $2^{2g}$ & $1$ & $2^{2g}$\\
Unramified & $2^{2g-2}$ & $2$ & $2^{2g}$\\
\bottomrule
\end{tabular}
\end{center}
The factor $e$ occurs in both the real and the imaginary coordinates.
Thus the normalized affine density in $(z,Z)$ is $e^2$ times
ordinary Lebesgue measure.

\smallskip\noindent\emph{The projective density.}
In the chart $z_1=1$, let $\dd\mu'$ denote ordinary complex-coordinate
Lebesgue measure in the other coordinates. In the frame consisting of $z$ and the
coordinate vectors $e_2,\dots,e_a$, the upper left entry of $H$ is $\mathfrak{a}$. The matrix of
$\partial\bar\partial\log \mathfrak{a}$ in these coordinates is the Schur complement divided by
$\mathfrak{a}$. Its determinant is $\det H/\mathfrak{a}^a$. Each remaining coordinate contributes another
$1/\mathfrak{a}$ through $\theta_i$. It follows that
\[
 \chi^{a-1}\prod_i\theta_i=(a-1)!\,\pi^{1-a}\frac{\det H}{\mathfrak{a}^D}\dd\mu' .
\]
Now pull the quadratic cone back along $X\to B$.
At scale $\lambda$ the area upstairs is $|\lambda|^2 \mathfrak{a}$ and the
quadratic differential downstairs is $\lambda^2q$. The angle of
$\lambda$ therefore ranges over an interval of length $\pi$ on this
pullback. This factor concerns the scale on each fiber. The degree
$d_X$ accounts separately for the markings on the projective base. The change to scale and projective coordinates has real Jacobian
$|\lambda|^{2D-2}$. Thus the radial factor is $2D\int_0^{1/\sqrt{\mathfrak{a}}}t^{2D-1}\ud
t=\mathfrak{a}^{-D}$. Consequently the projective density, with the marking cover divided out,
is $\pi e^2 \mathfrak{a}^{-D}\dd\mu'/d_X$. Combining this with \eqref{deth} gives \eqref{one},
since $e^2 2^{2b_\pi}=2^{2g}$. This computation may be made in local orbifold charts and
then divided by the chart group order.
\end{proof}

\smallskip\phantomsection\label{sec:conventions}\noindent\emph{Comparison of conventions.}
Let $\Lambda_{\rm per}$ denote the lattice used in Lemma~\ref{lattice} and $\Lambda_{\rm all}$
the lattice of anti-invariant classes integral on all of $\Gamma_{\rm rel}$, in both real and
imaginary parts. For any anti-invariant period functional $\ell$ the chain argument
above gives
\[
 \ell(\Gamma_{\rm rel}^-)
   =\ell((1-\iota_*)\Gamma_{\rm rel})=2\ell(\Gamma_{\rm rel}).
\]
Both lattices have real rank $2D$. Thus
\begin{equation}\label{index}
    \Lambda_{\rm all}=2\Lambda_{\rm per},\qquad
    [\Lambda_{\rm per}:\Lambda_{\rm all}]=4^D,\qquad
    \Vol_{\rm all}=4^{-D}\Vol .
\end{equation}
The last equality follows because Lebesgue measure is divided by the
covolume of the chosen lattice. The two measures give the same probability
on a stratum. Delecroix, Goujard, Zograf and Zorich obtained this
factor $4^D$ in the comparison with the marked canonical cover
\cite[Proposition~4.3(3)]{DGZZ}. The chain equality \eqref{chain}
identifies the two lattices in \eqref{index} directly, including
ordinary marks and unramified covers. For the comparison of
densities in odd signatures see \cite[Section~2.1]{ZZ}.
The convention of integrality on $\Gamma_{\rm rel}^-$ is used in the enumeration of
\cite[Section~4.1]{DGY}. Adding fixed lifts of simple poles
to the relative endpoints does not change the integral minus
homology. The quotient in the relative exact sequence embeds into
the free group on the added points, on which the involution acts
trivially. This also covers an initially empty set of endpoints.

There are two points to check in comparing with \cite{CMS}. First, the
intersection with integral \emph{relative} cohomology on p.~1743,
equation~(15) of the published article, is $\Lambda_{\rm all}$. In the
first preprint version \cite[(15)]{CMSpre} the corresponding intersection uses absolute
cohomology. When $r=0$ the absolute and relative minus spaces over $\CC$
are canonically isomorphic. Their integral structures still require a
comparison. By unimodularity an integral absolute covector in the minus
space is intersection with an integral minus cycle. Its values on an
absolute minus basis therefore form the image of the intersection matrix
of determinant $2^{2g}$ computed above. In real and imaginary parts
together this gives index $2^{4g}$ in $\Lambda_{\rm per}$ for the absolute
intersection lattice. If $r>0$, absolute periods alone do not specify a
lattice of full rank in the relative space.

For example, the three lattices are distinct on
$\QQ_1(1,1,-1,-1)$. On an elliptic curve choose distinct points
$u,-u,v,-v$. The function $(\wp-\wp(u))/(\wp-\wp(v))$ times the
square of the invariant differential has these orders. Here $a=D=4$.
Inside $\Lambda_{\rm per}$ the absolute intersection lattice has index $16$,
while $\Lambda_{\rm all}$ has index $256$.

Second, the explicit density in \cite[p.~1745, (20)]{CMS} for $r=0$
uses $\Lambda_{\rm per}$. To see this, let $C_j,D_j$ denote periods on the
anti-invariant homology basis in \cite[(17)]{CMS} and pass to their coordinates
$c_j=(C_j-\ii D_j)/2$, $d_j=(C_j+\ii D_j)/2$. The inverse change has $C_j=c_j+d_j$ and $D_j=\ii(c_j-d_j)$.
Its real Jacobian is four per pair, hence $2^a$ in total.
In the chart $c_1=1$ the density of Lemma~\ref{lattice}, before
multiplication by $2D$ and integrated on the cover stack, is therefore
\[
        \frac{2^{a+1}\pi}{2D\,\mathfrak{a}^a}
          \,\dd^2d_1\prod_{j=2}^{a/2}\dd^2c_j\,\dd^2d_j ,
\]
where $\dd^2w$ is planar Lebesgue measure. Here $\mathfrak{a}$ is the area upstairs and we have used $d_X=1/2$.
This is precisely (20) after replacing $\ii\,\dd w\wedge\dd\bar w$
by $2\dd^2w$. Thus the numerical formula in Conjecture~1.1 agrees
with this density. The following calculation distinguishes
the two conventions directly.

For odd signatures the conversion from intersection volumes
in \cite[Section~8.1, immediately before (151)]{MPKdV}
gives the same coefficient as \eqref{cms} with $r=0$.
For the distinction between volumes and completed volumes
and its relation to double ramification cycles, see \cite{DGY,MP}.

\smallskip\noindent\emph{Four simple poles.}

For $\QQ_0(-1^4)$ the compactified projective stratum is $\ol{\mathcal M}_{0,4}$. On
a smooth fiber the square of the dualizing line twisted by the four poles has degree
zero. At a boundary point it has degree zero on each of the two components. Matching
the quadratic residues at the node gives a one-dimensional space with a generator
nonzero on both components. Restriction of its principal part at any pole therefore
identifies $\cO(-1)$ with the cotangent line there. Indeed at the section $S_i$ the
twist by $S_i$ contributes the inverse cotangent line. It follows that
$\int\zeta=-1$. The total boundary has degree three.

For a direct volume calculation, the cover is
$\CC/(\lambda\Z+\lambda\tau\Z)$ with $\Im\tau>0$.
Choose the first branch point as origin. Ordering the other three
gives a full level-two structure. The domain for $\tau$ has hyperbolic
area $2\pi$, since the image of $\Gamma(2)$ has index six in
$\mathrm{PSL}_2(\Z)$. The sign of $\lambda$ is immaterial.
The real Jacobian of $(\lambda,\tau)\mapsto(\lambda,\lambda\tau)$
is $|\lambda|^2$. Since $\iota$ acts as $-1$ on absolute homology
and the relative minus lattice adds no directions, we obtain
\[
 \Vol=4\int_{\Gamma(2)\backslash\mathbb H}
   \int_{\substack{|\lambda|^2\Im\tau\le1\\0\le\arg\lambda<\pi}}
       |\lambda|^2\,\dd^2\lambda\,\dd^2\tau
 =\pi\int_{\Gamma(2)\backslash\mathbb H}
              \frac{\dd^2\tau}{(\Im\tau)^2}=2\pi^2 .
\]
Here we use a fundamental domain for the effective action.
Paths from the origin to the other three branch points have half-periods.
Integrality on all relative cycles thus requires
$\lambda,\lambda\tau\in2\Z[\ii]$ in the period lattice and gives
$\Vol_{\rm all}=\pi^2/8$. On the intersection side the right hand
side of Conjecture~1.1 is $2\pi^2$. This comparison does not use
Theorem~\ref{main}.

\subsection{Integration near the boundary}\label{sec:analysis}

Write $(a)_r=a(a+1)\cdots(a+r-1)$ for the rising factorial, with $(a)_0=1$.
The symplectic average in Proposition~\ref{moment-integrals},
combined with the disk formula \eqref{dyn}, will give
\[
  \int_X\dM=\frac{1}{(a)_r}\int_X\chi^{a-1}\det Q,\qquad
  -L^+\int_X\dM=\frac{1}{(a)_r}\int_X\chi^{a-2}\det Q\wedge\Lambda^+ .
\]
For $a>2$ we shall apply Stokes' theorem on $X$ in both integrals.
We use one metric of finite volume to bound both the integrands
and the primitive of the averaging identity. This bound lets us
extend the primitive and commute extension with differentiation.
Replacing curvature forms by smooth representatives of their
classes also requires an estimate on their potentials.

Costantini, M\"oller and Zachhuber proved that the powers of the area curvature
represent the corresponding powers of the tautological class
\cite[Theorem~1.4]{CMZA}. Our $\chi$ uses the dual line. We need
the comparison after multiplication by Betti forms. The potential
of a Betti form can grow as fast as the logarithm of the inverse
distance to the boundary. This distinction will matter at
anti-invariant toric rank one in Section~\ref{sec:jump}.

For the estimates choose a proper generically finite map
$f\colon\overline W\to\Xbar$ from a smooth projective variety, with
$W=f^{-1}(X)$ and $E=\overline W\setminus W$ a simple normal crossing
divisor. The finite cover theorem of Laumon and Moret-Bailly
in the Deligne--Mumford case, recalled in \cite[Theorem~B]{Rydh},
gives a finite surjection from a scheme. Over each connected component choose a dominating
component, apply Chow's lemma and resolve the pair. All changes of
variables below are made on one component at a time. We suppress pullback signs on $W$.
The map $f$ may be ramified in the interior, so we retain a smooth
positive summand in the metric. Fix a K\"ahler form $\omega_0$ on
$\overline W$, put $M=D-1$, and set
\[
 \ell_W=A-\log\|s_E\|^2\ge 1
\]
using the defining section of the reduced boundary and a smooth metric.
On $W$ the form $\ddc\ell_W$ is the restriction of a smooth form on
$\overline W$.

Use the positive Hodge metric with orthogonal summands, equal to
$H$ on the holomorphic summand and to $-H$ on its conjugate.
Use the dual norm on homology. The squared
norm of the derivative of the projective period map on a tangent vector
$v$ of type $(1,0)$ is
\[
 T(v)=\mathfrak{a}^{-1}\|\pr_{z^\perp}\nabla_v z\|_{\Hod}^2 .
\]
The orthogonal projection along $z$ is the same for $H$ and the Hodge metric.
For a real $(1,1)$-form $\beta$ write $\beta[v]=-\ii\beta(v,\bar v)$.
All norms of forms in this section are pointwise norms. Bounds
may depend on the stratum and the chosen compactification charts.

\begin{lemma}\label{major}
There is a K\"ahler form $\Omega\ge\omega_0$ on $W$ such that
\[
 \int_W\Omega^M<\infty,\qquad
 T(v)+\sum_i\|\alpha_i(v)\|_{\Hod}^2\le C\Omega[v].
\]
The forms $\chi,\Lambda^+,\theta_i,Q_{ij}$ have bounded $\Omega$-norm.
For either $\beta=\chi$ or $\beta=\Lambda^+$ there is a smooth reference
curvature $\beta_0$ on $\overline W$ representing $f^*\xi$ or
$f^*\lambda^+$, respectively, such that
\[
 \beta=\beta_0+\ddc\varphi,\qquad |\varphi|\le C(1+\log\ell_W).
\]
\end{lemma}

\begin{proof}
We first bound the forms pointwise.
Let $\Lambda_{\mathrm H}$ be the Chern form of the determinant of the full
Hodge bundle of the cover. We shall use the form
\[
 \Omega=\omega_0+\chi+2\Lambda_{\mathrm H}+\sum_i Q_{ii}.
\]
The form $\chi$ alone need not be positive. The Hodge term
compensates for its negative directions.
In a flat symplectic frame the $A$-normalized
holomorphic differentials have $B$-period matrix $\Pi$ and Gram matrix
$Y=\Im\Pi$. Thus $\Lambda_{\mathrm H}=-\ddc\log\det Y$.
At a fixed point a real symplectic change of frame gives $\Pi=\ii I$.
Differentiation at this point gives
\[
 2\pi\Lambda_{\mathrm H}[v]=\tfrac14\|\dd\Pi(v)\|_{\mathrm{HS}}^2 .
\]
In fact the derivative of the vector with periods $(c,\Pi c)$, for
constant $c$, has conjugate Hodge component of norm
$\|\dd\Pi(v)c\|/2$. The displayed expression is the squared
Hilbert--Schmidt norm of this second fundamental form. The two eigenspaces
of the involution are orthogonal flat summands preserved by the Hodge
decomposition. Applying the calculation to each gives
$0\le\Lambda^+\le\Lambda_{\mathrm H}$.

Write $T=T_++T_-$ according to the holomorphic and conjugate components
of the projected derivative. Differentiating $\log H(z,z)$ in a flat
frame gives
\[
 2\pi\chi[v]=T_+(v)-T_-(v),\qquad
 T_-(v)\le 2\pi\Lambda_{\mathrm H}[v].
\]
For the inequality apply the second fundamental form to $z/\sqrt{\mathfrak{a}}$.
It follows that $\chi+2\Lambda_{\mathrm H}$ dominates both
$\Lambda_{\mathrm H}$ and $T/(2\pi)$.

For the $i$th marked path write its full Abel--Jacobi integral as
$w_i=x_i+\Pi y_i$, with $x_i,y_i$ real columns. Put
\[
 v_i=\Im w_i,\qquad F_i=v_i^tY^{-1}v_i,\qquad
 W_i=\dd w_i-(\dd\Pi)y_i=\dd x_i+\Pi\dd y_i .
\]
In this notation the $A$-normalized differentials
are indexed by the rows of the vector of integrals. Since $\Pi$ is
symmetric, the two columns $x_i,y_i$ are exactly the coefficients
of the real homology lift in the $A$- and $B$-basis.
The invariant part of the real lift is flat, so
$(\dd x_i,\dd y_i)=\alpha_i$ in full homology. Since $w_i$ and $\Pi$
are holomorphic, $W_i$ has type $(1,0)$. We obtain
\begin{equation}\label{betti}
 Q_{ii}=2\sum_k\dd x_{ik}\wedge\dd y_{ik}
       =\ii W_i^tY^{-1}\wedge\overline W_i
       =4\pi\ddc F_i .
\end{equation}
The middle equality follows by expanding the wedge. For the last one use
$y_i=Y^{-1}v_i$, so that $2\ii\partial y_i=Y^{-1}W_i$ and
$2\ii\partial F_i=2y_i^t\dd w_i-y_i^t(\dd\Pi)y_i$.
At $\Pi=\ii I$ the squared dual norm in period coordinates is twice
the Euclidean square. Thus $\dd x_i(v)-\ii\dd y_i(v)=0$ gives
$Q_{ii}[v]=\|W_i(v)\|^2=\|\alpha_i(v)\|_{\Hod}^2$.
Consequently $\Omega$ is closed, dominates $\omega_0$ and satisfies
the claimed derivative bounds. The bounds on
$\theta_i$ and $Q_{ij}$ follow by contraction, since $z/\sqrt{\mathfrak{a}}$ is a unit
vector and $J$ has bounded norm in a Hodge orthonormal frame.
For $\chi$ use $2\pi|\chi[v]|\le T(v)$, and for $\Lambda^+$ use
the inequality for the full determinant.

\smallskip\noindent\emph{Periods at the nodes.}
We compute the logarithmic terms of both the period matrix and
the Abel--Jacobi integrals. The calculation applies equally on
orbifold charts of $\Xbar$ before passage to $\overline W$.
In a boundary polydisc let $t_e$ be the smoothing parameter of the node
$e$ of the central cover. Its zeros lie on the boundary, so $t_e$ is a monomial
times a unit. Choose the first $A$-cycles to span the vanishing cycles,
completing them by cycles on the normalization. Denote the column of
coefficients of the vanishing circle at $e$ in this basis by $c_e$.
With $L_e=-(2\pi)^{-1}\log|t_e|$ we have
\begin{equation}\label{logs}
 Y=Y_0+\sum_e L_e c_e c_e^t,\qquad
 v_i=v_{i,0}+\sum_e L_e b_{ie}c_e .
\end{equation}
Here $b_{ie}$ are signed crossing numbers of the paths and the remainders
are imaginary parts of functions holomorphic on the whole polydisc.
Compare \cite[Sections~5.2--5.3]{ABBF}.

To prove \eqref{logs}, take a spanning tree in the dual graph.
Use the vanishing circles of the edges outside the tree as the first
$A$-cycles. Paths closing through the tree give dual cycles intersecting
these circles in the identity matrix. The other vanishing circles are
integral combinations of these by the boundary relation on each
punctured component. The corresponding $A$-periods are holomorphic on
the polydisc, as can be seen by integrating on fixed circles in the
plumbing annuli. At the origin they give the independent residues
times $2\pi\ii$. Once these vanish, the residue theorem, applied
successively at the leaves of the tree, forces every residue to vanish.
The remaining $A$-periods then determine the differential on the
normalization. Thus the full $A$-period map trivializes the stable
Hodge bundle near the central fiber. In the annulus $uv=t_e$ a relative
dualizing form is $g(u,v)\dd u/u$, with holomorphic dependence also on
the base. Replacing $uv$ by $t_e$ in the convergent power series gives
a constant term and positive powers of $u$ and of $v$. The constant term
is the circle period divided by $2\pi\ii$. For the normalized forms
the circle period is constant, since its cycle is a fixed linear
combination of the $A$-cycles. The positive powers have single-valued primitives on the annulus
whose values at fixed outer endpoints on the two sides vary holomorphically
up to $t_e=0$. The integral across the annulus therefore contributes just
the circle period times $\log(t_e)/(2\pi\ii)$ up to sign and a holomorphic
term. Outside the annuli the paths can be subdivided in smooth family
charts and integrated between holomorphic sections. For the $B$-cycles
the crossing coefficients are the entries of $c_e$, with the usual
symplectic orientation. This gives \eqref{logs}, since changing a branch
of the logarithm adds a real period in the normalized coordinates.

When the symplectic basis is changed to a real basis
adapted to the involution we may keep the vanishing space inside
the $A$-space. To do this, extend the vanishing subspace separately
in the two eigenspaces to a real Lagrangian, using lifts of a real Lagrangian on the normalization for
the extra directions. More precisely, the symplectic quotient of
the orthogonal of the vanishing space by that space is the first
homology of the normalization. Take the inverse image of an
invariant Lagrangian in this quotient and choose eigenbases.
The same normalization argument applies to these real $A$-periods. We will use this version
of \eqref{logs} in Section~\ref{sec:jump}.

\smallskip\noindent\emph{Bounds for the potentials.}
We show that $F_i=O(\ell_W)$ whereas the logarithms of the metric
ratios in the lemma are $O(1+\log\ell_W)$. The restriction of $Y_0$
to the orthogonal complement of the span of
the $c_e$ is positive definite at the center by the period matrices of
the normalization. On their span the logarithmic sum dominates
$(\min_e L_e)\sum_e c_ec_e^t$. The last matrix is positive definite
on that span when it is nonzero. Thus, independently of the ratios of
the $L_e$, shrinking the polydisc absorbs the bounded off-diagonal
blocks and gives
\[
 c\Bigl(I+\sum_e L_e c_e c_e^t\Bigr)\le Y\le C\ell_W I .
\]
For any real column $u$, Cauchy--Schwarz in \eqref{logs} gives
the estimate
\[
 |u^tv_i|^2
 \le 2|u^tv_{i,0}|^2+
   2\Big(\sum_e L_e b_{ie}^2\Big)\Big(\sum_e L_e(c_e^tu)^2\Big)
 \le C\ell_W\,u^tYu.
\]
Taking $u=Y^{-1}v_i$ gives $F_i^2\le C\ell_W F_i$, as required.

The tautological line of the Abelian differential is a subbundle of the
stable Hodge bundle, since the top differential is nonzero. The invariant
Hodge bundle is the pullback of the Hodge bundle of the base curves also
on the boundary. Indeed pullback of dualizing forms is regular at a node,
where it multiplies the logarithmic generator by the ramification index.
It is injective on every fiber by restriction to the normalization, and
the invariant rank is constant. On smooth fibers pullback multiplies
the squared Hodge norm by two. Thus in smooth local frames of either
subbundle all eigenvalues of the metric lie between $c$ and $C\ell_W$.
For $\chi$ take $\varphi=\log(\mathfrak{a}/\mathfrak{a}_0)$ with $\mathfrak{a}_0$ a smooth squared metric
on $\cO(-1)$. For $\Lambda^+$ use the negative logarithm of the ratio
of the determinant metric to a smooth one. This proves the asserted
potential bounds. The full determinant has the same bound.

\smallskip\noindent\emph{Finite volume.}
To bound the mixed products in $\Omega^M$ we construct a global
potential for $\Omega$ modulo a smooth form. The only local
potentials left to patch are the $F_i$ of \eqref{betti}. We
subtract their divisorial terms so that differences on overlaps
extend smoothly. For each local boundary
coordinate $s$ put $l_s=-(2\pi)^{-1}\log|s|$. The coefficients of $l_s$
in $Y$ and $v_i$ are
\[
 G_s=\sum_e m_{es}c_ec_e^t,\qquad q_{is}=\sum_e m_{es}b_{ie}c_e,
 \qquad m_{es}=\operatorname{ord}_{s=0}t_e .
\]
Since $m_{es}\ge0$, the column $q_{is}$ is in the image of $G_s$.
Choose $d_{is}$ with $G_sd_{is}=q_{is}$. Replace $F_i$ by
\[
 \widetilde F_i=F_i-\sum_s l_s\, d_{is}^tG_sd_{is}.
\]
This function is $O(\ell_W)$ everywhere in the chart. Near a point of
$s=0$ off the other branches, put $d=d_{is}$. Then $v_i-Yd$ is bounded,
and the identity
\[
 F_i=2d^tv_i-d^tYd+(v_i-Yd)^tY^{-1}(v_i-Yd)
\]
shows that $\widetilde F_i$ is bounded there. The qualification about the other branches is essential. For example,
in the scalar model $Y=1+l_1+l_2$ and $v_i=l_1$ one obtains
\[
 \widetilde F_i=\frac{l_1^2}{1+l_1+l_2}-l_1
               =-\frac{l_1(1+l_2)}{1+l_1+l_2}.
\]
This stays bounded as either variable tends to infinity with the other
fixed, but tends to $-\infty$ along the diagonal. For the general
homogeneous leading term of a biextension metric near a normal
crossing divisor see \cite[Theorem~1.1]{BHdJ}.

The subtraction is pluriharmonic on $W$. On overlaps the differences
of the modified potentials are therefore pluriharmonic by \eqref{betti}. They
extend pluriharmonically across each single branch by boundedness.
For any such difference $p$, the holomorphic form $\partial p$ extends
across the intersections by Hartogs' theorem. On a smaller ball the extension of $\partial p$ is closed
by density. Twice the real part of its holomorphic primitive agrees
with $p$ up to a real constant on the connected complement of the
divisor. This gives the claimed extension.

Patch the $\widetilde F_i$ for each $i$ by a smooth partition of unity
on $\overline W$. The resulting $u_i$ differs from each local potential
by a function smooth across the boundary. Adding $4\pi\sum_i u_i$
to the global metric potentials for
$\chi+2\Lambda_{\mathrm H}$ gives a smooth function $u$ on $W$ with
$|u|\le C\ell_W$ such that $\Omega-\ddc u$ extends smoothly to $\overline W$.
Subtracting a sufficiently large multiple of $\ell_W$ from $u$ preserves
this last property and makes $u$ tend uniformly to $-\infty$ at $E$.
Choose $M_0>0$ so that $M_0\omega_0+\ddc u\ge\Omega$. Let $p_j$ be smooth
convex with $0\le p_j'\le1$, constant below $-j-1$ and equal to the
identity above $-j$. Then $p_j(u)$ extends smoothly to $\overline W$.
Indeed a whole neighborhood of $E$ lies in the constant range. Now
\[
 M_0\omega_0+\ddc p_j(u)
 = (1-p_j'(u))M_0\omega_0+p_j'(u)(M_0\omega_0+\ddc u)
    +p_j''(u)\dd u\wedge\dd^c u .
\]
This is positive everywhere and dominates $\Omega$ on $\{u>-j\}$. Stokes' theorem gives
\[
 \int_{\{u>-j\}}\Omega^M\le
 \int_{\overline W}(M_0\omega_0+\ddc p_j(u))^M
 = M_0^M\int_{\overline W}\omega_0^M .
\]
Exhaustion proves the claim.
\end{proof}

For a smooth form $P$ on $X$ with locally integrable coefficients
across the boundary, a bar denotes extension by zero as a current
on $\Xbar$. In $\ol{P_1\wedge P_2}$ we take the product on $X$
before extension. The next lemma compares classes without forming
products of singular currents.

\begin{lemma}\label{cutoff}
If $f^*P$ has bounded $\Omega$-norm, then $P$ has locally integrable
coefficients across the boundary. If $f^*\dd P$ is also bounded, then
$\dd\ol P=\ol{\dd P}$. For closed $P$ with $f^*P$ bounded one has
\begin{equation}\label{replace}
 [\ol{\chi^k\wedge P}]=\xi^k[\ol P]\quad(k\ge0),\qquad
 [\ol{\Lambda^+\wedge P}]=\lambda^+[\ol P].
\end{equation}
\end{lemma}

\begin{proof}
\smallskip\noindent\emph{Extension and exterior differentiation.}
We first work on $\overline W$. Smooth test forms are bounded for
$\Omega$ since $\Omega\ge\omega_0$. Thus their products with $P$ in
top degree are absolutely integrable by Lemma~\ref{major}.
A bound for the cutoff follows without any completeness assumption.
Choose a smooth cutoff $\rho_R=\rho(\ell_W/R)$ with $0\le\rho\le1$,
equal to one up to $1$ and vanishing past $2$. We claim that
\begin{equation}\label{energy}
 \int_W|\dd\rho_R|_\Omega^2\,\Omega^M=O(R^{-1}).
\end{equation}
Take a nonnegative smooth nonincreasing function $k$ on $[0,\infty)$
vanishing past $3$ with $-k'\ge1$ on $[1,2]$.
For a real function $u$ the measure
$\dd u\wedge\dd^c u\wedge\Omega^{M-1}$ is a positive constant depending only on the
dimension times $|\dd u|_\Omega^2\Omega^M$, by a unitary frame calculation.
Integrating $\dd(k(\ell_W/R)\dd^c\ell_W)\wedge\Omega^{M-1}$ gives
\[
 \frac1R\int_W(-k'(\ell_W/R))\,\dd\ell_W\wedge\dd^c\ell_W\wedge\Omega^{M-1}
 =\int_W k(\ell_W/R)\,\ddc\ell_W\wedge\Omega^{M-1}=O(1).
\]
Here the primitive is compactly supported, and $\ddc\ell_W$ is bounded
by a constant times $\omega_0$. The left hand side bounds the energy
of $\ell_W$ on $R\le\ell_W\le2R$ divided by a constant times $R$, proving
\eqref{energy}. For a smooth test form $\eta$ of the required degree,
\[
 \left|\int_W \dd\rho_R\wedge P\wedge\eta\right|
 \le C_\eta\left(\int_W|\dd\rho_R|_\Omega^2\,\Omega^M\right)^{1/2}
            \left(\int_W\Omega^M\right)^{1/2}
 = O_\eta(R^{-1/2}).
\]
When $\dd P$ is also bounded, taking limits in Stokes' formula for
$\rho_R P\wedge\eta$ proves commutation with extension.

\smallskip\noindent\emph{Changing the metric.}
Assume now that $P$ is closed. Take $\beta,\beta_0,\varphi$
as in Lemma~\ref{major}. We have $|\ddc\varphi|_\Omega\le C$.
Put
\[
 M_R=1+\sup_{\ell_W\le2R}|\varphi|,\qquad
 I_R=\int_W\rho_R^2|\dd\varphi|_\Omega^2\,\Omega^M .
\]
Integrating $\dd(\rho_R^2\varphi\,\dd^c\varphi)\wedge\Omega^{M-1}$
and using \eqref{energy} gives
\[
 I_R\le CM_R+CM_R R^{-1/2}I_R^{1/2},
 \qquad I_R=O(M_R+M_R^2/R).
\]
Here we absorb half of $I_R$ on the left. Since
$M_R=O(1+\log R)$, we have $I_R=o(R)$. For any smooth closed
test form $\eta$ of complementary degree, another integration
by parts gives
\[
 \begin{aligned}
 \left|\int_W\rho_R^2\,\ddc\varphi\wedge P\wedge\eta\right|
 &=\left|\int_W 2\rho_R\,\dd\rho_R\wedge\dd^c\varphi\wedge P\wedge\eta\right|\\
 &\le C_\eta (I_R/R)^{1/2}\longrightarrow0 .
 \end{aligned}
\]
Both $\beta\wedge P$ and $\beta_0\wedge P$ are closed and bounded
for $\Omega$. Their extensions are closed by the first part of the
proof. Dominated convergence and Poincar\'e duality give
$[\ol{\beta\wedge P}]=[\beta_0][\ol P]$ on $\overline W$. Iteration with $\chi^{k-1}\wedge P$ gives
the first equality of \eqref{replace}.

This argument works whenever $M_R=o(R)$ with the same curvature
bound. For a Betti potential the estimate $M_R=O(R)$ leaves a
bounded error. Section~\ref{sec:jump} uses alternation in the
determinant to control the local boundary integrals in that case.

\smallskip\noindent\emph{Descent.}
Finally push forward and divide by the generic degree of $f$
on the chosen component.
Indeed, pairing with local smooth forms of complementary degree and using
change of variables off the branch and exceptional loci gives absolute
integrability downstairs. More explicitly, wedge with any one of the
coordinate test monomials and a local cutoff. The absolute value of
the resulting top-degree density is integrable upstairs by the
$\Omega$ bound. Its integral over the unbranched locus is the degree
times the integral of the corresponding absolute density downstairs.
On a quotient chart $[V/G]$ use $V\times_{\Xbar}\overline W$
with all sheets included. Over the inverse image of $[V/G]$ in
$\overline W$ this is a finite \'etale $G$-torsor, so the pulled-back
volume on its interior is bounded by $|G|\int_W\Omega^M$.
The map to $V$ is proper. On the inverse image of the compact test
support, pulled-back smooth forms have bounded norm for the pulled-back
background metric. This tests each coefficient without cancellation. The pushed-forward coefficient measures have
no boundary mass because $f^{-1}(\Xbar\setminus X)=E$. Thus the resulting
currents are the extensions by zero on $\Xbar$, and the projection formula
gives \eqref{replace} there.
\end{proof}
\subsection{A symplectic average}\label{sec:moment}

Kontsevich and Zorich \cite[Section~7]{KZ97pre} express a
Lyapunov sum as a ratio of integrals against a form transverse
to the Teichm\"uller disks. They ask about the cohomology class
of this form on a compactification. We work on the marked
orientation covers and keep the sign of the period density.
To compare the volume with the Lyapunov integral we remove the
two real directions of the Teichm\"uller disk from the volume form.
Wedging the resulting form with $\chi$ restores the volume up
to a factor of $a-1$. Wedging it with $\Lambda^+$ inserts the
curvature of the Hodge bundle along the disk.

Work in a flat symplectic frame and write
$\DD=\{[z]\in\proj V_\CC:H(z,z)>0\}$. We use the same notation for
forms on $\DD$ and their pullbacks by the absolute period map.
At $[z]$ let $E_z$ be the complex symplectic plane spanned by $z,\bar z$.
Using $z$ as generator of the line, we can represent holomorphic tangent vectors to
$\DD$ by vectors in
\[
 \CC\bar z\oplus E_z^{\perp_S}.
\]
The first summand is tangent to the disk $[z+t\bar z]$, $|t|<1$.
The summands are orthogonal for $H$, hence also for the projective
curvature. Write $\chi=\chi_{\rm v}+\chi_{\rm h}$ for this splitting
and put
\[
 B_0=\chi_{\rm h}^{a-2},\qquad
 P=\frac{z\wedge\bar z}{S(z,\bar z)},\qquad
 \trform=B_0\prod_{i=1}^r\theta_i .
\]
Here $P$ is the bivector of the plane normalized by $S$.
For $a=2$ we take $B_0=1$.

In full period coordinates the disk has a lift
$(z+t\bar z,Z+t\bar Z)$. This follows by applying the real linear map
$w\mapsto w+t\bar w$ to the flat charts. On its tangent at the center,
$\alpha_i(z)=\dd Z_i-b_i(\dd z)$ vanishes because
$b_i(\bar z)=\bar Z_i$. The expression also vanishes on the radial
direction, so the computation is independent of the lift.
It follows that $\trform$ annihilates both real disk directions.
We will see in the proof of Proposition~\ref{moment-integrals}
that it is closed. Cartan's formula then gives invariance along
the disk foliation. Since $\chi_{\rm v}^2=\chi_{\rm h}^{a-1}=0$, the binomial
expansion of $\chi^{a-1}$ gives
\begin{equation}\label{dis}
 \dM=(a-1)\trform\wedge\chi .
\end{equation}
In particular, for any two-form $\eta$, the ratio of $\trform\wedge\eta$ to
$\trform\wedge\chi$ is the ratio of $\eta$ to $\chi$ on the disk. Indeed $\dM$ is
nowhere zero by the local density calculation, so $\trform$ is
a nonzero top covector on the quotient by the two real disk directions.

To compute $L^+$, write $Y^+$ for the Gram matrix of a holomorphic
frame of the base Hodge bundle. Pullback to the double cover changes
its metric by a constant factor. Thus
$\Lambda^+=-\ddc\log\det Y^+$. On the disk we have
$\mathfrak{a}(t)=\mathfrak{a}(0)(1-|t|^2)$ since $H(z,\bar z)=0$.
The parameter $t$ is the Beltrami coordinate on this disk.
The metric of curvature $-4$ is $|\dd t|^2/(1-|t|^2)^2$, so its
Laplacian at the center is $4\partial_t\partial_{\bar t}$. In particular
\[
 \left.\chi\right|_{t=0,\,\mathrm{disk}}
    =-\frac{\ii}{2\pi}\,\dd t\wedge\dd\bar t,\qquad
 -\frac14\Delta_{\rm Teich}\log\det Y^+
    =-\left.\frac{\Lambda^+}{\chi}\right|_{\mathrm{disk}} .
\]
For the formula for the Lyapunov sum see
\cite[Sections~7--8]{KZ97pre} and \cite[Section~5]{Forni}.
The Kontsevich--Forni formula in the quadratic case
\cite[(3.5) and (3.10)]{EKZ} identifies the mean of this scalar
for Masur--Veech probability with $L^+$. In genus zero both sides
vanish.

\smallskip\noindent\emph{The invariant measure.}
We verify the hypotheses on the unlabelled component after
forgetting the $n_0$ ordinary markings on the base. Write
$D_0=D-n_0$ for its cone dimension. Its Masur--Veech probability
is ergodic for the geodesic flow by the theorem of Masur and
Veech, recalled in \cite[Section~1.2]{EKZ}.

For regularity one uses the canonical cover
\cite[Section~1.5, remark after Definition~1, and Section~2]{EKZ}.
Retain the preimages of simple poles as ordinary marks upstairs.
For a base of area one use $\omega/\sqrt2$ upstairs. The map to the Abelian
stratum with unordered marks is equivariant. The two signs of
$\omega$ give isomorphic marked objects by the deck involution.
The image probability $\nu_1$ is therefore invariant under
$\SL_2(\R)$ and ergodic for the geodesic flow.

Its support is exactly the area-one image. Indeed the original
measure has full support and the image is closed in the smooth
stratum. For closedness, the map of pairs constructed above is
finite, as is forgetting labels. Pulling the projective image
back to the nonzero cone and then restricting to area one gives
the assertion. Compare the closed image in
\cite[Theorem~1.1(iv)]{CMZA}. We do not use a closed immersion
of stacks after forgetting the involution. The example with
extra automorphisms above illustrates the distinction.
In a period chart each branch of the cone is open in a complex
linear subspace defined over $\R$, the minus relative space
\cite[Section~2]{CMZA}. On this branch the period coordinates
give Lebesgue measure up to a constant. Coincident germs add their
finite multiplicities, while distinct germs meet in lower dimension,
hence on a null set. The normalization separates the distinct
germs and is finite over the image. Its area-one locus therefore
maps properly and immersively to the stratum.

For the transverse density we use \cite[Section~1.2]{EKZ}.
Write $A$ for the area upstairs
and $\dd\mu$ for the cone density. Since the real Euler field
$\mathcal R$ satisfies $\dd A(\mathcal R)=2A$, the quotient
$\dd\mu/\dd A$ on $A=1$ is the restriction of
$\tfrac12\iota_{\mathcal R}\dd\mu$. Its normalization is $\dd\nu_1$.
Let $s_t$ denote dilation of the one-form by $t$.
Since $s_{\sqrt A}$ multiplies cone volume by $A^{D_0}$, we have
\[
 \dd\mu=\mathrm{const}\cdot\dd\nu_A\ud A,\qquad
 \nu_A=A^{D_0-1}(s_{\sqrt A})_*\nu_1 .
\]
It is the coarea probability on $A=1$ that we use in
\cite[Section~1.5, Conjecture~1(ii)]{EKZ} and
\cite[Definition~1.1(ii)]{EM}. After identifying area sections
by dilation, the radial coordinate with constant density is
$A^{D_0}$. In particular the coarea measure on the unit
section and the radial factor $A^{D_0-1}\dd A$ play different
roles in this disintegration.

For the short-connection estimate one can lift $\nu_1$ to the
labelled stratum by averaging uniformly over the labels. This
gives an invariant probability, since the action permutes the
choices. By Avila, Matheus and Yoccoz
\cite[Theorem~1.3]{AMY}, the probability of two nonparallel
saddle connections of length at most $\epsilon$ is $o(\epsilon^2)$.
Their theorem allows ordinary marks and does not require
ergodicity of the lifted measure. The cover has positive genus
and at least one zero or mark, even for the torus over
$\QQ_0(-1^4)$. Each maximal cylinder has a
parallel saddle connection on its boundary of length at most
its circumference. This proves condition~(iii) of
\cite[Section~1.5]{EKZ}, even without the restriction on the
moduli of the cylinders.

\smallskip\noindent\emph{Restoring the markings.}
Each connected lift obtained by labelling the singularities has
constant finite stack degree. Its normalized measure therefore
pushes forward to the same probability. On a fixed surface at
fixed scale, moving the $i$th ordinary marking gives
$\dd Z_i=2\omega$ at its positive lift. The two endpoints contribute
equally because $\iota^*\omega=-\omega$. Thus the conditional measure
on positions is a constant multiple of product flat area, with the
diagonals of measure zero. The configuration space of labelled
positions is connected, so the full fiber is used on each component.
Its total mass at fixed area is constant.
Forgetting these marks also projects Masur--Veech probability to
Masur--Veech probability. In both steps the Hodge cocycle is a
pullback, so the almost sure exponents are unchanged.
The disk ratio is integrable by the bound in \cite[(3.7)]{EKZ}
and unchanged by rotation, so we may
compute its mean on $X$. By \eqref{one} and \eqref{dis} we obtain
\begin{equation}\label{dyn}
 L^+=-(a-1)\,
 \frac{\displaystyle\int_X\trform\wedge\Lambda^+}
      {\displaystyle\int_X\dM}.
\end{equation}

\smallskip\noindent\emph{The sign of the mixed term.}
In the $i$th bivector factor send $x\wedge y$ to
$\alpha_i(x)\wedge\alpha_i(y)$ and multiply the resulting forms
in order. Applied to $P$ this gives $\theta_i$, since
$1/S(z,\bar z)=\ii/(2\mathfrak{a})$. Thus $\trform$ is the
contraction of $B_0 P^{\otimes r}$. We first compute the effect
of averaging the bivectors, then justify the average under the
two integrals.

Choose coordinates with $S$ and $J$ both standard. Put
$\mathfrak j u=-J\bar u$ on $\CC^a$, so that
$S(u,\mathfrak j u)=|u|^2$. Let $u$ be uniform on the unit sphere in $\CC^a$
and define the constant tensor
\[
 T_r=\E\big[(u\wedge\mathfrak j u)^{\otimes r}\big]
       \in(\textstyle\bigwedge^2 V_\CC)^{\otimes r}.
\]
This tensor is invariant under the unitary symplectic group $K_{\rm c}$,
which commutes with $\mathfrak j$. It is therefore invariant under
the connected complex symplectic group $G=\Sp(V_\CC,S)$, since the
Lie algebra of $K_{\rm c}$ complexifies to that of $G$.

Consider $r=2$. The two pairings of the $u$'s with the $\bar u$'s
in the fourth moment have the same weight $1/(a(a+1))$, as we
verify below. Pairing $u_b$ with $(-J\bar u)_c$ contributes
$(-J)_{cb}=J_{bc}$. The direct pairing gives $Q_{11}Q_{22}$.
In the crossed pairing, interchanging the second and fourth
one-forms gives
\[
 \sum_{b,c,d,e} J_{be}J_{dc}\,
 \alpha_1^b\wedge\alpha_1^c\wedge\alpha_2^d\wedge\alpha_2^e
 =-Q_{12}Q_{21}=-Q_{12}^2.
\]
Thus $T_2$ contracts to $(Q_{11}Q_{22}-Q_{12}^2)/(a(a+1))$.

\smallskip\noindent\emph{The compact model.}
To replace the varying plane by its average we need a primitive
that descends under changes of flat frame. We construct it on
projective space by compact group averaging and extend it to
the period domain through a common complex homogeneous space.

\begin{lemma}\label{moment}
For $a>2$ there is an $\Sp(V,S)$-equivariant tensor-valued
$(2a-5)$-form $\Gamma_r$ on $\DD$ such that
\begin{equation}\label{avg}
 (a-1)B_0 P^{\otimes r}-\chi^{a-2}T_r=\dd\Gamma_r .
\end{equation}
For $a=2$ the left side is zero.
\end{lemma}

\begin{proof}
For $a=2$ the symplectic plane is all of $V_\CC$.
Its normalized bivector is unique, so $P^{\otimes r}=T_r$.
Suppose $a>2$.
Consider the complex manifold
\[
 \mathcal Y=\{([v],[w])\in\proj V_\CC\times\proj V_\CC:S(v,w)\ne0\}.
\]
It contains two real submanifolds given by
\[
 [z]\longmapsto([z],[\bar z])\quad\text{on }\DD,\qquad
 [u]\longmapsto([u],[\mathfrak j u])\quad\text{on }\proj\CC^a .
\]
On $\mathcal Y$ use the holomorphic tensors
\[
 \widetilde P=\frac{v\wedge w}{S(v,w)},\qquad
 \widetilde\chi=\frac{\ii}{2\pi}\,\dd_1\dd_2\log S(v,w),
\]
where $\dd_1,\dd_2$ are the holomorphic exterior derivatives in the two
factors. Choose local lifts $v$ and $w$ depending only on their respective
factors. A change of either lift adds a function of that factor
alone to the logarithm, which the mixed derivative kills.
The restrictions of $\widetilde\chi$ are respectively $\chi$ and
the Fubini--Study form $\chi_c=\ddc\log|u|^2$, since the second entries
in the two maps are antiholomorphic.

To see that the tensor-valued form we wish to average is closed,
consider the map sending a pair of lines to its span $E$.
Split each tangent space of a projective
factor into motion in $\proj E$ and motion towards $E^{\perp_S}$.
The differential of the span map sends the two horizontal
components to the values of a homomorphism $E\to E^{\perp_S}$ on
$v$ and $w$. These values can be chosen freely, and its kernel
consists of the two vertical directions. In the mixed derivative
the pairing of a vertical and a horizontal direction vanishes by
symplectic orthogonality.
Put $\widetilde B_0=\widetilde\chi_{\rm h}^{a-2}$, where the horizontal
part corresponds to motion towards $E^{\perp_S}$. On $\DD$ this gives $B_0$.
The vertical and horizontal spaces have complex dimensions $2$
and $2(a-2)$, respectively. Only one vertical factor can occur
in the top power, whence
\[
 (a-1)\widetilde B_0\wedge\widetilde\chi
      =\widetilde\chi^{a-1}.
\]
Moreover $\widetilde B_0$ descends to the space of complex symplectic
two-planes. Indeed it annihilates the vertical space and gives a top
covector on $\Hom(E,E^{\perp_S})$. The construction is $G$-invariant.
The stabilizer
$\Sp(E)\times\Sp(E^{\perp_S})$ acts there with determinant one and
moves any ordered pair of distinct lines in $E$ to any other.
Thus the covector depends only on $E$. The same holds for
$\widetilde P$, the unique bivector in $\bigwedge^2 E$ pairing
to one with $S$. Choosing local holomorphic bases of $E$ gives
holomorphic descent. Hence $\widetilde B_0\widetilde P^{\otimes r}$
is closed, being pulled back from a holomorphic top form on the
open set of symplectic planes in the Grassmannian.

Restrict $\widetilde B_0\widetilde P^{\otimes r}$ to the compact submanifold and call it
$\beta_c$. With constant tensor coefficients, a class of degree $2a-4$
on $\proj\CC^a$ is determined by integration against $\chi_c$. We have
\[
 (a-1)\int_{\proj\CC^a}\beta_c\wedge\chi_c
 =\int_{\proj\CC^a}\left(\frac{u\wedge\mathfrak j u}{|u|^2}\right)^{\otimes r}
                 \chi_c^{a-1}
 =T_r .
\]
Here $\chi_c^{a-1}$ has mass one and is the projection of uniform
probability on the sphere. Hence $(a-1)\beta_c-\chi_c^{a-2}T_r$
is exact. Choose a primitive $\nu$. Since the difference is
equivariant, each $k^{-1}\cdot k^*\nu$ is a primitive of that
same difference, with $k^{-1}$ acting on the tensor values.
Integration against Haar probability on $K_{\rm c}$ therefore
gives an equivariant primitive.

To transfer the primitive, observe that every
$K_{\rm c}$-equivariant form on the compact submanifold with these tensor
coefficients extends uniquely to a $G$-equivariant holomorphic form
on $\mathcal Y$. To see this, fix a unit $u$. The compact submanifold
is the graph of an antiholomorphic isomorphism, so its real tangent
space at the pair complexifies to the tangent space of $\mathcal Y$.
Extend the value of the form there by complex multilinearity.
The compact stabilizer acts by reciprocal unit scalars on the two
lines and by the unitary symplectic group on their symplectic
complement. Its complexification is the full stabilizer
$\CC^\times\times\Sp(E^{\perp_S})$ of the pair in $G$.
This connected group fixes the extended value. The action of $G$ on
$\mathcal Y$ is transitive by symplectic basis extension. Transport by $G$
therefore defines a holomorphic form on the homogeneous space
$\mathcal Y$, as is seen using local holomorphic sections of the
orbit map. It agrees with the given form along the compact submanifold,
since $K_{\rm c}$ is transitive there by extension of a unit vector to a
quaternionic orthonormal basis.

The exterior derivative of an equivariant holomorphic form is again
equivariant and holomorphic. Its restriction is the exterior derivative
on the compact submanifold, so uniqueness shows that extension commutes
with exterior differentiation.
The differential of the extended primitive is thus
$(a-1)\widetilde B_0\widetilde P^{\otimes r}
 -\widetilde\chi^{a-2}T_r$. The first embedding is
$\Sp(V,S)$-equivariant. Restricting the primitive along it gives
$\Gamma_r$ in \eqref{avg}.
\end{proof}

\smallskip\noindent\emph{Contraction with the relative forms.}

The same contraction applies to \eqref{dis} and to the numerator
in \eqref{dyn}. The factor $a-1$ from the disk occurs in both.

\begin{proposition}\label{moment-integrals}
We have
\begin{align}
 \int_X\dM
 &=\frac{1}{(a)_r}\int_X\chi^{a-1}\det Q,\label{two}\\
 (a-1)\int_X\trform\wedge\Lambda^+
 &=\frac{1}{(a)_r}\int_X\chi^{a-2}\det Q\wedge\Lambda^+.\label{num}
\end{align}
\end{proposition}

\begin{proof}
For the contraction of $T_r$ we use the sphere moments
\[
 \E\prod_{i=1}^r u_{k_i}\bar u_{\ell_i}
 =\frac1{(a)_r}\sum_{\pi\in\mathfrak S_r}
    \prod_{i=1}^r\delta_{k_i,\ell_{\pi(i)}} .
\]
Indeed for a standard complex Gaussian with coordinate density
$\pi^{-1}\exp(-|w|^2)$, the mixed moment in one coordinate of
orders $p,q$ is $\delta_{pq}\,p!$. Independence gives the pairing sum.
The direction is uniform and independent of the squared radius,
whose density is $x^{a-1}\exp(-x)/(a-1)!$ on $x>0$. Its $r$th moment
is $(a)_r$.

Pairing a $u$-slot with a $-J\bar u$-slot gives $(-J)^t=J$ in that
order. For a pairing $\pi$ leave the odd slots in place and permute only
the even slots by $\pi$. Each slot contains a one-form, so this
reordering gives $\operatorname{sgn}(\pi)$. The contraction is therefore
\[
 \frac1{(a)_r}\sum_{\pi\in\mathfrak S_r}
       \operatorname{sgn}(\pi)\prod_i Q_{i,\pi(i)}
   =\frac{\det Q}{(a)_r}.
\]
When $a=2$ the equality of tensors is pointwise, giving
$\det Q=(r+1)!\prod_i\theta_i$ directly. In particular the
determinant of these two-forms does not require $r\le a$.
For $a=2$ both identities now follow from \eqref{dis}.

For $a>2$, pull back the primitive $\Gamma_r$ of Lemma~\ref{moment}
by the period map and contract with the $\alpha_i$. Equivariance makes the result a global
$(2M-3)$-form $\gamma$ on $X$, where $M=\dim_\CC X$.
We take the real part after contraction, since the difference
of forms to be integrated is real.
In a flat frame the inserted one-forms are closed. Thus
\eqref{avg} gives the following identity of forms on $X$,
also valid with $\gamma=0$ when $a=2$.
\begin{equation}\label{primitive}
 (a-1)\trform=\frac{\chi^{a-2}}{(a)_r}\det Q+\dd\gamma .
\end{equation}
Exactness alone does not justify integration on $X$. To bound
the primitive, choose at each point a real
symplectic frame adapted to the Hodge structure with first pair
$\Re z/\sqrt{\mathfrak{a}},\Im z/\sqrt{\mathfrak{a}}$. Indeed these vectors are exchanged
up to sign by the Hodge star and have symplectic pairing one.
The Hodge metric and the projective line then have fixed coordinates.
By equivariance the components of $\Gamma_r$ there are fixed as well.
This choice of frame is used only for the pointwise estimate.
In this frame a tangent vector at the period line is represented by
$\pr_{z^\perp}\nabla_v z/\sqrt{\mathfrak{a}}$, with squared norm $T(v)$.
The period map is holomorphic, so the same estimate controls the
underlying real derivative and its conjugate. Lemma~\ref{major}
therefore bounds every factor of the pullback and every inserted
$\alpha_i$ in the required norms. Thus $\gamma$ and its differential have
bounded $\Omega$-norm on the alteration of Section~\ref{sec:analysis}.
In particular Lemma~\ref{cutoff} gives $\dd\ol{\gamma}=\ol{\dd\gamma}$.
We shall use this assertion for the transverse class in
Section~\ref{sec:jump}.
For $\eta=\chi$ or $\Lambda^+$ the same holds for
$\gamma\wedge\eta$ and $\dd\gamma\wedge\eta$. Lemma~\ref{cutoff}
gives $\ol{\dd\gamma\wedge\eta}=\dd\ol{\gamma\wedge\eta}$.
Pairing this current with $1$ on $\Xbar$ gives zero. For
$\eta=\chi$ we obtain \eqref{two} by \eqref{dis}, and for
$\eta=\Lambda^+$ we obtain \eqref{num}.
\end{proof}

\section{Intersection classes and vertical divisors}\label{sec:boundary}

By Proposition~\ref{moment-integrals} and \eqref{replace}, the volume
in \eqref{two} pairs $[\ol{\det Q}]$ with $\xi^{a-1}$, while the
Hodge integral in \eqref{num} pairs it with $\xi^{a-2}\lambda^+$.
We want to replace the class of the extended determinant by the
determinant of the extended classes. The power of $\xi$ determines
which boundary strata we must examine for each comparison.

\subsection{The power of the tautological class}

Let $\widehat\Gamma$ be the dual graph of a nodal cover, with its deck action, and put
\[
 b=\dim H_1(\widehat\Gamma,\R)^- .
\]
This is the anti-invariant toric rank. The graph cycles are dual to the span of the
vanishing circles. Indeed the relations among the oriented circles are the boundary
relations of the normalization components. Smoothing nodes contracts the corresponding edges. The resulting
map on graph homology is surjective, since one can join the ends
of a lifted path inside each connected piece that was contracted.
The same holds on the minus parts by averaging with the sign of
the involution. Thus $b$ cannot decrease under specialization.

A vertical divisor has two levels at its general point. A horizontal divisor has one
level and a single horizontal node downstairs. These are the divisorial degenerations
in the multi-scale coordinates \cite[Propositions~1.2 and 1.3]{CMZA}. We shall use two open sets. Let
\[
 Z_1=\{b\ge1\},\qquad
 Z_2=\{b\ge2\}\ \cup
 \bigcup_{\substack{E\ \mathrm{vertical}\\ b(E)>0}} E,\qquad
 U_i=\Xbar\setminus Z_i .
\]
Here $b(E)$ is the generic rank. Specialization makes the $Z_i$
closed and gives $U_1\subset U_2$. The volume comparison will
take place on $U_1$. For the Hodge integral we must also treat the
rank-one points of $U_2$, which lie off every vertical divisor of
positive generic rank.

\begin{lemma}\label{vanish}
We have $\xi^a=0$ on $\Xbar$. On a smooth proper model of the
closure of a boundary stratum of
generic toric rank $b$ we have $\xi^{a-b}=0$.
For a vertical divisor let $a_t$ be the real dimension of the
anti-invariant absolute cohomology of all smooth top components
taken together. Then $a_t$ is even, $2\le a_t\le a-2b$, and
$\xi^{a_t}=0$ on a smooth proper model of the divisor.

For $i=1,2$, two cohomology classes on $\Xbar$ that agree on
$U_i$ have the same pairings against $\xi^{a-i}$ times any class
of complementary degree.
\end{lemma}

\begin{proof}
We include the open stratum in the argument by taking its graph to
have one vertex and no edges, with $b=0$. First pass to a proper
generically finite cover of the stratum closure on which the
persistent nodes, their branches and the normalization components are labelled. Such a
cover is obtained by normalizing a component of the labelled
gluing correspondence dominating the stratum closure.
The involution permutes the paired branch sections as prescribed
on a dense open, hence throughout by separatedness.
Partially normalize the family equivariantly at these nodes,
retaining any further nodes. For the
anti-invariant Hodge bundles of the original and partially normalized family there is
an exact sequence
\[
 0\longrightarrow\Ecal_0\longrightarrow\Ecal\longrightarrow
     H_1(\widehat\Gamma,\CC)^-\otimes\cO\longrightarrow0.
\]
The last map takes residues. Opposite residues on the two branches and the residue
theorem on each connected piece give exactly the cycle condition. Indeed, in the normalization sequence for $\cO$ the map from
constants on the pieces to the values at the nodes is the graph
coboundary. The pieces remain connected under further degeneration.
Thus this map has constant rank, and relative duality gives the
displayed sequence in families. In particular $\rank\Ecal_0=a/2-b$.

We use the Hodge relation $c(\Ecal_0)c(\Ecal_0^\vee)=1$. Indeed Mumford's relation
\cite[Corollary~5.3 and (5.4)]{Mum} holds for the full Hodge bundles of the partial normalization and of its
quotient. Apply the relation on each connected piece, retaining
the cut branches as markings. In genus at least two one can forget
the marks and stabilize without changing the Hodge bundle. In
genus one retain one mark and pull back from $\ol{\mathcal M}_{1,1}$,
where the square of the Hodge class is zero. In genus zero the
Hodge bundle is zero. Pullback identifies the Hodge bundle of the
quotient of the partial normalization with the invariant summand
upstairs. At nodes this follows from the logarithmic frame
calculation in Section~\ref{sec:forms}.
Here we cut all the lifts of each persistent node, so the quotient
of the partial normalization is the partial normalization downstairs.
If two pieces are exchanged, their invariant Hodge bundle is the
diagonal copy of the bundle on one piece. Dividing the two relations
gives the assertion. For the analogous general statement on
weight-one variations see \cite[Theorem~1.1]{EV}.

Thus $\Ecal\oplus\Ecal_0^\vee$ has rank $a-b$ and total Chern class one. The stable differential on the cover is anti-invariant and is
nonzero on at least one component of every fiber. It gives a
subline $\cO(-1)$ of this bundle, with locally free quotient. The quotient has
total Chern class $(1-\xi)^{-1}$ and rank $a-b-1$. Its missing Chern class in degree
$a-b$ gives the first vanishing.

For a vertical divisor label the persistent nodes and components as
above. The stable differential has zero residue at the cut nodes. It
vanishes on the lower pieces. Both statements persist over the closure,
since they are vanishings of bundle maps on a dense open set. For the
second statement first use the residue assertion to factor the
tautological line through $\Ecal_0$, then project to the lower summands.
The nonzero line is thus in the top summand $\Ecal_t$. Applying the
argument to $\Ecal_t\oplus\Ecal_t^\vee$ gives $\xi^{a_t}=0$.
Since $1\le\rank\Ecal_t=a_t/2\le\rank\Ecal_0=a/2-b$, this also
gives the bounds on $a_t$. These arguments on
labelled covers prove the claimed vanishings on smooth proper models
by pullback to a common resolution and division by the degree.
In Section~\ref{sec:levels} we use this vanishing on vertical
divisors and restrict it to deeper intersections. The local
passage parameters there show that each such divisor is smooth.

It remains to show that $\xi^{a-i}$ vanishes over the omitted
set $Z_i$ after alteration. Fix
$i\in\{1,2\}$, use the smooth projective alteration $f$ of
Section~\ref{sec:analysis} and put $Z_W=f^{-1}(Z_i)_{\mathrm{red}}$.
On a stratum with $b\ge i$ the vanishing of $\xi^{a-b}$ kills
$\xi^{a-i}$. For $i=2$ the additional vertical divisors have
$a_t\le a-2$, so the top-level vanishing applies. In particular,
when $a=2$, $Z_2$ is empty. The vanishings apply to resolutions of the components of $Z_W$,
including those whose images lie in smaller strata. For each
component choose a stratum of rank at least $i$ or, for $i=2$,
one of the indicated vertical divisors whose closure contains
its image. Use the persistent nodes of this chosen graph. Pull
back its proper labelling correspondence, take a dominating
multisection and resolve. The exact sequences and the subline argument
still apply to this family with its persistent nodes.

Vanishing on each component must still be transferred to the
union. Let $\widetilde Z_W$ be the disjoint union of smooth proper
resolutions of its irreducible components and put $k=2(a-i)$. Since
$\overline W$ is smooth, $Z_W$ is proper and
$\widetilde Z_W\to Z_W$ is proper, surjective and has smooth
source, \cite[Proposition~8.2.7]{Deligne} gives
\[
 \ker\bigl(H^k(\overline W)\longrightarrow H^k(Z_W)\bigr)
 =
 \ker\bigl(H^k(\overline W)\longrightarrow H^k(\widetilde Z_W)\bigr).
\]
The proposition applies with rational coefficients and hence also
over $\R$. Thus $f^*\xi^{a-i}$ restricts to zero on $Z_W$. A difference
of classes as in the lemma pulls back to a class vanishing off $Z_W$.
By the support sequence and duality its cap product with the
fundamental class comes from the homology of $Z_W$. Its pairing with
$f^*\xi^{a-i}$ times any further class is zero. The projection formula
gives the same vanishing downstairs, component by component.
\end{proof}

\subsection{The extension of a single pairing}

For each vertical divisor $E$ with generic $b=0$ orient the edges of its generic
graph upstairs and let $m_e$ be the order of the smoothing function of edge $e$ along
$E$, in an orbifold chart. Denote the vertex carrying $P$ by $v(P)$. There is a
unique flow $f_i$ such that
\[
 f_i\in C_1(\widehat\Gamma,\R)^-,\qquad
 \partial f_i=[v(P_i^+)]-[v(P_i^-)] .
\]
Existence follows from connectedness by projecting a path to its anti-invariant part.
Uniqueness follows from $b=0$. Put
\begin{equation}\label{flow}
 G^{E}_{ij}=\sum_e m_e f_i(e)f_j(e),\qquad
 \mathbf C_{ij}=2\delta_{ij}\psi_i-\sum_E G^{E}_{ij}[E].
\end{equation}
Here $G^{E}$ is a real Gram matrix and $\mathbf C$ is a matrix
of divisor classes. The sum is over the vertical divisors just described. Changing the orientation of an edge reverses both coefficients in
its summand. The matrix also descends through permutations of the
edges, since the marked lifts and their order are fixed and the flow
is unique.

\begin{lemma}\label{degree2}
On $U_2$ the curvature classes satisfy
\[
       [\ol{Q_{ij}}]|_{U_2}=\mathbf C_{ij}|_{U_2}
                \quad\text{in }H^2(U_2,\R).
\]
\end{lemma}

\begin{proof}
We will identify the curvature with the Chern class of a line
bundle and compute its boundary coefficients on transverse
disks. To recover the class on $U_2$, we use injectivity of
restriction in degree two after removing a closed analytic set
of complex codimension at least two.
Indeed the Borel--Moore homology of such a set in real degree
$2\dim_\CC U_2-2$ vanishes by dimension, and the claim follows
from the support sequence and duality. We may thus omit all
intersections of boundary branches.

Let $D'=\sum_i c_i(P_i^+-P_i^-)$ for integers $c_i$. On the smooth family equip
$\cO(D')$ with the fiberwise Arakelov metric. Its inverse Deligne self-pairing is the
pullback by the Abel--Jacobi section of the diagonal Poincar\'e bundle with its
canonical metric \cite[(9.6)]{dJ}. To check the normalization, write $w=\sum_i
c_iw_i$ for the lift in normalized periods. The negative logarithm of the squared
norm of the diagonal Poincar\'e frame is
\[
                  4\pi(\Im w)^tY^{-1}\Im w
\]
up to a pluriharmonic function. Indeed the diagonal line is the rigidified square of
a symmetric theta line. The square has lattice multiplier $\exp(-2\pi\ii n^t\Pi
n-4\pi\ii n^tw)$ under $w\mapsto w+m+\Pi n$ for integral $m,n$. Its squared modulus
is the exponential of the change of the displayed potential. The resulting metric has
invariant curvature on each fiber and unit norm at the origin, characterizing the
rigidified metric. This is the family version of \cite[Proposition~3.1]{dJ}. By
\eqref{betti} the curvature is $c^tQc$, since the invariant part of the lift
contributes zero. For $\hat g\ge2$ this also agrees on the smooth
locus with twice the pullback in \cite[Theorem~11.5]{HainNF}.
Indeed, with weights $c_i,-c_i$ and total weight zero, the
coefficient at each lifted cotangent class there is $c_i^2/2$.
The factor two comes from the square of the theta line.

The inverse pairing has a Lear extension, that is, a rational line bundle extension
whose metric is continuous after taking a suitable power, away from a locus of
codimension at least two \cite[Theorems~1.3 and 12.2]{dJ}. One can apply the
extension theorem on smooth algebraic charts and descend by
uniqueness. At a general point of each boundary component the
continuous metric restricts to a Lear extension on a transverse
disk, again by uniqueness. At a crossing one must allow for a
height jump under restriction to a disk, as in
\cite[Theorem~1.4]{BHJump}. In the quasisplit semistable case
\cite[Theorem~7.8]{BieHdJ} expresses this jump as the difference
between the graph energy for all parameters together and the
sum of the separate energies.

On this open set its curvature current is the extension by zero
of $c^tQc$. Indeed the negative logarithm of the
squared norm of a local frame is continuous and plurisubharmonic, by semipositivity
on the interior and removability. Its curvature gives no mass to the divisor. To see
this, slice in each coordinate direction. The corresponding diagonal second
derivative is the integral of the one-variable Laplacians over the other coordinates,
by Fubini applied to test functions. A locally bounded subharmonic function has no
atom in its Laplacian. This proves the assertion for the trace measure and thus for
the positive current.

We compute the class on transverse disks. By \cite[Proposition~14.1]{dJ}, the
extension of the inverse pairing is the inverse algebraic pairing of the section
divisors \emph{minus} the graph Green energy of their multidegree times the boundary
divisor. Equivalently, on the regular semistable model the
admissible pairing adds the graph energy to the algebraic pairing
\cite[Theorem~2.2 and Corollary~7.5]{HdJ}. Inversion changes the
sign. Here the identification
on the punctured disk is fixed. In the terminology of
\cite[Proposition~12.1]{dJ} the graph energy is the coefficient of
$\log|t|$ in the logarithm of the norm of an algebraic frame before
inversion. Explicitly, if the energy is $g_0$ and $s$ is an
algebraic frame of the inverse pairing, then
$-\log\|s\|^2=2g_0\log|t|+O(1)$. Thus $t^{g_0}s$ has bounded
log norm, after clearing denominators. This specifies the order
of the comparison map, even though
the abstract Picard group of a disk is zero. To see that these orders
give the divisor on the chart, clear denominators and expand the
transition function on a punctured polydisc in the transverse parameter.
The coefficients below the computed order vanish on general transverse
disks, hence vanish identically. The inverse comparison gives the opposite order.
If $\widehat f$ denotes the family of covers, the algebraic part
of the inverse pairing has first Chern class
\[
 -\widehat f_*\bigl((D')^2\bigr)
 =\sum_i c_i^2\bigl(\psi_{P_i^+}+\psi_{P_i^-}\bigr)
 =2\sum_i c_i^2\psi_i
\]
by disjointness, self-intersection of the sections and \eqref{pull}.

For the graph term, subdivide each edge into $m_e$ edges of unit length. The
multidegree $d'$ of $D'$ is zero on the new vertices. Solve $\partial\partial^t u=d'$
with zero mean. The energy is $u^td'=\|\partial^tu\|^2$. The solution is
anti-invariant by uniqueness. At a vertical divisor in $U_2$, the flow $\partial^tu$ is
therefore $\sum_i c_i f_i$, repeated on the subdivisions. Its energy is $c^tG^{E}c$,
since a flow that is constant along a subdivided edge contributes
$m_e$ times the square of that constant.

At a general horizontal divisor the single node downstairs has two lifts, since a
double pole has even order. Orient both edges using the same branch downstairs, also
for a loop. The residues of $\omega$ on those branches are opposite and nonzero. They
give a nonzero anti-invariant cycle by the residue theorem on the normalization
components. The anti-invariant edge space is one-dimensional, so its entire boundary
map is zero. Connectedness gives $C_0(\widehat\Gamma,\R)^-=0$. Every pair of marked
lifts thus lies on the same component, and the energy is zero. Polarization proves
the lemma.
\end{proof}

Passing from a single pairing to the determinant requires control
at crossings. On $U_1$ every vanishing circle has zero projection
to the minus part, which removes all logarithmic terms there.

\begin{proposition}\label{volumecomparison}
We have
\[
 \int_X\chi^{a-1}\det Q
       =\int_{\Xbar}\xi^{a-1}\det\mathbf C .
\]
\end{proposition}
\begin{proof}
Split the normalized periods in \eqref{logs} into the two
eigenspaces of the involution as in Section~\ref{sec:analysis}.
The real homology lift in the invariant summand is locally flat
and makes no contribution to the curvature. In the minus part
each $c_e$ projects to zero by the graph description of $b$,
so both logarithmic sums in \eqref{logs} vanish. The limiting
imaginary period matrix is positive definite by the period
pairing on the normalization. Thus \eqref{betti} and polarization
extend every entry smoothly to $U_1$. The extension by zero of
their determinant there is the ordinary determinant of these
smooth extensions, since boundary divisors have measure zero.

Lemma~\ref{degree2} now gives
$[\ol{\det Q}]|_{U_1}=\det\mathbf C|_{U_1}$.
By \eqref{replace} the integral on the left pairs
$[\ol{\det Q}]$ with $\xi^{a-1}$. Lemma~\ref{vanish} with
$i=1$ permits the replacement under this integral.
\end{proof}

When $r=1$ the determinant is already a single entry, so
Lemma~\ref{degree2} works on $U_2$ without a product comparison.
For $r\ge2$ the extension of a product at rank one is a separate
issue, which we take up in Section~\ref{sec:jump}.
\subsection{The vertical terms}\label{sec:levels}

The vertical corrections in \eqref{flow} disappear from both
integrals. The reason is a relation between the dimension of the
top level and the rank of the flows through the cut below it.
An unramified attachment contributes one relative period and
one pair of edges. Each top component downstairs whose cover
splits costs one dimension in both counts.

A \emph{passage} is a cut between consecutive levels. Let $Y$
be an irreducible component of the intersection of $L\ge1$
distinct vertical divisors. We need to keep track of which
levels can supply a given class on $Y$. The cotangent classes
are local to one level. A normal class involves two adjacent
levels, and its restriction to a further splitting depends on
which side of the passage is split.

\begin{lemma}\label{levelmodel}
At a general point of $Y$ the graph has $L$ passages and no
horizontal edges. The divisors meet transversely along $Y$.
Label the graph upstairs by $\Gamma$ and number its levels
$0,-1,\ldots,-L$. For each $u$ let $e_u$ be the dimension of
the minus period space of level $u$ with the global residue
condition imposed, before projectivization. There are proper irreducible
level spaces $Y_u$ of dimension $e_u-1$ and a smooth proper
model $\widetilde Y$ with dominant generically finite maps
$c:\widetilde Y\to Y$ and $p:\widetilde Y\to\prod_uY_u$.
The marked
curves of the factors pull back to the pieces obtained by
cutting the labelled nodes of $\Gamma$.
\end{lemma}

\begin{proof}
By Lemma~\ref{mixed}, each passage has an independent parameter
and so does each orbit of horizontal nodes. Distinct passages
give distinct two-level graphs. Indeed, the sum of $2g_v-2+n_v$
over the vertices above a cut, with $n_v$ counting markings and
incident half-edges, is unchanged by contractions on either
side. By stability it increases strictly as the cut moves down.
Thus a vertical divisor has only one local branch at any of its
points. The prescribed divisors impose distinct coordinate
equations, even at a mixed boundary point. Every other parameter
can be made nonzero while these equations hold, which proves
the assertions about the general graph and transversality.
Compare \cite[Proposition~3.2 and Corollary~3.3]{CMSL} for graphs
without horizontal edges and \cite[Corollary~1.8]{BDG} for linear
loci whose equations cross no horizontal nodes.

Keeping just the highest passage preserves the top vertices
and all their incident edges, including those that skip levels.
The smoothing function of each such edge still contains a
positive power of the highest passage parameter. The connected
pieces strictly below the cut coalesce into the bottom vertices.

Start with the simple cover of the ambient Abelian boundary
stratum \cite[Proposition~4.4 and its proof around (29)]{CMZC}.
We use the finite cover of the stratum and the maps to the
level spaces. Generic finiteness for our product of level
images is checked below. The simple cover labels the cut branches
and projects to the ambient level spaces, with a single
projectivization on each level, even if disconnected. Write
$D_\Gamma^s$ for the normal cover constructed there. In the diagram
below $i$ forgets the chosen involution.
\begin{equation}\label{common}
\begin{tikzpicture}[baseline=(mid.base),every node/.style={font=\small},
  arr/.style={-{Stealth[length=1.5mm]}}]
 \node (tl) at (-3.35,0) {$Y$};
 \node (mid) at (0,0) {$\widetilde Y$};
 \node (tr) at (3.55,0) {$\prod_u Y_u$};
 \node (bl) at (-3.35,-1.35) {$D_\Gamma^{\rm amb}$};
 \node (bm) at (0,-1.35) {$D_\Gamma^s$};
 \node (br) at (3.55,-1.35) {$\prod_u B_u^{\rm amb}$};
 \draw[arr] (mid)--node[above]{$c$}(tl);
 \draw[arr] (mid)--node[above]{$p$}(tr);
 \draw[arr] (bm)--node[below]{$a_\Gamma$}(bl);
 \draw[arr] (bm)--node[below]{$(b_u)_u$}(br);
 \draw[arr] (tl)--node[left]{$i$}(bl);
 \draw[arr] (mid)--node[left]{$\alpha$}(bm);
 \draw[arr] (tr)--node[right]{$\prod_u j_u$}(br);
\end{tikzpicture}
\end{equation}
Choose one lift of the geometric generic point of $Y$ in
$Y\times_{D_\Gamma^{\rm amb}}D_\Gamma^s$. Resolve the normalization
of its closure to obtain $\widetilde Y$. Finiteness and
surjectivity of $a_\Gamma$ give the assertion about $c$.
Take $Y_u$ to be the reduced closed image of $b_u\alpha$,
with inclusion $j_u$. This defines $p$.

The curve identifications come from cutting the persistent
nodes on the simple charts. In a refinement, the smoothing
monomial at each such node still contains the corresponding
passage parameter. Both branches become marked sections and
all new nodes within the old level are retained. The number
of special points on each component is unchanged, so there
is no stabilization to perform. These are the marked curves
of the level maps in \cite[(29)]{CMZC}. To see that the generic
identification extends on $\widetilde Y$, work with each labelled
connected piece. The relative isomorphism space of the two
stable pointed curves is finite over the base, by stability
and separatedness. The closure of the generic section is finite
and birational over the normal base, hence isomorphic to it.
In particular the cotangent lines at the marks acquire no
exceptional correction.

We use the involution
on the generic cover to compute dimensions. We will need no
choice of an involution on the separate compactified factors.

Fix the labels, involution and an admissible matching locally
on this branch. We give the dimension count for the level
period spaces of \cite[Proposition~2.1]{CMZA}. Write $a_u$ for
the absolute minus dimension on level $u$, $r_u$ for the number
of original pairs of lifts there, and $n_u^\downarrow,n_u^\uparrow$
for the numbers of pairs of edges leaving the level downwards
and upwards. Put
\[
 h_u=\dim H_0(\Gamma_{=u},\R)^-,\qquad
 s_u=\dim H_0(\Gamma_{>u},\R)^- ,
\]
using the induced subgraphs upstairs. There are no horizontal
edges. The relative endpoint contribution is
$r_u+n_u^\downarrow-h_u$. Indeed each component has a marked
nonpole or a downward attachment, by stability and the order
equation, so restriction on functions is injective.

For the residues collapse each connected piece above $u$ to
a vertex, then add level $u$ and its upward edges. The residue
theorem on each new vertex and the global residue condition
on each collapsed vertex say that the residue chain has zero
boundary. Taking the minus part of the graph sequence gives
\[
 e_u=a_u+(r_u+n_u^\downarrow-h_u)
       +(n_u^\uparrow-s_u-h_u+s_{u-1}).
\]
The $s_u$ terms telescope, with $s_0=s_{-L-1}=0$ since the
first graph is empty and the last connected. Since $b=\sum_u(n_u^\uparrow-h_u)$ and
$\sum_u a_u=a-2b$ by normalization, we obtain $\sum_u e_u=D$.

To bound the dimension of $Y_u$, take a marked period chart at
a general point of the level image. For each choice of the
involution on the cut pieces its action on the local system is
constant. The period vector lies in the minus space with the
residue equations counted above. Stability leaves only finitely
many choices locally. Each level has a nonzero period vector
and one common scaling, including when its curve is disconnected.
Thus $\dim Y_u\le e_u-1$. Given the projective data on all levels, only
finitely many labels, gluings, prong matchings and lifts to
the normalization remain at a general point. Hence it is the map $p$ to the
product that is generically finite onto its image. The individual
projections can have positive-dimensional fibers. We obtain
\[
 D-1-L=\dim\widetilde Y=\dim p(\widetilde Y)
       \le\sum_u\dim Y_u\le\sum_u(e_u-1)=D-1-L .
\]
Equality gives the claimed dimensions and dominance onto
the irreducible product. This argument concerns the factors
of one branch, as in \cite[Proposition~3.4, Lemma~7.1 and
diagram~(45)]{CMSL} and \cite[Theorem~1.2]{Ben}. Projection to
the union over all adjacency data need not be surjective
\cite[proof of Lemma~7.7]{CMSL}.
\end{proof}

The $Y_u$ may be singular. We use only the vanishing of their
real cohomology above twice their complex dimension, which
follows by passage to the coarse spaces since stabilizers are
finite. On the smooth stack $Y$ pullback by $c$ is injective.
Indeed, with $d_c$ its positive stack degree, the projection
formula gives
\[
 d_c\int_Y\beta\,\rho
   =\int_{\widetilde Y}c^*\beta\,c^*\rho
\]
for every complementary class $\rho$. We need no factorization
of $\rho$ through $p$.

Put $p_u=\pr_u p$. On the ambient level space $B_u^{\rm amb}$
let $\eta_u^{\rm amb}$ denote the first Chern class of the line
generated by the one-form. On $Y_u$ put
\[
 \eta_u=j_u^*\eta_u^{\rm amb},\qquad
 \Delta_u=j_u^*\Delta_u^{\rm amb},\qquad
 \Delta_u^{\rm amb}=\sum_F\ell_F[F].
\]
The sum runs over vertical divisors of $B_u^{\rm amb}$, weighted
by the least common multiple of the prong numbers at that
splitting, with $\operatorname{lcm}(\varnothing)=1$. We pull
back the weighted Cartier class with all multiplicities.
The two terms attached to a passage have different behavior
under refinement. The upper term follows the last sublevel
above the passage, the lower term the first one below it.

\begin{lemma}\label{levellines}
In \eqref{common}, $c^*\xi=-p_0^*\eta_0$, and $c^*\psi_i$
comes from the factor carrying the mark. Let $E'$ impose the
passage from $u$ to $u-1$, with normal line $N_{E'}$ in $\Xbar$.
Let $\ell$ be the least common multiple of the prong numbers
of all edges upstairs crossing this passage. Then
\begin{equation}\label{weighted}
 \ell\, c^*c_1(N_{E'}|_Y)
 = -p_u^*(\eta_u+\Delta_u)
   +p_{u-1}^*\eta_{u-1}.
\end{equation}
In particular only the highest passage can contribute a normal
class of positive degree on $Y_0$.
\end{lemma}

\begin{proof}
By \eqref{pull}, $\psi_i$ can be computed at either of the
unramified lifts. Cutting the persistent nodes leaves the
section and its cotangent line unchanged. For the other
classes we first compare lines on the ambient simple cover,
then pull the comparison back to $\widetilde Y$. This order
matters because the image of $\alpha$ can have positive
codimension.

\smallskip\noindent\emph{The line on one level.}
Write $\eta_u^\Gamma$ for the first Chern class of the line
of differentials on level $u$ on the full graph. Write
$T_u^\Gamma$ for the class of its weighted further splittings,
with weights computed in the full graph as in \cite[(57)]{CMZC}.
We claim on $D_\Gamma^s$ that
\begin{equation}\label{two-lines}
 a_\Gamma^*\eta_u^\Gamma=b_u^*\eta_u^{\rm amb},\qquad
 a_\Gamma^*T_u^\Gamma=b_u^*\Delta_u^{\rm amb}.
\end{equation}
Here we compare rational line bundles, clearing the characters
of the finite chart groups by a common tensor power when needed.
The first comparison is given for a boundary divisor in
\cite[Proposition~4.9, (34)]{CMZC} and used for several passages
in \cite[proof of Theorem~1.5, after (65)]{CMZC}.

Over the open stratum of type $\Gamma$ cutting the curve
identifies the two lines. At the generic point of a boundary
divisor on a simple chart, take a smooth auxiliary section on
the highest surviving sublevel of $u$, away from all zeros,
poles, markings and nodes. We may pass to an \'etale
neighborhood to do this. By the definition preceding
\cite[Remark~4.8]{CMZC}, the full level line uses the form on
that sublevel. The factor line uses the same form on the
same marked piece. Evaluate local generators at the section
in the same relative coordinate. Both coefficients are units.
Their quotient is the comparison on the open stratum, so both
the comparison and its inverse have order zero. A horizontal
node or a split on a different level leaves the argument
unchanged.

Finiteness of $a_\Gamma$ implies that every prime divisor of the
simple cover lying over the boundary maps onto a divisor there.
This exhausts the valuations that have to be checked. Normality extends the
isomorphism, and uniqueness on the dense open stratum makes it
independent of the auxiliary section and equivariant for the
chart groups. For $u=0$ this identifies the dual top line
with the pullback of the line defining $\xi$.

\smallskip\noindent\emph{The weights and the normal line.}
The second equality of \eqref{two-lines} is \cite[(59)]{CMZC}.
To see the multiplicities, let $S$ be the splitting parameter on
the level chart and $T$ the corresponding full passage parameter.
At a general point of the splitting choose one smooth section
on each side of the new cut, away from special points and zeros.
In fixed local coordinates take the ratio of the lower and upper
values of the old level differential off the cut. Each rescaled
value is a unit. Thus the same ratio is a unit times
$S^{\ell_{\rm lev}}$ on the factor chart and a unit times
$T^{\ell_{\rm full}}$ on the full chart. This comparison also
works when no edge of the factor crosses the cut. On the common
chart it gives
\[
 \ell_{\rm lev}\operatorname{ord}S
    =\ell_{\rm full}\operatorname{ord}T .
\]
An edge skipping the level may occur only in the second least
common multiple. The equality at every such divisor gives
equality of the pulled-back Cartier divisors by normality.
Consequently \eqref{two-lines} can be pulled back along
$\alpha$, retaining all ramification multiplicities.
For instance, if an exceptional divisor of $\widetilde Y$ maps
to the intersection of several splitting divisors, take their
local equations $S_i$ on a common factor chart. The order of the
pullback of $\prod_i S_i^{\ell_i}$ there is
$\sum_i\ell_i\operatorname{ord}((b_u\circ\alpha)^*S_i)$. This follows
from the equality of Cartier divisors already proved on the
ambient simple cover. No assertion about the codimension of
the image of this exceptional divisor is needed.

The ambient passage parameter restricts to a unit times the
passage parameter on our fixed chart by Lemma~\ref{mixed}.
This identifies the conormal lines equivariantly, also at
mixed boundary points. By transversality we can impose this
passage last. The normal formula \cite[Proposition~7.5, (58)]{CMZC}
therefore reads
\[
 \ell\,c^*c_1(N_{E'}|_Y)=
 \alpha^*a_\Gamma^*
       \bigl(-\eta_u^\Gamma-T_u^\Gamma+\eta_{u-1}^\Gamma\bigr).
\]
For the sign, divide the ratio of lower to upper scale by
the $\ell$th power of the local passage equation. Its leading
coefficient is a section of the lower line tensored with the
dual upper line and the $\ell$th power of the conormal.
With both scales measured at the highest surviving sublevels,
splitting the upper level inserts the factor
$T^{\ell_{\rm full}}$. Splitting the lower one leaves its
highest scale unchanged. The divisor of the coefficient is
therefore the weighted upper splitting divisor. Solving for
the normal class subtracts this divisor. Equivalently, on the
ambient boundary the coefficient has class
$\eta_{u-1}^\Gamma-\eta_u^\Gamma-\ell c_1(N_{\rm amb})$,
where $N_{\rm amb}$ is the normal line of the cut imposed
last. Substitution of
\eqref{two-lines} and $b_u\alpha=j_up_u$ proves \eqref{weighted}.

\smallskip\noindent\emph{Restriction to a refinement.}
Suppose that level $u$ is replaced by a block running from $v$
at the top to $w$ at the bottom in a refined graph $\Gamma'$.
With pullbacks to a common labelled chart understood, the rule is
\begin{equation}\label{ends}
 \eta_u^\Gamma\big|_{\Gamma'}=\eta_v^{\Gamma'},\qquad
 (\eta_u^\Gamma+T_u^\Gamma)\big|_{\Gamma'}
     =\eta_w^{\Gamma'}+T_w^{\Gamma'} .
\end{equation}
For a single split write $+,-$ for the two new levels,
$m$ for the new full weight and $N$ for the new normal line.
The first equality follows from the evaluation above. In the
second we must include the self-intersection of the new divisor.
Each remaining summand of $T_u^\Gamma$ meeting this
chart splits one of the two new levels. Suppressing the superscript $\Gamma'$ gives
\[
 T_u^\Gamma\big|_{\Gamma'}
   = T_+ + T_- +m c_1(N)
   = T_-+\eta_- -\eta_+ ,
\]
by the normal formula for the new cut. This is the restriction
calculation of \cite[Lemma~7.6 and Corollary~7.7]{CMZC},
compare \cite[Proposition~4.4 and Lemma~4.6]{CMSL}.
Every old cut retains its crossing edges and their prong
numbers. A split strictly inside a block changes neither of
its extremes. A split at an extreme replaces exactly that
extreme by the corresponding outer sublevel. The same rule
for a one-level block follows from the two equalities just
proved. Iterating proves \eqref{ends} independently of the
order of insertion. Thus an old normal class always uses the
last level above its cut and the first below. Further horizontal
nodes merely restrict these identities.
\end{proof}

For example, take three rational components $A,B,C$ in descending
order, with edges $AB,AC$, in $\QQ_0(2,0^3,-1^6)$. Place all
six poles on $A$, with orders $0,2$ at the attaching points.
On $B,C$ take $(\dd x)^2$ and $x^2(\dd x)^2$, respectively,
with the nodes at infinity. Mark $0,1$ on both components.
The square roots below have zero residues at infinity, and the
two lifts of each edge admit equivariant prong matchings.
The prong numbers upstairs are $1,2$. The full smoothing monomials
are $t_1^2$ and $t_1t_2$. Indeed a twist $(a,b)$ preserves
the matching precisely when $a+b$ is even, whereas simple
twists form $2\Z\oplus2\Z$. The nontrivial ghost negates
both parameters and fixes both node monomials.
Cut above $C$ and split the upper
factor again. The edge $AC$ now ends in a marking on $A$, so
the remaining prong number is $1$. In this chart the level
parameter is $t_1^2$ up to a unit. After any further finite base
change its order is twice that of the pullback of $t_1$.
This ramification concerns the level projection. The ambient
passage restricts to the original fixed chart with order one.
If instead we cut first below $A$, the two lower components have
no edge between them. Separating their scales has level weight
one, while the full passage has weight two from $AC$.

One can add a horizontal node to this example. Replace $A$
by two spheres with differentials
\[
       \frac{(\dd x)^2}{x(x-1)},\qquad
       \frac{y^2(\dd y)^2}{(y-1)(y-2)(y-3)(y-4)} .
\]
Join their points at infinity and attach $B$ at $x=2$ and
$C$ at $y=0$. At infinity the two quadratic residues are both
one, so the lifts can be joined with opposite residues.
The two horizontal nodes upstairs are exchanged. Their
smoothing parameters restrict to a single parameter up to
units, and their product has order two. Neither vertical
smoothing monomial changes. In particular the order two
for the horizontal product and the exponent two in the
level projection have different origins.

For an arbitrary intersection $Y$ as in Lemma~\ref{levelmodel},
let $a_t$ refer to its highest cut. Write $r_t$ for the number
of original even marks on top. Downstairs let $j$ count the edges
incident to the top level that have two lifts and $h_t$ the
top vertices with split inverse image.
Each split top vertex downstairs meets at least one edge, by
connectedness. All its incident edges have two lifts and none
has a second top endpoint, so $j\ge h_t$.

By Lemma~\ref{levelmodel} the top factor has dimension
\begin{equation}\label{topdim}
 \dim Y_0=a_t-1+r_t+j-h_t .
\end{equation}
Indeed, the one-form on the top level is holomorphic, including at the
upper ends of the vertical edges. The global residue condition is imposed on residues below a cut,
so it imposes no equation on this level. Equivariant choices of
prong matchings form discrete data and impose no additional
period equations. By \cite[Proposition~2.1]{CMZA} its periods
before projectivization vary in $H^1(C_t,F_t;\CC)^-$, where $C_t$ is
the disjoint union of the smooth top components upstairs and $F_t$ consists
of all their markings and attaching points. Since $H^1(F_t;\CC)=0$, the
map to absolute cohomology is surjective, with kernel
\[
 H^0(F_t;\CC)^- \big/ H^0(C_t;\CC)^- .
\]
The numerator and denominator have dimensions $r_t+j$ and
$h_t$, respectively. Every component
meets $F_t$, so restriction on functions is injective. Removing the common
scale gives \eqref{topdim}.

We now compare the flow rank with the number of relative periods.
We do this before multiplying by any test class.

\par\Needspace{7\baselineskip}
\begin{lemma}\label{topclass}
For $M=D-1$ we have
\[
 \xi^{a-2}\det\mathbf C=2^r\xi^{a-2}\Psi
               \quad\text{in }H^{2M-2}(\Xbar,\R).
\]
\end{lemma}

\begin{proof}
Expand $\det\mathbf C$ by the set $I$ of columns in which a
vertical correction is chosen. The other columns force their
diagonal entries. The resulting principal minor contributes
\[
 (-1)^{|I|}\prod_{i\notin I}(2\psi_i)\,
       \det\!\left(\sum_E [E] G^{E}_{I,I}\right).
\]
For $I=\varnothing$ we obtain $2^r\Psi$. For $I\ne\varnothing$
first regard the $[E]$ as indeterminates and collect like terms.
In a monomial with nonzero coefficient the exponent $k$ of any
$[E]$ satisfies $k\le\rank G^{E}_{I,I}$. Indeed a choice of more
than this many columns from $G^{E}_{I,I}$ makes the determinant zero.
This bound can fail for an individual permutation in the minor.

Fix a monomial with nonzero coefficient and $I\ne\varnothing$.
Write $k_F$ for its positive exponents and take a component $Y$
of the intersection of the $L$ distinct divisors involved.
By Lemma~\ref{levelmodel} the intersection is transverse.
One copy of each divisor imposes its passage. By the self-intersection formula
\cite[Section~8.1]{CMZC}, the remaining factors on $Y$, omitting the scalar coefficient, are
\[
 \beta_Y=\left.\left(\xi^{a-2}\prod_{i\notin I}\psi_i\right)\right|_Y
          \prod_F c_1(N_F|_Y)^{k_F-1}.
\]
Since $\sum_F k_F=|I|$, this class has complex codimension
$M-1-L=\dim Y-1$. Let $E$ impose the highest passage and put
$k=k_E$. If $a_t<a$, evenness gives $a_t\le a-2$, so
Lemma~\ref{vanish} at this cut gives $c^*\beta_Y=0$.
Suppose $a_t=a$.

Let $u_t$ count the original even marks on top whose indices
lie in $I$. For the highest passage we claim that
\begin{equation}\label{toprank}
 \rank\bigl(G^{E}_{I,I}\bigr)\le j-h_t+u_t .
\end{equation}
Write $\widehat\Gamma_E$ for the two-level graph of $E$ upstairs.
It has the same top vertices and incident edges as $\Gamma$.
Orient its edges downwards and take the minus part of its graph
chain sequence. The graph is connected and $b(E)=0$ by
\eqref{flow}, so both end groups $H_1^-$ and $H_0^-$ vanish.
The boundary map
\[
  \partial:C_1(\widehat\Gamma_E,\R)^-\longrightarrow
                  C_0(\widehat\Gamma_E,\R)^-
\]
is an isomorphism. A fixed edge keeps its orientation and contributes
nothing. Differences of the $j$ pairs of edges give a basis on the
left. Differences of split vertices give a basis on the right. Thus
exactly $j-h_t$ bottom vertices downstairs have split inverse image.
The boundary of $f_i$ is either zero or, up to sign, one of these
vertex differences on the top or the bottom. The selected boundaries
span a space of dimension at most $u_t+j-h_t$, even if several marks lie
on one vertex. Since all $m_e$ are positive, the Gram matrix of the
flows has rank equal to the dimension of this span. This proves
\eqref{toprank}.

Expand $c^*\beta_Y$ using Lemma~\ref{levellines}. Every summand
comes from a product of classes on the level factors. Only the
$k-1$ remaining copies of the highest passage can supply normal
classes on top. Thus the codimension $d_0$ on $Y_0$ satisfies
\[
 d_0\le (a-2)+(r_t-u_t)+(k-1),\qquad
 \dim Y_0-d_0\ge 2+j-h_t+u_t-k\ge2 .
\]
The last inequality uses $k\le\rank G^{E}_{I,I}\le j-h_t+u_t$.
Since the total codimension is $\dim Y-1$, the lower factors
receive at least $1+\sum_{u<0}\dim Y_u$ in total. At least one
factor therefore receives more than its dimension. Every
product vanishes, proving $c^*\beta_Y=0$ in this case as well.

For arbitrary $\rho\in H^2(\Xbar,\R)$ the contribution of $Y$
to the pairing with $\rho$ is proportional to
\[
 \int_Y\beta_Y\,\rho|_Y
     =\frac{1}{d_c}\int_{\widetilde Y}c^*\beta_Y\,c^*(\rho|_Y)=0 .
\]
This does not require $\rho$ to come from the level factors.
Only $I=\varnothing$ remains. Poincar\'e duality on the smooth
proper stack $\Xbar$ proves the identity.
\end{proof}

\begin{lemma}\label{top}
For $\gamma=\xi$ or $\lambda^+$ one has
\[
 \int_{\Xbar}\xi^{a-2}\gamma\det\mathbf C
   =2^r\int_{\Xbar}\xi^{a-2}\gamma\Psi .
\]
For every vertical divisor $E$ we also have
\begin{equation}\label{vd}
 \int_{\Xbar}\xi^{a-2}\Psi[E]=0 .
\end{equation}
\end{lemma}

\begin{proof}
Pair Lemma~\ref{topclass} with $\gamma$ for the first assertion.
For \eqref{vd} take $Y=E$ of arbitrary generic toric rank.
If $a_t<a$, Lemma~\ref{vanish} applies. Otherwise the top factor
receives only $a-2+r_t$ in codimension. By \eqref{topdim} and
$j\ge h_t$ this is strictly less than its dimension, so the
bottom factor receives more than its dimension. The projection
formula for $c$ in \eqref{common} gives zero.
\end{proof}

\smallskip\noindent\emph{A cancellation at a split tail.}
Consider a two-level limit in
$\QQ_1(2,2,-1^4)$. Put the four poles on an elliptic curve at
$\pm p,\pm q$, all distinct. The quadratic differential
\[
 \frac{(\dd z)^2}{(\wp(z)-\wp(p))(\wp(z)-\wp(q))}
\]
has order four at the origin. Attach there a rational component
with differential $(x^2-1)^2(\dd x)^2$, joining its pole of order
eight at infinity to the elliptic curve. The two lower square
roots have zero residue at infinity. The upper cover is connected
and the two lower sheets are exchanged, so matching the prongs
at one lifted edge determines the matching at the other. This
gives a boundary point by \cite[Lemma~7.1]{CMSL}.

As Figure~\ref{fig:flow} shows, $j=1$, $h_t=0$ and both even
markings are on the bottom.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 vtx/.style={draw=ink,fill=ink!4,thick,circle,minimum size=6.2mm,inner sep=0pt},
 flow/.style={draw=link,line width=1pt,-{Stealth[length=1.9mm]}}]
 \node[vtx] (E) at (0,1.55) {$1$};
 \node[vtx] (R) at (0,0) {$0$};
 \draw[ink,thick] (E)--(R);
 \node[right=1mm] at (E.east) {four poles};
 \node[right=1mm] at (R.east) {two zeros};
 \node[vtx] (up) at (7.1,1.55) {$3$};
 \node[vtx] (minus) at (5.55,0) {$0$};
 \node[vtx] (plus) at (8.65,0) {$0$};
 \draw[flow] (minus)--node[above left] {$\nu_1$} (up);
 \draw[flow] (up)--node[above right] {$\nu_2$} (plus);
 \node[below=1mm] at (minus.south) {$P_1^-,P_2^-$};
 \node[below=1mm] at (plus.south) {$P_1^+,P_2^+$};
 \node[font=\small\itshape] at (0.7,2.36) {Base curve};
 \node[font=\small\itshape] at (7.1,2.36) {Orientation cover};
\end{tikzpicture}
\caption{A split rational tail. The vertex labels give the genera.
The two marked pairs determine the same flow, shown by the arrows.}
\label{fig:flow}
\end{figure}

After choosing their positive lifts on the same sheet, the two
flows coincide. Hence
\[
 G^{E}=(\nu_1+\nu_2)\begin{pmatrix}1&1\\1&1\end{pmatrix},
\]
where $\nu_1,\nu_2$ denote the smoothing orders of the lifted edges.
The deck involution exchanges these edges, so $\nu_1=\nu_2$.
The two diagonal entries alone would give a nonzero coefficient
of $[E]^2$. This coefficient vanishes in the determinant. The
cancellation matters since $\dim Y_0=4$, and the two powers of
$\xi$, the class $\gamma$ and one normal class could together
supply that degree.

\begin{proof}[Proof of Theorem~\ref{main}]
By \eqref{two}, Proposition~\ref{volumecomparison} and
Lemma~\ref{top} with $\gamma=\xi$,
\begin{equation}\label{den}
 \int_X\dM=\frac{2^r}{(a)_r}\int_{\Xbar}\xi^{a-1}\Psi
          =\frac{2^r d_X\,2^{1-a}}{(a)_r}\pair{\zeta}.
\end{equation}
The second equality uses \eqref{pull} and the projection formula.
Substitution into \eqref{one} cancels $d_X$ and gives
\[
 \Vol=\frac{2^{2g+r+1-a}(2\pi\ii)^a}{(a-1)!(a)_r}\,\pair{\zeta}.
\]
Now $2g+r+1-a=r-s+3$ and $(a-1)!(a)_r=(D-1)!$.
Equation~\eqref{index} gives the second normalization.
In particular $\pair{\zeta}$ is nonzero.
\end{proof}

\section{The dynamical intersection formulas}\label{sec:jump}

The Hodge integral contains one fewer power of $\xi$ than
the volume integral. By Lemma~\ref{vanish} it suffices to
compare the two determinant classes on $U_2$. This open set contains the rank-zero points and those rank-one
points that lie on no vertical divisor of positive generic rank. Several boundary
branches can contribute to the same anti-invariant vanishing
line. Their logarithms then enter the potential through a
common denominator. This gives a linear relation among the
columns of the matrices in the boundary integral.

\subsection{A local potential}

\begin{lemma}\label{potential}
Near a point of $U_2$ with $b=1$, use normal crossing coordinates and let
$t_1,\ldots,t_p$ be the branches with nonzero anti-invariant monodromy logarithm.
Write $y_j=-c_j\log|t_j|$ for suitable constants $c_j>0$. There are real smooth
functions $F_0,b_0,c_0$ with values in symmetric $r$-by-$r$ matrices, column vectors
of length $r$ and scalars, respectively, and constant real columns $v_j$ such that
\begin{align}
 \ell_{\rm loc}&=c_0+\sum_{j=1}^p y_j\asymp 1+\sum_{j=1}^p y_j,\qquad
 x=b_0+\sum_{j=1}^p v_j y_j,\label{xy}\\
 F&=F_0+\frac{xx^t}{\ell_{\rm loc}}-\sum_{j=1}^p v_jv_j^t y_j,
 \qquad \ol Q=4\pi\ddc F .\label{pot}
\end{align}
The last equality holds as currents. At $b=0$ the matrix $\ol Q$ is smooth.
\end{lemma}
\begin{proof}
The vanishing circles span an isotropic space preserved by the involution. Choose a
real symplectic basis split into the two eigenspaces, with vanishing spaces among the
$A$-cycles and the anti-invariant vanishing line first in its block. This is possible
by symplectic completion inside the two summands. The $A$-normalized stable forms in
the anti-invariant block have period matrix with imaginary part
\[
 Y=Y_0+\left(\sum_j y_j\right)e_1e_1^t .
\]
Indeed, apply \eqref{logs} in the original orbifold chart on $\Xbar$. The proof there
uses just the nodal family, so it applies before any alteration. The imaginary part
contains a sum of positive multiples of the squares of the projected vanishing
cycles, times minus logarithms of smoothing parameters. A branch has nonzero
coefficient exactly when one of the circles projecting nontrivially is pinched by
that branch. This follows from positivity, also when several nodes have a common
smoothing parameter. All unit terms enter $Y_0$. The complementary principal block of
$Y_0$ is positive definite at the point by normalization. The same plumbing
calculation for the marked paths gives
\[
 V_{\rm AJ}=V_{{\rm AJ},0}+e_1\left(\sum_j y_jv_j\right)^t ,
\]
where the columns of $V_{\rm AJ}$ are imaginary parts of the anti-invariant normalized
Abel--Jacobi integrals. Here are the constants explicitly. Let $m_{ej}$ be the vanishing
order of the smoothing function of node $e$ along $t_j=0$, and
$\lambda_e e_1$ the anti-invariant projection of its vanishing
circle in this basis. With the signed crossings $b_{ie}$ of
\eqref{logs}, the coefficients are
\[
  2\pi c_j=\sum_e m_{ej}\lambda_e^2,\qquad
  2\pi c_j (v_j)_i=\sum_e m_{ej} b_{ie}\lambda_e .
\]
For instance, if a horizontal pair is exchanged and both nodes
have smoothing parameter $t_j$ up to units, its contribution to
$2\pi c_j$ is $2\lambda_e^2$. The two circles have the same
squared projection, although the cutoff below sees only one
branch. If the first sum vanishes then so does the second for
every $i$. In particular a path between markings introduces no further
logarithmic variables. The remainders $Y_0,V_{{\rm AJ},0}$ are smooth up to the
boundary. The invariant block can be discarded because its Betti
derivative is zero. A real symplectic basis is sufficient for the local formula since
$2\sum\dd x_k\wedge\dd y_k$ in Betti coordinates is invariant.

For clarity, write the complementary blocks as
\[
 Y=\begin{pmatrix}d+\sum_j y_j& u^t\\u&A\end{pmatrix},
 \qquad V_{\rm AJ}=\begin{pmatrix}\beta^t+\sum_j y_jv_j^t\\ C\end{pmatrix}.
\]
Block elimination gives $F_0=C^t A^{-1}C$, $b_0=\beta-C^t A^{-1}u$ and $c_0=d-u^t
A^{-1}u$. If $a=2$ the complementary blocks are empty and the terms involving them
are zero. Thus $V_{\rm AJ}^tY^{-1}V_{\rm AJ}=F_0+xx^t/\ell_{\rm loc}$ with \eqref{xy}. Shrink the chart so that
$y_j\ge1$ and the comparison for $\ell_{\rm loc}$ holds. On the interior \eqref{betti} gives
\eqref{pot}, since the subtracted terms are pluriharmonic there.

Near a point on just one branch $t_j=0$ we have
$x=\ell_{\rm loc}v_j+O(1)$ and $\ell_{\rm loc}=y_j+O(1)$ if $j\le p$, so the subtraction
removes the linear growth. At the other single branches $F$ is
smooth. Everywhere its entries are $O(1+\sum_j y_j)$ and hence locally
integrable. To control a crossing, put $v=x/\ell_{\rm loc}$. The vector $v$ is bounded, and
\[
 \frac{xx^t}{\ell_{\rm loc}}-\sum_j y_jv_jv_j^t
 =-\sum_j y_j(v_j-v)(v_j-v)^t
     +b_0 v^t+v b_0^t-c_0vv^t.
\]
For each fixed $c\in\R^r$ the first term on the right
contributes $-\sum_j y_j(c^t(v_j-v))^2$ to $c^tFc$.
The remaining terms are bounded. Thus $c^tFc$ is locally
bounded above. On the interior its curvature is $c^tQc/(4\pi)$,
which is semipositive by applying the Betti pairing to the
linear combination with coefficients $c_i$. The function
therefore extends plurisubharmonically. Almost every coordinate
slice meets the boundary only at smooth points of individual
branches, where the potential is bounded. As in
Lemma~\ref{degree2}, the slice measures have no atoms there,
so the positive current has no boundary mass. Polarization
gives the asserted identity for the matrix. If $b=0$ there are no logarithms in the anti-invariant block and its
limiting period matrix is nondegenerate.
\end{proof}

\subsection{The boundary integral}

For two branches with $F_0=b_0=c_0=0$, the expression in \eqref{pot} becomes
\[
 -\frac{y_1y_2}{y_1+y_2}(v_1-v_2)(v_1-v_2)^t .
\]
This is the homogeneous leading term in a horizontal degeneration. In
$\QQ_1(2,2,-1^4)$ take a central elliptic component with
differential $\nu^2$, where $\nu$ has two simple poles of
residues $1,-1$ and two simple zeros. For example take a constant
multiple of $(\wp(z)-\wp(p))\,\dd z/(\wp(z)-\wp(q))$
with $\pm p,\pm q$ distinct. Attach at the two poles two rational
tails with $(\dd x)^2/(x(x-1))$, at infinity. The quadratic
residues agree, so these horizontal nodes can be plumbed.
The middle cover splits, each end cover is connected, and the
cover graph is a four-cycle reversed by the involution. Thus
$b=1$. Its four vanishing circles agree up to sign in homology.
Put both positive lifts on the same middle sheet and take both
paths through the left tail. With a consistent orientation of the
cycle, the two left crossings of each path add and the right
crossings are absent. In the basis starting with one vanishing
circle this gives $2\pi c_1=2\pi c_2=2$, $v_1=(1,1)^t$ and
$v_2=0$ up to overall sign. In the unscaled logarithms
$u_j=-\log|t_j|$ we have $y_j=u_j/\pi$, so \eqref{pot} gives
\[
 F=-\frac{u_1u_2}{\pi(u_1+u_2)}
      \begin{pmatrix}1&1\\1&1\end{pmatrix}+O(1).
\]
Indeed the smooth coefficients in \eqref{xy} change the quotient
by a bounded amount. For $t_j=t^{d_j}$ with positive integers $d_j$, the
coefficient of $\log|t|$ in $4\pi F_{11}$ is
$4d_1d_2/(d_1+d_2)$. This is twice the effective resistance of
the two parallel paths of lengths $2d_1,2d_2$. Along either
branch away from the crossing there is no such term.

\smallskip\noindent\emph{A scalar comparison.}

The scalar factor in the two-branch model occurs in the
singular metric of Burgos Gil, Kramer and K\"uhn.
We compute the cutoff
term with our normalization of $\dd^c$ on
$0<|t_1|,|t_2|<\exp(-1)$. Put
$y_j=-\log|t_j|$, $S=y_1+y_2$, $z=y_1/S$ and $G=-y_1y_2/S$.
In the $y$ coordinates the gradient is $(-(1-z)^2,-z^2)^t$
and the Hessian is $2ww^t/S$ with $w=(1-z,-z)^t$.
The Hessian has rank one, so $(\ddc G)^2=0$ on the punctured
bidisk. The boundary integral from integration by parts has
a nonzero limit. For a smooth cutoff $\rho$ equal to one
on $[0,1]$ and zero on $[2,\infty)$ we obtain
\[
 \dd\bigl(\rho(S/R)\bigr)\wedge\dd^c G\wedge\ddc G
 =-\frac{2\rho'(S/R)}{RS}\,z(1-z)
      \prod_{j=1}^2(\dd y_j\wedge\dd^c y_j).
\]
Since $\dd^c y_j=-\dd\arg(t_j)/(4\pi)$ and the Jacobian from
$(S,z)$ to $(y_1,y_2)$ has absolute value $S$, the inner integral
uses $1/S<z<1-1/S$. Its exact value is
\[
 \int_{1/S}^{1-1/S}z(1-z)\,\dd z
        =\tfrac16-S^{-2}+\tfrac23 S^{-3}.
\]
Thus the cutoff integral differs by $O(R^{-2})$ from
\[
 -\tfrac12\int_1^2\rho'(s)\,\dd s\int_0^1 z(1-z)\,\dd z
 =\frac1{12}.
\]
The function $f_{1,1}$ in \cite[Remark~5.4]{BKK} uses
$\log|t_j|^2=-2y_j$, so $f_{1,1}=2G$. The cutoff expression is
quadratic in the potential. Its value for $2G$ is therefore
$4/12=1/3$, in agreement with the negative residue there.
In the matrix model $F=G(v_1-v_2)(v_1-v_2)^t$ the corresponding
two-column minor vanishes because $v_1-v_2$ occurs twice.
For Chern--Weil formulas using $b$-divisors in related settings
see \cite{JdJ,BBHdJ}. Our comparison below concerns the
alternating combination on the fixed open set $U_2$.

With smooth terms present we need a quantitative version of
this cancellation. We differentiate the full potential
\eqref{pot}. The bounded remainder in the two-branch example
alone gives no derivative estimates. The columns associated
with logarithmic differentials will be translates of fixed
vectors. To obtain the $O(R^{-2})$ bound below we use cancellation
in both determinants in one critical case and in one determinant
in the other. For the cohomology comparison, an $o(1)$ bound
would suffice.

\par\Needspace{8\baselineskip}
\begin{proposition}\label{nojump}
In ordinary real cohomology on $U_2$,
\[
 [\ol{\det Q}]|_{U_2}=\det\big([\ol{Q_{ij}}]|_{U_2}\big).
\]
\end{proposition}
\begin{proof}
For $r=0$ both sides are one, and for $r=1$ the assertion is
an identity. Assume $r\ge2$. On $U_2$ use Lemma~\ref{potential} to
choose local potentials $4\pi F$ of \eqref{pot} and smooth potentials at points with
$b=0$. On overlaps their differences are pluriharmonic distributions,
hence smooth by taking the trace of $\ddc$ in local coordinates.
On an orbifold chart we may average over the finite stabilizer, changing the
potentials by smooth functions. A smooth partition of unity gives a global matrix $u$
differing from each local potential by a smooth matrix. Then $Q_0=\ol Q-\ddc u$ is
smooth and closed, representing the classes of the entries. On the interior write
\[
 Q_\theta=Q_0+\theta\ddc u,\quad 0\le\theta\le1,\qquad
 A_\theta=\sum_{i,k}\cof_{ik}(Q_\theta)\wedge\dd^c u_{ik}.
\]
Here $\cof_{ik}$ is the signed cofactor. It is closed since the
entries of $Q_\theta$ are closed. The two-forms commute under wedge
product, so the usual determinant derivative gives
$\partial_\theta\det Q_\theta=\dd A_\theta$.

Let $\eta$ be a compactly supported smooth closed form of complementary degree on
$U_2$. For this calculation we need a cutoff on $\Xbar$ itself. For the reduced
boundary $\partial\Xbar$ take
\[
 \ell_X=A-\log\|s_{\partial\Xbar}\|^2\ge1,\qquad
 \rho_R=\rho(\ell_X/R),
\]
using a smooth metric and a smooth function $\rho$ equal to one up to $1$ and zero
from $2$ onwards. On a chart $\ell_X$ is a smooth function plus $-2\sum_j\log|t_j|$,
summed over all boundary coordinates. We will prove
\begin{equation}\label{estimate}
 \sup_{0\le\theta\le1}\left|\int_X \dd\rho_R\wedge A_\theta\wedge\eta\right|=O_\eta(R^{-2}).
\end{equation}
In fact Stokes' theorem gives
\[
 \int_X\rho_R(\det Q-\det Q_0)\wedge\eta
   =-\int_0^1\int_X\dd\rho_R\wedge A_\theta\wedge\eta\,\dd\theta .
\]
The endpoint integrals converge by Lemma~\ref{cutoff} for $\det Q$ and by smoothness
for $\det Q_0$. These tests suffice by the duality of ordinary and compactly
supported de Rham cohomology on the oriented orbifold $U_2$.

\smallskip\noindent\emph{Counting logarithmic differentials.}
Localize after integration by parts, using a finite cover of the
support of $\eta$ by relatively compact charts. In a rank-one
chart put $v=x/\ell_{\rm loc}$ and $w_j=v_j-v$. Treating the $y_j$ as independent of the smooth
coefficients, we have
\begin{equation}\label{diff}
 F_{y_j}=-w_jw_j^t,\qquad
 F_{y_jy_k}=\frac{w_jw_k^t+w_kw_j^t}{\ell_{\rm loc}}.
\end{equation}
The first and second derivatives taken only in smooth variables are bounded, by
differentiating $xx^t/\ell_{\rm loc}$ at fixed $y$. A mixed smooth derivative of $F_{y_j}$ is
$O(1/\ell_{\rm loc})$ since the corresponding derivative of $v$ is $O(1/\ell_{\rm loc})$. Thus
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
 \item $\dd^cu$ is a bounded smooth-coordinate one-form plus the sum of $-4\pi
w_jw_j^t\,\dd^c y_j$.
 \item $Q_\theta$ has bounded smooth-coordinate coefficients in terms without log
differentials. Each term with one or two log differentials has coefficient $O(1/\ell_{\rm loc})$,
with the double terms given by $4\pi\theta F_{y_jy_k}\,\dd y_k\wedge\dd^c y_j$.
 \item $\dd\rho_R$ contributes $O(1/R)$ and at most one log differential, possibly
along a branch with trivial anti-invariant monodromy.
\end{itemize}
By smooth-coordinate coefficients we mean bounds in the ordinary coordinate
differentials, allowing dependence on $y$. We used $\ddc y_j=0$ off the divisor.

Use the coordinates $y_j$ and the angles of $t_j$ for $j\le p$.
For every other boundary branch choose a positive multiple of
$-\log|t_j|$ as its radial variable $y_j$. We may take all $y_j\ge1$ by shrinking the chart. Smooth-coordinate
differentials in this variable cost $O(\exp(-\gamma y_j))$ in the radial-angular
frame for some $\gamma>0$. Log differentials have constant coefficients in that
frame. In a top-degree term let $I$ be the set of coordinates supplying \emph{both}
radial and angular differentials through log differentials, and put $q=|I|$.
Necessarily $I\subseteq\{1,\ldots,p\}$, since only $\dd\rho_R$ can supply a log
differential at the other branches. The absolute integrand has the factor
\[
 C\exp\left(-\gamma\sum_{j\notin I}y_j\right)
\]
from the missing log differentials, against Lebesgue measure in the log variables,
angles, and remaining real coordinates. On the support of $\dd\rho_R$, $\sum_{\rm
all}y_j$ is comparable to $R$. In particular the region where $\sum_{j\notin I}y_j$
exceeds a sufficiently small fixed fraction of $R$ contributes exponentially little,
even allowing a volume polynomial in $R$. This deals also with $q=0$ and the smooth
charts. Elsewhere $\ell_{\rm loc}\asymp R$.

Put $y_{\rm out}=\sum_{j\notin I}y_j$. On the region still under
consideration we have $q\ge1$ and $\sum_{i\in I}y_i\asymp R$.
Let $m$ count the factors of $Q_\theta$ with at least one log
differential in the chosen term of the cofactor. We have
$2q\le 2m+2$, since the cutoff and $\dd^cu$ each supply at most
one. So far we have a bound of order $R^{q-m-1}$ after integration.
For $m=q-1$ it gives no decay. Even for $m=q$ it gives only
$O(R^{-1})$. We now keep the matrix coefficients together.

\smallskip\noindent\emph{Alternation in the rows and columns.}
The cofactor expansion identifies $\dd\rho_R\wedge A_\theta$ with the coefficient of $z$ in
\[
 \det\bigl(Q_\theta+z\,\dd\rho_R\wedge\dd^c u\bigr).
\]
Write the matrix inside this determinant as a finite sum
$\sum_\nu\gamma_\nu a_\nu b_\nu^t$ with bounded columns $a_\nu,b_\nu$
and scalar two-forms $\gamma_\nu$. Use a separate summand for each
choice of ordinary or logarithmic differentials and each rank-one
matrix in its coefficient. In particular $I$ and $m$ are
determined by the differential slots in a product of the
$\gamma_\nu$. We keep these slots fixed and apply Cauchy--Binet
before taking absolute values. Terms with no logarithmic
differential can be expanded in matrix units. For each term of $Q_\theta$ containing a
logarithmic differential we extract a factor $1/\ell_{\rm loc}$ into $\gamma_\nu$.
For the term containing the cutoff we extract $z/R$.

By \eqref{diff}, a term of $Q_\theta$ containing
$\dd y_i\wedge\dd^c y_j$ contributes $w_i,w_j$ as its two columns,
in either order. A term with only one logarithmic differential of
index $i$ contributes $w_i$ as one of its columns. Indeed its matrix
comes from differentiating $-w_iw_i^t$ in a smooth direction at fixed
$y$, and $\ell_{\rm loc}\partial_{\rm sm}v=\partial_{\rm sm}b_0-v\partial_{\rm sm}c_0$
is bounded. A logarithmic differential of index $i$ in $\dd^c u$
contributes $w_i$ on both sides. Only the logarithmic differential in
$\dd\rho_R$ need not contribute any such column.

Since the two-forms commute, Cauchy--Binet gives
\begin{equation}\label{critical}
 \det\!\left(\sum_\nu\gamma_\nu a_\nu b_\nu^t\right)
  =\sum_{|J|=r}\det(a_\nu)_{\nu\in J}\det(b_\nu)_{\nu\in J}
        \prod_{\nu\in J}\gamma_\nu ,
\end{equation}
with the same ordering of $J$ in both determinants. This is the
ordinary identity over the commutative ring of even forms.
A contribution linear in $z$ selects exactly one cutoff term.
In a term
of \eqref{critical} linear in $z$,
assign each logarithmic differential in a Hessian to its own
column in the indicated rank-one summand. When $i=j$ the two
slots use the two copies of $w_i$. Thus the $2q$ logarithmic
differentials from $I$ supply at least $2q-1$
columns from $\{w_i:i\in I\}$ across the two determinants. One of the
determinants has at least $q$ such columns. It vanishes if any is
repeated. Otherwise it contains all $q$ columns. For example,
if $q=2$ and the three assigned columns are $w_1,w_2,w_2$,
the two copies of $w_2$ have to lie on opposite sides. The side
containing $w_1$ then contains $w_1\wedge w_2$.

The size of a full wedge follows from a single linear relation.
Since $\ell_{\rm loc}v=x$, equation~\eqref{xy} gives
\[
 \sum_{i\in I} y_i w_i
      =c_0v-b_0-\sum_{\substack{j\le p\\j\notin I}}y_jw_j .
\]
Choose $k\in I$ with $y_k$ maximal. Then $y_k\gg R$.
Wedge both sides with the $w_i$ for $i\in I\setminus\{k\}$.
Only the $k$th term survives on the left. The right-hand side
has norm $O(1+y_{\rm out})$ since the columns are bounded.
Consequently
\[
            \left\|\bigwedge_{i\in I}w_i\right\|
                  \le C\,\frac{1+y_{\rm out}}R .
\]
This pointwise estimate includes $q=1$ and requires no
comparison between the rates of growth of the $y_i$.

When $m=q-1$, all $2m+2$ available logarithmic differentials
must come from $I$. In particular the term from $\dd^cu$
gives a copy of its column on each side. We have at least $2q$
special columns, so both determinants contain a full wedge
unless the term vanishes. In fact neither side can contain more
than $q$ special columns without repetition, so each contains
exactly $q$. When $m=q$, the initial factor $R^{-1}$ means that
one full wedge suffices. The exponential estimate on the omitted
region applies to each of the finitely many products separately.
The following table records the gains used in each case.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
 & $m=q-1$ & $m=q$ & $m>q$\\
\midrule
Bound before alternation & $O(1)$ & $O(R^{-1})$ & $O(R^{-2})$ or smaller\\
Full wedges used, $d$ & $2$ & $1$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
If $p'$ is the number of boundary coordinates, the integral
of each term is bounded by
\[
 C R^{q-m-1-d}\!
 \int_{[1,\infty)^{p'-q}}
 (1+y_{\rm out})^d e^{-\gamma y_{\rm out}}
                    \prod_{j\notin I}\dd y_j
 = O(R^{-2}).
\]
Indeed the $q$ variables in $I$ have volume $O(R^q)$,
the cutoff and the $m$ factors of $Q_\theta$ contribute
$O(R^{-1-m})$, and $q-m-1-d\le-2$ in each column of the
table. The integral over no variables is one. The bounds
are uniform for $0\le\theta\le1$, proving \eqref{estimate}.
\end{proof}

\subsection{The transverse class and the dynamical formulas}

The volume and Hodge formulas test a transverse form against
two particular curvatures. We now allow any smooth closed
two-form on the compactification, including a representative
of a boundary class. For a vertical divisor the resulting
pairing vanishes by \eqref{vd} and the formula below. Simply
restricting its integration current to $X$ would discard the
divisor before the calculation. Put $M=D-1$ and use the normalization
of $\trform$ in \eqref{dis}.

\par\Needspace{7\baselineskip}
\begin{corollary}\label{transverse}
The coefficientwise extension of $\trform$ is a closed current on
the marked cover compactification. On each component,
\begin{equation}\label{transverseclass}
 [\ol{\trform}]
  =\frac{2^r}{(a-1)(a)_r}\,\xi^{a-2}\Psi
   \quad\text{in }H^{2M-2}(\Xbar,\R).
\end{equation}
In particular this real class is rational.
\end{corollary}

\begin{proof}
Fix a component and a smooth closed real two-form $\rho$ on
its compactification. We use the identity of forms
\eqref{primitive} from the proof of Proposition~\ref{moment-integrals}.
All factors in the determinant term are closed on $X$. On the alteration their norms and the
norms of $\gamma,\dd\gamma$ are bounded in the metric of
Lemma~\ref{major}. Hence $\trform$ is closed and has a closed
coefficientwise extension by Lemma~\ref{cutoff}. The exact
term extends as $\dd\ol{\gamma}$ and pairs to zero with
$\rho$. Applying \eqref{replace} with $P=\det Q$ gives
\[
 (a-1)\int_X\trform\wedge\rho
   =\frac{1}{(a)_r}\int_{\Xbar}
        \xi^{a-2}[\ol{\det Q}]\,[\rho] .
\]
The integral on the right is in cohomology. In obtaining it we
have multiplied smooth forms on $X$ before extending their
product.

Proposition~\ref{nojump} and Lemma~\ref{degree2} identify
$[\ol{\det Q}]$ and $\det\mathbf C$ in ordinary cohomology on
$U_2$. At this step the compactly supported tests in the proof
of Proposition~\ref{nojump} suffice by duality.
The restriction of $\rho$ to $U_2$ need not have compact support.
The support assertion of Lemma~\ref{vanish} for $i=2$ therefore
allows us to replace $[\ol{\det Q}]$ by $\det\mathbf C$ in
this pairing. Lemma~\ref{topclass} now gives
\[
 (a-1)\int_X\trform\wedge\rho
   =\frac{2^r}{(a)_r}\int_{\Xbar}\xi^{a-2}\Psi\,[\rho].
\]
Since $\rho$ was arbitrary, Poincar\'e duality gives
\eqref{transverseclass}. The right side of that identity is
rational by the line bundle definitions.
\end{proof}

\smallskip\noindent\emph{Normalization on the disks.}
On a component $X'$ write $\dd A_{\rm T}$ for the leafwise area
of the metric of curvature $-4$. The disk calculation in
Section~\ref{sec:moment} gives
$\dd A_{\rm T}/\pi=-\chi$ along each leaf. For this normalized
area, \eqref{dis} gives the transverse form for probability
measure as $-(a-1)\trform/\int_{X'}\dM$. Its extended class is
\[
    -\frac{\xi^{a-2}\Psi}{\int_{\overline{X'}}\xi^{a-1}\Psi} .
\]
Indeed, pairing \eqref{transverseclass} with $\xi$ by
\eqref{replace} gives
$\int_{X'}\dM=2^r\int_{\overline{X'}}\xi^{a-1}\Psi/(a)_r$,
which is nonzero since $\dM$ has constant sign. With
$\dd A_{\rm T}$ itself the transverse class is divided by $\pi$.

\smallskip\noindent\emph{A fiber calculation.}
The strata $\QQ_0(0^r,-1^4)$ give a direct check of the
factorial in \eqref{transverseclass}. Here $a=2$ and
$\trform=\prod_i\theta_i$. Let
$F:\Xbar\to\ol{\mathcal M}_{0,4}$ forget the ordinary marks,
and let $\sigma$ be a compactly supported smooth two-form
of integral one on $\mathcal M_{0,4}$, extended by zero.
Its pullback is smooth on $\Xbar$, though its restriction
to $X$ need not have compact support. Fix the elliptic cover $E$ of
a four-pointed sphere, with one branch point as origin.
The open fiber consists of tuples $(u_1,\ldots,u_r)\in E^r$
with $u_i\notin E[2]$ and $u_i\ne\pm u_j$ for $i\ne j$,
modulo simultaneous negation. Each pair of lifts is $\pm u_i$.
With $\omega=\dd u$ the absolute periods are fixed along
the fiber, so the relative differential is $2\dd u_i$.
Thus $\theta_i$ pulls back to four times normalized flat
area in the $i$th variable. The excluded diagonals have
measure zero. Dividing by two for the deck action gives
\[
              \int_X\trform\wedge F^*\sigma=\frac{4^r}{2} .
\]
For $r=0$ the fiber is a point with stabilizer of order two.

On the other hand the map to $\ol{\mathcal M}_{0,4+r}$ has
generic degree $2^{r-1}$, since the four poles determine
the projective differential. Forgetting the $j$th ordinary
mark after the later ones multiplies the pushforward by
$j+1$, the degree of its cotangent line on the fiber. Indeed,
the older cotangent classes can be pulled back in this product.
Each correction is a two-mark tail on which the last cotangent
class vanishes. The pairing furnished by
\eqref{transverseclass} is therefore
\[
             \frac{2^r}{(r+1)!}\,2^{r-1}
                    \prod_{j=1}^r(j+1)=\frac{4^r}{2}.
\]
For $r=1$ we can also test with a smooth representative
$\rho$ of the cotangent class at the ordinary mark $x$.
As a consequence of \eqref{transverseclass} we get
$\int_X\trform\wedge\rho=\int_{\ol{\mathcal M}_{0,5}}\psi_x^2=1$.
On forgetting a pole, $\psi_x$ is the pullback of the degree-one
class on $\ol{\mathcal M}_{0,4}$ plus the section where that pole
meets $x$. The section has self-intersection $-1$, giving
$0+2-1=1$.

\smallskip\noindent\emph{Effective divisors.}
The probability normalization determines the sign of the
pairing with an effective divisor.
Keep the component $X'$ fixed and write $T$ for the transverse
current extended to the compactification, with leafwise area $\dd A_{\rm T}/\pi$.
\par\Needspace{10\baselineskip}
\begin{corollary}\label{positive}
For an effective rational Cartier divisor $H$ on $\overline{X'}$
put $H^\circ=(\operatorname{Supp}H)_{\rm reg}\cap X'$.
Integrating with the multiplicities of $H$, we have
\[
 [T]\cdot H
 =-\frac{\int_{\overline{X'}}\xi^{a-2}\Psi\,[H]}
          {\int_{\overline{X'}}\xi^{a-1}\Psi}
          \ \ge\ \int_{H^\circ} T\ \ge\ 0 .
\]
If a Teichm\"uller disk meets $H^\circ$ transversely,
the last integral is positive.

\end{corollary}
\begin{proof}
On the interior, pairing $T$ with a smooth real
$(1,1)$-form amounts by \eqref{dis} to averaging its restriction
to the disks relative to their positive area form.
Thus $T$ is positive. Its coefficientwise extension is closed by
Corollary~\ref{transverse} and gives no mass to the boundary.
It gives no mass to an interior divisor either, by smoothness.

After taking a multiple we may assume that $H$ is Cartier.
Choose a defining section $s$ and a smooth Hermitian metric on
$\mathcal O(H)$. Write $u=\|s\|^2$ and let $\alpha$ be the Chern
form of this metric. For $\varepsilon>0$ the smooth form
\[
 \omega_\varepsilon
 =\ddc\log(u+\varepsilon)+\frac{u}{u+\varepsilon}\alpha
\]
is semipositive. In fact, off $H$ it equals
$\varepsilon u(u+\varepsilon)^{-2}
  \dd\log u\wedge\dd^c\log u$.
Closedness of $T$ and dominated convergence give
$\lim_{\varepsilon\downarrow0}T(\omega_\varepsilon)=T(\alpha)$.
Choose a smooth cutoff $0\le\tau\le1$ supported in a compact
subset of $X'$ disjoint from the singular locus of the support.
Here $T$ is smooth. Since $\log(u+\varepsilon)\to\log u$ in
$L^1_{\rm loc}$ and $\ddc\log u=[H]-\alpha$ by
Poincar\'e--Lelong, we have
\[
 T(\alpha)\ge\lim_{\varepsilon\downarrow0} T(\tau\omega_\varepsilon)
            =\int_{H^\circ}\tau T .
\]
Take such cutoffs increasing to one on $H^\circ$ and apply
monotone convergence. At a transverse intersection $T$ restricts
to a positive volume form on a neighborhood in $H^\circ$.
\end{proof}

Tangency throughout the interior does not imply zero
pairing. In $\QQ_0(0,-1^4)$ let a lift of the ordinary mark
$x$ have exact order three, with a specified branch point as
origin on the elliptic cover. Take the closure $H$ of one
component on the marked model. Its interior has locally
constant Betti coordinates, so $\int_{H^\circ}T=0$.
Here $[T]=\psi_x$ since $\int_{\overline{X'}}\xi\psi_x=-1$,
by $\zeta=2\xi$ and the calculation in Section~\ref{sec:ordinary}.

At least one map forgetting a pole is nonconstant on $H$.
Otherwise, after fixing $x$ and two poles, the two remaining
poles would both be fixed, whereas the elliptic modulus varies.
For such a map $\psi_x$ is the pullback of a degree-one class
plus an effective boundary divisor not containing $H$.
Consequently $[T]\cdot H>0$.

The zero pairing for a vertical divisor is
a consequence of \eqref{vd} and Corollary~\ref{transverse}.
It does not follow merely from the absence of boundary mass.

\begin{proof}[Proof of Theorem~\ref{dynamics}]
We first use the transverse class to compute the Hodge integral.
The nodal formula will then follow from Mumford's relation and
the dynamical identity of Eskin, Kontsevich and Zorich.

\smallskip\noindent\emph{The Hodge integral.}
The form $\trform$ is closed and bounded in the metric used in
Lemma~\ref{cutoff}, by the proof of Corollary~\ref{transverse}.
We can therefore use \eqref{replace} with $P=\trform$. This
step allows us to pair with the Hodge class even though its
metric on $X$ is singular at the boundary. Equations
\eqref{dyn} and \eqref{transverseclass} give
\[
 -L^+\int_X\dM=(a-1)\int_X\trform\wedge\Lambda^+
 =\frac{2^r}{(a)_r}\int_{\Xbar}\xi^{a-2}\lambda^+\Psi .
\]
Dividing by \eqref{den}
and using \eqref{pull} gives
\[
 L^+=-\frac{\int_{\Xbar}\xi^{a-2}\lambda^+\Psi}
             {\int_{\Xbar}\xi^{a-1}\Psi}
    =-2\,\frac{\pair{\lambda^+}}{\pair{\zeta}}.
\]

\smallskip\noindent\emph{The nodal class.}
Let $f$ be the family of stable
pointed base curves over $\Xbar$, with sections $S_i$ and relative
dualizing class $K_f$. Here $\delta_C$ is pulled back from stable
pointed curves. For example, a node with local equation $uv=t^m$
on a transverse disk contributes $m[0]$ to this pullback, even
though there is only one singular fiber. Put
$\widetilde\kappa_1=f_*(K_f^2)$ and
\[
 \kappa(d)=\frac1{24}\sum_{i=1}^{r+s}\frac{d_i(d_i+4)}{d_i+2}.
\]
We have $\widetilde\kappa_1=12\lambda^+-\delta_C$ by Mumford's relation
\cite{Mum}. In the pointed convention of
\cite[(3.15)]{AC}, both sides acquire $\sum_i\psi_i$, since
$f_*((K_f+\sum_i S_i)^2)=\widetilde\kappa_1+\sum_i\psi_i$.
Off the vertical divisors the universal quadratic differential gives
\begin{equation}\label{dualclass}
 2K_f=\sum_i d_i S_i-f^*\zeta .
\end{equation}
Indeed it is a meromorphic section of $\omega_f^{\otimes2}\otimes f^*\cO(1)$, with
the prescribed marked divisor. At a generic horizontal degeneration it is nonzero on
every component, and a double pole with nonzero coefficient at a branch of a node is
regular nonvanishing in the squared dualizing frame. The orders at negative markings
are read as poles. Equivalently the identity holds as a divisor-class identity after
removing loci of codimension two on the base and the vertical boundary. The local
nodal total spaces there are normal and the nodal locus itself has codimension two.

Write $\equiv$ for equality modulo the span of the vertical
divisor classes on $\Xbar$. Restriction of \eqref{dualclass} to a
section gives $(d_i+2)\psi_i\equiv-\zeta$, since the normal line
of the section has first Chern class $-\psi_i$. Squaring
\eqref{dualclass} and pushing down on the same open set, we get
\[
 \begin{aligned}
 4\widetilde\kappa_1
   &\equiv -\sum_i d_i^2\psi_i-2\zeta\sum_i d_i \\
   &\equiv \zeta\sum_i\left(\frac{d_i^2}{d_i+2}-2d_i\right)
     =-24\kappa(d)\zeta .
 \end{aligned}
\]
Here the sections are disjoint and $f_*((f^*\zeta)^2)=0$.
The omitted classes pair to zero with $\zeta^{a-2}\Psi$ by
\eqref{pull} and \eqref{vd}. Applying the projection formula on
$\Xbar\to\bar B$ now gives
$12\pair{\lambda^+}-\pair{\delta_C}=-6\kappa(d)\pair{\zeta}$.
Substitution into the formula for $L^+$ yields
\[
 L^+=\kappa(d)-\frac{1}{6}\,
      \frac{\int_{\bar B}\zeta^{a-2}\Psi\delta_C}
           {\int_{\bar B}\zeta^{a-1}\Psi}.
\]
The Eskin--Kontsevich--Zorich formula \cite[Theorem~2(a)]{EKZ} reads
$L^+=\kappa(d)+(\pi^2/3)\cA$, with the sum on the left taken
to be zero in genus zero. The regularity argument of
Section~\ref{sec:moment} applies also in this case. In particular
when the orientation cover is a torus, the waist holonomies of
two nonparallel cylinders are absolute periods. Their parallelogram
has area at least the covolume of the period lattice. Forgetting ordinary markings preserves the probability on
the underlying stratum by Section~\ref{sec:moment}. Splitting a
cylinder at such a marking preserves the circumference of
each piece, and their areas sum to the original area. Each ordinary marking
also contributes zero to $\kappa(d)$. Comparison proves the area identity in \eqref{ratios}.

For a union of components the coefficient in \eqref{cms} is common
to all components. The weights in both averages are therefore proportional to their denominators,
giving the stated ratios of sums.
\end{proof}

\smallskip\phantomsection\label{sec:ordinary}\noindent\emph{An ordinary marking.}

Write $\bar B'$ for the incidence closure after one ordinary point
is added. Each of the three pairings with $\zeta,\lambda^+,\delta_C$ for $\bar B'$ is $D$ times
the corresponding pairing for $\bar B$, where $D$ is the old affine
dimension. To see this, pull back the forgetful universal curve
$\ol{\mathcal M}_{g,n+1}\to\ol{\mathcal M}_{g,n}$ along $\bar B$,
where $n=r+s$. Take the closure of the smooth locus in this pullback.
It maps properly and birationally to $\bar B'$ as follows.

Let $\rho$ contract the components made unstable by forgetting the new
point. Write $P$ for the sum of the sections with prescribed order
$-1$. The universal differential lies in $\omega^2(P)$ even when
the dimension of its space of sections jumps. Indeed its principal
part at every other marking vanishes on a dense open set and hence
on the reduced closure, since restriction there takes values in a
line bundle. On the universal
curves over the full space $\ol{\mathcal M}_{g,n+1}$ the difference
\[
         2K_{\rm new}+P_{\rm new}-\rho^*(2K_{\rm old}+P_{\rm old})
\]
is effective and supported on contracted components. In codimension one a
contracted tail is the exceptional curve of a blowup on a transverse
family. Its coefficient is $2-p$, where $p=0$ or $1$ is the number
of poles on it. No divisor of the total space lies over a base locus
of codimension two, since fibers have dimension one. Normality thus
extends the line bundle map everywhere, before base change.
The section stays nonzero on components dominating those carrying
the old differential. This gives the asserted map and shows that
$\zeta$ pulls back unchanged. The Hodge class pulls back as well.

Each old cotangent class differs from its pullback by a divisor of
two-marked tails carrying the new point. The analogous boundary
difference is also supported there, as seen from the generic
smoothing parameters. On such a tail $\psi_{\rm new}=0$.
On the generic fiber over $\bar B$ the new cotangent line has
degree $2g-2+n=D$ by the logarithmic dualizing formula. The projection
formula gives the stated multiplier.

In period coordinates the extra relative coordinate has differential
$2\omega$ at a moving positive lift. The endpoint index is unchanged,
so the additional density on the base curve integrates to four times
its area. On the area-$1/2$ hypersurface this doubles $\Vol$.
Equivalently for cone integration the relative area fraction has
density $D x^{D-1}$ on $[0,1]$. Multiplication by $2x$ and changing the
hypersurface factor from $2D$ to $2(D+1)$ gives the same answer.
Since the affine dimension increases by one, \eqref{index} shows
that $\Vol_{\rm all}$ is halved. The two dynamical invariants
are unchanged. In particular for
$\QQ_0(0^r,-1^4)$ the three pairings with $\zeta,\lambda^+,\delta_C$
are $-(r+1)!,0,3(r+1)!$, and the volume is $2^{r+1}\pi^2$.

\subsection{A sphere and its hyperelliptic cover}\label{sec:a4}

Consider $\QQ_0(2,-1^6)$ with all poles labelled. We compute the
intersections directly, without using either dynamical formula
or the volume to determine them. In this case $a=4$, $D=5$.
Let $p:\bar B\to M=\Mb_{0,7}$ forget the differential. This is
birational, since on a smooth pointed sphere the prescribed
divisor determines a unique projective differential. Write
$\psi=\psi_Z$ for the class at the zero. Index the boundary divisors
$D_I$ by the poles on the side away from $Z$, with $k=|I|$ between
two and five. Put
\[
 H_Z=-4\psi+\sum_I (|I|-2)D_I .
\]

The cotangent factor makes a difference here. With this factor
the integral can be computed on $M$. Without it the ten exceptional
divisors change the fourth power by $50$.

\smallskip\noindent\emph{The exceptional divisors.}
On the universal curve $f:\mathcal C\to M$ write $Z,P_1,\ldots,P_6$
for the sections. Let $C_I$ be the divisor over $D_I$ on the side
carrying $I$. The line bundle
\[
 \omega_f^{\otimes2}\Bigl(\sum_i P_i-2Z+\sum_I(|I|-2)C_I\Bigr)
\]
has degree zero on every component. Indeed, root the dual tree at
the component carrying $Z$. On the subtree cut off by an edge the
degree before the vertical twists is $k-2$. The twist for this edge
subtracts $k-2$ and the other twists have total degree zero on
the subtree. Subtraction of the degrees of the immediate subtrees
now gives the assertion on each component. A line bundle of
multidegree zero on a rational tree is trivial and has vanishing
first cohomology. By base change the displayed line bundle is $f^*F$
for a line bundle $F$ on $M$. Restricting to $Z$ gives $c_1(F)=4\psi$.

The map from $f^*(F(-\sum_I(|I|-2)D_I))$ to
$\omega_f^{\otimes2}(\sum_i P_i)$ has zero divisor
\[
          2Z+\sum_I(|I|-2)(f^*D_I-C_I).
\]
Its source is pulled back from a line of class $-H_Z$. The
projective section thus defined has graph closure $\bar B$.
If the subsets of positive weight on a given tree form a chain,
the map is nonzero at a general point on the far side of the
last edge. If all weights are zero, it is nonzero away from $Z$.

On a fixed dual tree two incomparable subsets are disjoint.
To have positive weight
they must therefore be complementary triples $I,J$. The middle
component then has just three special points, namely $Z$ and the
two attaching nodes. Further nodes within either tail have weight
zero. Along
\[
 C=D_I\cap D_J\simeq\Mb_{0,4}\times\Mb_{0,4}
\]
the section vanishes on the entire fiber. Since $C$ is reduced,
all its coefficients belong to the ideal $(t_I,t_J)$ of $C$.
For the reverse inclusion, choose a smooth unmarked point on
each tail and extend it locally to a section. The displayed zero
divisor shows that evaluation on the $I$-tail gives $t_J$ times
a unit, and evaluation on the $J$-tail gives $t_I$ times a unit.
Thus the base ideal is exactly $(t_I,t_J)$ even at further degenerations.
Here we may evaluate in the bundle allowing poles at all the marks,
as in the introduction.

Thus $p$ blows up ten disjoint smooth centres, one for each
unordered pair of complementary triples. Write $E_C$ for the
exceptional divisor over $C$. The base ideal pulls back to
$\cO(-\sum_C E_C)$, so
\[
       \zeta=p^*H_Z-\sum_C E_C,\qquad
       p^*\psi\,\zeta^m=p^*(\psi H_Z^m)\quad(m\ge 1).
\]
The second identity holds because $\psi|_C$ comes from the fixed
three-pointed component. The blowup and line bundle also follow
from \cite[Theorems~1.1 and~1.2(a,b)]{Ng0}, with weights
$(-1,(1/2)^6)$. Part~(c) of that theorem excludes the double zero.

\smallskip\noindent\emph{The intersections with the cotangent class.}
Put $B_k=\sum_{|I|=k} D_I$, $S=B_4$ and $T=B_3$. For two fixed
poles the sum of the splits separating both from $Z$ is $\psi$,
by successively forgetting all other poles down to $\Mb_{0,3}$.
Summing over the fifteen pairs gives
\[
             15\psi=B_2+3T+6S+10B_5 .
\]
Since $\psi B_5=0$, in products containing $\psi$ we can use
\[
             H_Z\equiv-4\psi+2S+T,\qquad
             \delta_C\equiv15\psi-5S-2T.
\]
For a cubic monomial $u$ write $\langle u\rangle=\int_M\psi\,u$.
The only nonzero values are
\[
\begin{array}{c|rrrrr}
 u&\psi^3&S^3&\psi T^2&ST^2&T^3\\ \hline
 \langle u\rangle &1&15&-20&-60&80 .
\end{array}
\]

Indeed, distinct four-element sets give disjoint divisors and
distinct compatible triples are complementary, so their product
is killed by $\psi$. On $D_I=\Mb_{0,k+1}\times\Mb_{0,8-k}$
the self-restriction is $-\psi_*-\psi_\circ$, with one cotangent
class at each branch of the node. The mark $Z$ lies on the second
factor. For $k=4$ this factor has dimension one, already filled
by $\psi$. Each such divisor therefore contributes
$\int_{\Mb_{0,5}}\psi_*^2=1$ to $\langle S^3\rangle$.
For $k=3$ the first factor has dimension one. Each triple
contributes $-1$ to $\langle\psi T^2\rangle$ and
$2\int_{\Mb_{0,5}}\psi\psi_\circ=4$ to $\langle T^3\rangle$.

A triple and a four-element set can meet only by inclusion.
The three factors then have dimensions $1,0,1$, in order from
the triple to $Z$. Only repetition of the triple can fill the
first factor. Its self-restriction gives $-1$ for each of the
$20\cdot3$ inclusions. The remaining vanishings follow by dimension,
and $\int_M\psi^4=1$. Substitution gives
\[
  \langle\psi H_Z^2\rangle=16-20=-4,\qquad
  \langle S H_Z^2\rangle=60-60=0,\qquad
  \langle T H_Z^2\rangle=160-240+80=0.
\]
Eliminating $B_2$ with the two-pole relation gives
\begin{equation}\label{profile}
 \langle H_Z^3\rangle=16,\qquad
 \bigl(\langle B_k H_Z^2\rangle\bigr)_{k=2}^5=(-60,0,0,0).
\end{equation}
In particular $\langle\delta_C H_Z^2\rangle=-60$.

\smallskip\noindent\emph{Omitting the cotangent class.}
Let $x,y$ be the point classes of the two factors of a centre $C$.
Only the two defining divisors have positive weight on $C$, so
$H_Z|_C=-x-y$. The normal bundle is
$\cO(-1,0)\oplus\cO(0,-1)$. Write $E=E_C$ and $\pi_E:E\to C$.
For the projectivization of lines put $\theta=c_1(\cO_E(1))$.
Then $E|_E=-\theta$, $(\theta-x)(\theta-y)=0$ and
$(\pi_E)_*\theta=1$. Consequently
\[
 \int_{\bar B}(p^*H_Z)^2E^2=-2,\qquad
 \int_{\bar B}p^*H_Z E^3=-2,\qquad
 \int_{\bar B}E^4=-1.
\]
The term linear in $E$ integrates to zero. Each centre thus
contributes $6(-2)-4(-2)-1=-5$ to the difference
$\int_{\bar B}\zeta^4-\int_M H_Z^4$.

We can compute the second integral independently. For $k=3,4,5$
the restriction of $H_Z$ to $D_I$ is the sum of the two classes
\[
 A_I=-(k-2)\psi_*+\sum_{J\subsetneq I}(|J|-2)D_J,\qquad
 B_I=\sum_{J\subseteq I^c}(|J|-2)D_J
\]
on the first and second factor respectively, summing only over
stable splits. Indeed, the strict supersets of $I$ give divisors
$D_{\circ K}$ on the second factor, with $\varnothing\ne K\subsetneq I^c$
and the flag $\circ$ on the side of $K$. For each pole $p\in I^c$
their sum over $K$ containing $p$ is $\psi_Z$ and the sum
over $K$ omitting $p$ is $\psi_\circ$, by the same two-point rule as above. Thus the
supersets contribute $(k-2)(\psi_Z+\psi_\circ)+(6-k)\psi_Z$,
cancelling $-4\psi_Z$ and the second part of the self-restriction.

For $k=3$ we have $\int A_I=-1$ and $\int B_I^2=-1$,
since $B_I$ is one boundary curve on $\Mb_{0,5}$. For $k=4,5$
we have $B_I=0$. For $k=5$ write $A_I=-3P+2U+V$ on
$\Mb_{0,6}$, where $P=\psi_*$ and $U,V$ sum the four- and
three-pole divisors. The nonzero cubic integrals are
\[
\begin{array}{c|rrrrr}
  &P^3&PV^2&U^3&UV^2&V^3\\ \hline
 \int &1&-10&5&-20&20 .
\end{array}
\]
Indeed each triple has two one-dimensional factors, each quadruple
has the flag on a rigid component, and the $5\cdot4$ nested pairs
each contribute $-1$ to $\int UV^2$ by self-restriction of the
triple. Thus $\int A_I^3=3$ for $k=5$. In order of increasing
$k$ the three values of $\int_{D_I} H_Z^3$ are $3,0,3$. We obtain
\[
 \int_M H_Z^4=-4\cdot16+20\cdot3+3\cdot6\cdot3=50,\qquad
 \int_{\bar B}\zeta^4=50-10\cdot5=0 .
\]
The vanishing also follows from Nguyen's
\cite[Lemma~5.4]{NgS}, since the weight at $Z$ is $-1$.
The two terms $50$ and $-50$ explain why the top power
vanishes here, as predicted by Lemma~\ref{vanish} and \eqref{pull}.
With the cotangent insertion, the exceptional divisors instead
drop out separately.

\smallskip\noindent\emph{Comparison with the known values.}
By the projection formula $\pair{\zeta}=16$ and $\pair{\delta_C}=-60$.
Theorems~\ref{main} and~\ref{dynamics} therefore give
\[
 \Vol=\frac{8\pi^4}{3},\qquad \Vol_{\rm all}=\frac{\pi^4}{384},
 \qquad L^+=0,\qquad \pi^2\cA=\frac{15}{8}.
\]
The first value agrees with the labelled volume of Athreya, Eskin
and Zorich \cite[Theorem~1.1, Remark~1.2 and Section~4.1]{AEZ} and with
\cite[Appendix~A]{GouV}. The last agrees
with the genus-zero formula \cite[Theorem~3(a)]{EKZ}. The six fixed lifts of the poles leave the integral
minus homology unchanged by Section~\ref{sec:conventions}.

\smallskip\noindent\emph{The hyperelliptic component in genus three.}

We can use the same sphere to test both ratios when the absolute
dimension is four and there are two relative periods. Add an ordinary
point $O$ and take the double cover branched at $Z,O$ and the six
poles. The pullback has orders $6,2$ at the ramification points
$W_Z,W_O$ and is regular elsewhere. It is primitive. Indeed
$K_C\sim4W_Z$, whereas half the zero divisor differs from $4W_Z$
by $W_O-W_Z$, which is not principal. This is the component
$\QQ_3^{\rm hyp}(6,2)$ of \cite[Section~1.1.3 and Theorem~1.2]{Lan}.
Here $a=4$, $r=2$ and $D=6$. The orientation cover of this
quadratic differential is unramified. It is distinct from the
branched cover just used to construct the differential.

Let $M_8=\Mb_{0,8}$ and let $f:M_8\to M$ forget $O$. Denote by
$\psi_Z^{(8)}$ the class at $Z$ on $M_8$. Work on the normalization
of the closure of the smooth correspondence in the fiber product
over $M_8$ of the labelled admissible covers and the pullback of the
incidence space of Section~\ref{sec:a4}. The differential line pulls
back unchanged on adding $O$ by Section~\ref{sec:ordinary}. On the
branched cover, a rational component above a one-node tail has
two branch marks and two unramified attaching points. A split
component is stable, and a component over two or more nodes has
at least two node branches.
On smooth fibers the order at $Z$ changes from two to six.
In families, pullback at a branch marking takes a local term
of order $d$ to one of order $2d+2$. At nodes the squared
logarithmic frame is multiplied by the square of the local
degree. Only unmarked rational bridges can contract. On each
bridge the squared dualizing line is trivial, and the values
at the two ends determine the section. It descends since the
contraction pulls back the dualizing line and pushes the
structure sheaf to the structure sheaf. A nonzero section
cannot be supported on these bridges alone. The resulting
map to the incidence closure therefore preserves the
differential line even where the form vanishes on a component. The degree over $M_8$ is
$1/2$ from the deck group. In the other direction the hyperelliptic
quotient is unique and the poles can be ordered in $6!$ ways. The
two labelled zeros are distinguished by their orders. Including their
cotangent factors, the multiplier for integration on $M_8$ is
\[
                      c=\frac{1}{2\cdot6!\cdot 2^2}.
\]
Indeed each ramification cotangent class is half the base class.
Moreover $\psi_Z^{(8)}\psi_O=f^*\psi\,\psi_O$, since the correction
lies on the rigid tail carrying $Z,O$. It follows that the factor
$\psi_Z^{(8)}\psi_O$ kills the exceptional terms of
Section~\ref{sec:a4}. In these products we may replace $\zeta$ by
$f^*H_Z$. Since $f_*\psi_O=5$, \eqref{profile} gives
$\pair{\zeta}=5\cdot16c$.

For the other two pairings we need the boundary classes of the
branched cover. The sign in $\lambda^+$ refers to the orientation
involution. Here the invariant subbundle on the orientation cover is
the pullback of the full genus-three Hodge bundle on the quadratic side. On the unmarked hyperelliptic stack in genus three,
Cornalba's relation \cite[(1)]{Corn} gives
\[
        28\lambda=3\xi_{\rm irr}+8\xi_1+8\delta_1 .
\]
Here $\xi_{\rm irr}$ is the class of a single nonseparating
node, $\xi_1$ counts a conjugate pair of nodes once, and $\delta_1$
is the separating class. For a split of the eight branch points
with smaller part of size $i$, the coefficients on $M_8$ are
\[
\begin{array}{c|ccc}
 i &2&3&4\\ \hline
 \delta_C&2&1/2&2\\
 28\lambda^+&6&4&8
\end{array}
\]
We compute these divisor classes first on the normal admissible
cover stack over $M_8$ and then pull them back to the correspondence.
For $i=2$ the inverse image of the tail is a rational bridge.
If the bridge carries a retained mark, its two nodes each have
order one. If the bridge is contracted, the two smoothing orders
add to give a single node of order two. For $i=3$ the
node is ramified, so the base parameter is the square of the cover
parameter. For $i=4$ the two nodes smooth together with the same
parameter as the base. They count twice in the full boundary.

Above $D_I$, $|I|=k$, the point $O$ can lie on the side of $Z$
or on the side of $I$. The degrees of $\psi_O$ on these two
components of the generic fiber are $6-k$ and $k-1$, respectively,
by the logarithmic dualizing formula. Their sum is five, as required. A new two-point tail containing
$O$ contributes zero. The resulting coefficients are constant for
fixed $k$, so by \eqref{profile} only $k=2$ contributes. The two
placements then give $i=2,3$ with degrees $4,1$. Thus
\[
 \pair{\zeta}=\frac1{72},\quad
 \pair{\lambda^+}=-60c\,\frac{4\cdot6+4}{28}=-\frac1{96},\quad
 \pair{\delta_C}=-60c\left(4\cdot2+\frac12\right)=-\frac{17}{192}.
\]
With stack weights Theorems~\ref{main} and~\ref{dynamics} give
\[
      \Vol=\frac{8\pi^4}{135},\qquad L^+=\frac32,\qquad
      \pi^2\cA=\frac{51}{16}.
\]

For a check in period coordinates start with the sphere volume $16\pi^4/3$
from \cite[Theorem~1.1]{AEZ} and Section~\ref{sec:ordinary}.
The orientation cover upstairs is a double cover of the genus-two
orientation cover $E$ of the sphere, branched over the lifts of
$Z,O$. Transfer from $E$ lands in the minus part, since the
involution descends to the hyperelliptic involution of $E$.
Moving cycles off the branch points and summing both lifts
doubles the intersection pairing. Its image has determinant $2^4$,
the full minus determinant by Lemma~\ref{lattice}. Thus the
four absolute periods double. The connecting paths project to
the corresponding paths on $E$ modulo absolute cycles. On $E$
the fixed pole lifts allow all of $\Z^2$ as endpoint coefficients.
Upstairs \eqref{chain} gives the even-sum lattice with basis
$(1,1),(1,-1)$. The two diagonal blocks in integral period
coordinates therefore have absolute determinants $2^4$ and $2$.
Doubling the area contributes $2^{-6}$, giving
\[
       \frac{16\pi^4}{3}\,
       \frac{2^8\cdot 2^2}{2^6\cdot 2\cdot 6!}
          =\frac{8\pi^4}{135}.
\]
This agrees with \cite[Proposition~6, Remark~3 and Table~4]{Gou}
after division of the tabulated volume by two for the involution.
The area constant agrees with the same table. Finally
\cite[Corollary~3]{EKZ} gives $L^-=3/2$ and
\cite[Theorem~2(b)]{EKZ} gives $L^+=L^-$ since there are no odd orders.

\section{The choice of relative endpoints}\label{sec:orientation}

In this section $Y$ is the source of a double cover,
$h=-\xi$ is the class of the line of one-forms on $Y$, and
$K=4\pi^2\cA(Y)$ uses area one on $Y$. For the elliptic
examples one can go from Lemma~\ref{double} directly to
Section~\ref{sec:family}.

On a full orientation-cover locus without ordinary markings
downstairs, choosing one lift of each even zero gives the product $\Psi$ of the quadratic stratum.
By \eqref{vd}, every vertical divisor on the marked cover
space pairs to zero with $h^{a-2}\Psi$. To transfer the two
ratios to the cover we must compare the Hodge and nodal classes
of the two curves.

\subsection{The boundary class on the cover}

Let the marked points of the Abelian stratum be precisely the
zeros, of orders $k_i>0$. On its projective multi-scale space
the class of \eqref{diagnostic} is
\begin{equation}\label{ambientD}
 \mathcal D_\mu
 =\sum_\Gamma \ell_\Gamma
  \left(\sum_{i\text{ below}}\frac{k_i(k_i+2)}{k_i+1}
                   -\sum_{e\in E(\Gamma)}p_e\right)[D_\Gamma].
\end{equation}
Here the sum is over two-level divisors, $p_e$ is the prong
number of a vertical edge and $\ell_\Gamma$ is their least common
multiple. This is Proposition~6.3 of Chen, Costantini and
M\"oller \cite{CCM}, in our notation. Indeed the differential
line there has class $h$, and the pushforward of the square of
the relative dualizing class is $12\lambda_Y-\delta_Y$. At the
lower end of an edge the order $-p_e-1$ contributes
$-p_e+1/p_e$ to the lower-level sum. Subtracting $1/p_e$
leaves $-p_e$. The identity pulls back to a proper model of
any of our loci by taking the closure of the graph. One must
pull back the divisors with their multiplicities.

One can see the multiplicities directly on the universal
curve. At a general point of $D_\Gamma$, write $F$ for
the sum of the lower components. The zero divisor of the
universal form has vertical part $\ell_\Gamma F$. In the
square of the relative dualizing class a lower marking of
order $k$ contributes to the vertical coefficient
\[
 \ell_\Gamma\left(2k-\frac{k^2}{k+1}\right).
\]
Indeed the cross term gives $2k\ell_\Gamma$, and restriction
to the section gives $(k+1)\psi=h+\ell_\Gamma[D_\Gamma]$
away from the other divisors. On a transverse disk the two
branches of the special fiber at an edge have intersection
$1/m$ in the total space $xy=t^m$, by the cyclic quotient
chart, where $m=\ell_\Gamma/p_e$. Since the whole fiber
pairs to zero with $F$, the term $\ell_\Gamma^2 F^2$
contributes $-\ell_\Gamma\sum_e p_e$. This recovers the
coefficient in \eqref{ambientD}.

The weights in \eqref{ambientD} are nonnegative. A lower vertex
of genus $g_v$ with $n_v$ incident edges contributes
\[
 2g_v-2+n_v+\sum_{i\text{ on }v}\frac{k_i}{k_i+1}
\]
by the order equation. For $g_v=0$ and $n_v=1$, stability
requires at least two marks, each contributing at least $1/2$.
Equality holds precisely for two simple zeros. For $g_v=0$
and $n_v=2$ there is at least one mark. All other vertices
give strictly positive contributions.
Even where a coefficient is positive, deciding which insertions
annihilate the divisor requires an intersection calculation.

\smallskip\noindent\emph{Full Abelian strata.}
We first explain the boundary convention in the full stratum
of holomorphic one-forms of genus $g\ge2$. With mark $i$ as
reference zero put $\beta_i=\xi^{2g-2}\prod_{j\ne i}\psi_j$.
The formula of \cite[Theorem~1.4, (8)]{CMSZ} uses the
nonseparating class $\delta_0$. On each component $S$, van Ittersum and Sauvaget
\cite[Theorem~3.2, p.~584]{vIS} give
\[
  K=\frac{\int_S\beta_i\delta_0}{\int_S\beta_i h}.
\]
Here we use the published version, with the factors in the
product in (9) indexed by $j\ne i$ as in the proof of
\cite[Proposition~3.11]{vIS}. Thus the insertion is
$\beta_i\prod_{j\ne i}(k_j+1)$. The scalar cancels and
$h=-\xi$ accounts for the sign.

To compare the two boundary classes, pull the pairing back
to the multi-scale space. We claim that $\beta_i$ has degree
zero on every vertical divisor. Pass to the simple cover of
\cite[Propositions~4.4 and~4.9]{CMZC}. The class $\xi$ comes
from the upper factor by (34) there. Gluing the marked curves
shows that each $\psi_j$ comes from its own level. Let $g_t$ be the sum of the genera
of the upper vertices. If $g_t<g$, then $\xi^{2g_t}=0$ there.
Indeed the top differential gives a line in the sum of the
Hodge bundles of the upper curves. On a resolution this sum
together with its dual has trivial total Chern class by
Mumford's relation. Quotienting by the line gives the vanishing
as in Lemma~\ref{vanish}.

If $g_t=g$, the graph is a tree and all lower vertices are
rational. Let $v_t,v_b$ count upper and lower vertices, and let
$n_t$ count only the original upper markings. The $v_t+v_b-1$
upper ends of the edges are additional marked points. Summing
the dimensions of the holomorphic strata on the upper vertices
and removing one common scale gives
\[
  2g-v_t+n_t+(v_t+v_b-1)-1=2g-2+n_t+v_b.
\]
The upper factor has no residue constraints. It supplies at most
$2g-2+n_t$ in codimension to $\beta_i$. Since $v_b\ge1$,
the lower factor receives more than its dimension. Dividing
by the finite covering degree gives the vanishing.

A general horizontal divisor has a single node with nonzero
residue. It is nonseparating by the residue theorem. Thus the
difference between the total and nonseparating boundary classes
is supported on the vertical divisors. This proves the formula
with $\delta_Y$. By \eqref{ambientD} we also have
$\int_S\beta_i\mathcal D_\mu=0$, so \eqref{diagnostic} gives
the Hodge formula. This argument uses the full dimensions of
the level factors.

\par\Needspace{17\baselineskip}
The following comparison applies both to orientation covers
and to the double covers of elliptic curves in Section~\ref{sec:family}.

\begin{lemma}\label{double}
Let $\pi:Y\to Z$ be a family of admissible double covers over
a smooth base, with the curves smooth over a dense open set. Mark all branch values on
$Z$ and allow further unramified markings. Mark their entire
inverse image on $Y$ and assume both pointed curves are stable.
Write $\nu_\pi$ for the divisor counting ramified nodes with
their smoothing orders on $Y$, and $\psi_j^Z$ for the cotangent
classes at the branch values. Then
\begin{equation}\label{doublelaw}
 \begin{aligned}
 \delta_Y&=2\delta_Z-3\nu_\pi ,\\
 12\lambda_Y-\delta_Y
   &=2(12\lambda_Z-\delta_Z)+\tfrac32\sum_j\psi_j^Z ,\\
 \lambda_Y&=2\lambda_Z+\tfrac18\sum_j\psi_j^Z-\tfrac14\nu_\pi .
 \end{aligned}
\end{equation}
The same identities hold after forgetting any subset of the
ramification markings on $Y$ and stabilizing, provided the
resulting pointed type is stable. The markings of $Z$ are
retained and $\nu_\pi$ is computed before forgetting. The cotangent lines at the remaining marks of $Y$
are unchanged.
\end{lemma}

\begin{proof}
Work over transverse disks at the generic points of divisors,
in stack charts. An unramified node of thickness $m$ on $Z$
has two lifts of thickness $m$. A ramified node of thickness
$m$ on $Y$ lies over one of thickness $2m$. Its contribution
to $\delta_Y-2\delta_Z$ is $m-2(2m)=-3m$, proving the first
identity.

Let $K_Y,K_Z$ denote the relative dualizing classes, and let
$R_j$ be the ramification sections. In the logarithmic frames
at a node the pullback multiplies the generator by the local
degree. Thus
\[
 K_Y=\pi^*K_Z+\sum_jR_j,\qquad
                  2\psi_{R_j}=\psi_j^Z .
\]
For the fully marked cover these are the pullbacks in
Schmitt and van Zelm \cite[Lemma~3.9, (8)--(10)]{SvZ}.
Their $\kappa$ uses the log dualizing class with all sections
added. Here we work with the untwisted classes $K_Y,K_Z$.
One may check the first equality off the nodes, since their
locus has codimension two in the normal total space. Square
and push forward to the base. At each section the cross term
contributes $2\psi_j^Z$ and the self-intersection contributes
$-\psi_j^Z/2$. The second identity follows from Mumford's
relation for the untwisted dualizing class \cite[p.~306]{Mum}.
The third follows by subtraction.

Forget one fixed marking at a time. A component that becomes
unstable is invariant under the involution. If it were a
rational tail, its attaching point and the one other marking
on it would both be fixed. Together with the forgotten point
this would give three fixed points on the normalization,
forcing the involution to be the identity there. This is
impossible on an admissible double cover. On any component
surviving a contraction the action on a dense open set is
unchanged, so the argument applies at each step. The only
contractions are therefore of rational bridges left without
marks. The smoothing orders add, no surviving section is
affected, and stabilization preserves the Hodge bundle.
\end{proof}

We return to the notation of Theorem~\ref{dynamics}, with $Y=\hC$.
On a stack or a singular correspondence we use \eqref{doublelaw}
on a smooth proper model after finite base change, dividing out
its degree in intersection numbers.
The branch of the Abelian locus is the image of a connected
choice of the ordered lifts. The following gives the reduction
suggested after Conjecture~4.3 in \cite{CMS}. For odd orders alone see the area formula in
\cite[Corollary~1.3]{CGM} and the Hodge formula in
\cite[Corollary~1.2]{CGM}.

\par\Needspace{10\baselineskip}
\begin{corollary}\label{adapted}
Suppose there are no ordinary markings downstairs and at least
one positive even zero. On the full orientation-cover locus
choose one lift $P_i^+$ of each even zero. There is a common
reference zero such that the paths to the $P_i^+$ give integral
coordinates on the saturated relative kernel of the marked
Abelian locus. For $A=\prod_i\psi_{P_i^+}$ one has
\[
 K[A]=4\pi^2\cA(Y),\qquad L[A]=L^++L^- .
\]
Either lift in each pair gives the same class on the cover
correspondence. Here $L^-$ is the sum on the anti-invariant
part and each area constant uses its own unit-area surface.
\end{corollary}
\begin{proof}
First we justify forgetting the regular fixed points over
simple poles. Consider a disk in the smooth Abelian stratum
with all zeros labelled and with the chosen cover data on
the punctured disk, after finite base change. The involution
extends uniquely, since the isomorphism space from the stable
pointed family to the same family with the two labels in each
pair exchanged is finite over the disk. The relations
$\iota^2=1$ and $\iota^*\omega=-\omega$ extend, so the special
involution is nontrivial. Its derivative at each fixed point
is $-1$, by linearization. The fixed locus is therefore
\'etale over the disk and finite by properness. The fixed
zeros form disjoint sections of this locus and each exchanged
pair stays distinct. The remaining fixed points are regular
and can all be restored with their labels after finite base
change. This gives a limit on the same fully marked branch
of Section~\ref{sec:forms}. Thus the forgetful map on these
cover data is proper in the smooth stratum. It has finite
fibers since there are finitely many involutions and labellings.

Write $\Sigma_Y$ for the zeros and $\widehat\Sigma$ for the
full marking upstairs. In period charts the map on the cones
is the restriction
\[
 H^1(Y,\widehat\Sigma;\C)^-\ \longrightarrow\ H^1(Y,\Sigma_Y;\C)^- .
\]
Before taking minus parts this is surjective, with kernel
the functions on the forgotten fixed points, by the exact
sequence of the triple. Taking minus parts is exact and
kills this kernel, so the displayed map is an isomorphism.
It commutes with the real linear action on periods. Thus
the image is a closed immersed affine locus. The map has constant
Jacobian in flat frames. On each branch it takes the lifted
period measure to Lebesgue measure up to a constant. As in
Section~\ref{sec:forms}, coincident germs contribute their
finite degrees and distinct germs meet in measure zero.
Forgetting the marks preserves area. In lifting the downstairs
probability, take the ordered lifts and the sign of $\omega$
together modulo the simultaneous deck action. Give the resulting
choices on our component equal weight. Rescaling the one-form to
area one gives the normalized period measure on the marked
image. We use ergodicity on the unlabelled image of the
downstairs probability as in Section~\ref{sec:forms}.
The Hodge cocycle is unchanged by forgetting labels. If a
regular mark cuts a cylinder, the pieces have the same
circumference and their areas add. Thus both statistics descend,
and no ergodicity assertion for a finite lift is needed.

We next choose paths. Before forgetting,
the relative kernel is the entire minus part of the space of
functions on the marked points modulo constants.
To compute the saturated lattice on the Abelian locus,
intersect the resulting space with the integer-valued functions
on the \emph{zeros} modulo integral constants. An anti-invariant
representative takes values $\pm x_i$ on the pairs and zero
at every fixed zero.

If an odd zero downstairs gives a fixed zero, take it as
reference. The coordinates are then the $x_i$ and the integral
condition is $x_i\in\Z$. If there is no fixed zero, even if
there were fixed regular points over simple poles, take
$P_1^-$ as reference. Subtracting its value gives coordinates
\[
                  2x_1,\quad x_1+x_2,\ \ldots,\ x_1+x_r .
\]
After subtraction the value at $P_i^-$ for $i>1$ is the first
coordinate minus the $i$th. Thus every integral tuple gives integral differences,
and conversely. The lattice maps isomorphically to $\Z^r$,
allowing the $x_i$ to be simultaneously integral or simultaneously
in $\Z+1/2$. This saturation after forgetting regular points
does not affect the period measure of Theorem~\ref{main}.

Next compare the intersections on the chosen component of
$\Xbar$, initially retaining the regular fixed points over
simple poles. Apply Lemma~\ref{double} to forget them upstairs.
The final type is stable since there is at least
one pair of genuine zeros. The line of one-forms pulls back
unchanged, since dualizing forms descend across the contracted
bridges. Thus $A=\Psi$ and $2h=-\zeta$ by \eqref{pull}.
The maps to the two incidence closures are generically finite
and dominant on the selected branches. Indeed each component
of the label cover dominates $B$, and a smooth marked one-form
admits only finitely many involutions. The forgotten points
are recovered as the regular fixed points. By the projection
formula the degree over each closure cancels in its own ratios.
In particular $I_A(h)\ne0$ by Theorem~\ref{main} and \eqref{cms}.

Finally let $R(\gamma)$ be the ratio of the pairings of
$\gamma$ and $h$ with $h^{a-2}\Psi$ on this component.
Equation~\eqref{vd} gives $R(\gamma)=0$ for any vertical
divisor $\gamma$. In particular $R(\nu_\pi)=0$, since every
ramified node is vertical by Section~\ref{sec:forms}. Thus
$R(\delta_Y)=2R(\delta_C)$ by \eqref{doublelaw}.

The upstairs orders are two copies of $m_i$ at an even zero
and $d_j+1$ at an odd order, where a regular lift contributes
zero. Hence $\kappa_\mu=24\kappa(d)+3\sum_{d_j\ {\rm odd}}1/(d_j+2)$.
Subtracting $\kappa_\mu h$ in \eqref{doublelaw} gives the exact identity
\[
 \mathcal D_\mu=
 2(12\lambda^+-\delta_C-12\kappa(d)h)
 +\tfrac32\sum_{d_j\ {\rm odd}}
              \left(\psi_j-\frac{2h}{d_j+2}\right).
\]
Both terms vanish modulo vertical divisors by the calculation
following \eqref{dualclass}. In particular $R(\mathcal D_\mu)=0$.

Applying \eqref{ratios} and \eqref{doublelaw} now gives
\[
 \begin{aligned}
 R(\delta_Y)&=-4\,\frac{\pair{\delta_C}}{\pair{\zeta}}
             =8\pi^2\cA(C)=4\pi^2\cA(Y),\\
 R(\lambda_Y)&=2L^++\tfrac14\sum_{d_j\ {\rm odd}}\frac1{d_j+2}
             =L^++L^- .
 \end{aligned}
\]
The last equalities use Lemma~1.1 and Theorem~2(b) of \cite{EKZ}.
\end{proof}

\smallskip\noindent\emph{Bases of paths with a common reference.}
Integration along a path defines a functional on the relative
kernel. A complex basis means a basis of its complex dual.
An integral basis means a basis of the dual of the saturated
lattice. The path
condition in \cite[Section~4.4, Conjecture~4.3]{CMS} uses the
complex coordinates. We can classify both choices. If the
reference is a fixed zero, independence forces one endpoint
in each pair. Otherwise call the reference $P_1^-$. One
must choose a point in every other pair, since only that
pair detects $x_i$ for $i>1$. These $r-1$ periods have values
$x_1+\varepsilon_i x_i$, with $\varepsilon_i=\pm1$. The last
endpoint determines the remaining coordinate as follows.
\[
\begin{array}{l|l}
\text{last endpoint}&\text{remaining coordinate}\\ \hline
P_1^+ &2x_1\\
\text{the other member of a pair already used}&2x_1\\
\text{a fixed zero}&x_1
\end{array}
\]
In the second row add the two periods in that pair. All
available rows give complex bases. With a fixed zero present,
the first two give index two and the third gives an integral
basis. Without a fixed zero the first two both give integral
bases by the calculation above. In particular the lattice
condition alone does not prescribe the cotangent product.
In the second row a pair is used twice and the pair of the
reference is omitted. Changing a path with its endpoints fixed
adds an absolute cycle, which vanishes on the relative kernel
and leaves the insertion unchanged.

\subsection{Two bases on the same locus}\label{sec:bridges}

Consider $\QQ_2(2,2)$ with the zeros ordered. Every holomorphic
quadratic differential on a smooth genus-two curve $C$ is
invariant under the hyperelliptic involution. Indeed the map
$\operatorname{Sym}^2H^0(K_C)\to H^0(2K_C)$ is an isomorphism.
Both spaces have dimension three. For a basis $\omega_1,\omega_2$,
the three quadratic monomials are independent since
$\omega_1/\omega_2$ is nonconstant.
The involution negates each one-form and fixes the products.
The holomorphic hypothesis matters. On $y^2=\prod_{j=1}^6(x-a_j)$
take $b$ distinct from the six branch values. The differential
$(\dd x)^2/((x-b)y)$ changes sign. It has a simple zero at each
ramification point, two simple poles over $b$ and order zero
at both points at infinity.

Returning to $\QQ_2(2,2)$, each zero is either fixed or
exchanged with the other.
A conjugate pair of zeros would be a canonical divisor
after halving the orders, giving a square. The zeros must therefore be two distinct
Weierstrass points. The quotient differential has four simple poles and is regular at
the images of the zeros. Conversely, branching the sphere cover over those six points
gives precisely the required primitive differential, since two distinct Weierstrass
points do not form a canonical pair.

Write $X,W$ for the two ordinary markings on the sphere and
$p_1,\ldots,p_4$ for its poles. The double cover $x:E\to\PP^1$
branched at the poles
is the quotient of an elliptic curve by negation. Write
$X=x(z)$ and $W=x(w)$, with $z,w$ free. The normalization $Y$
of the fiber product of $E$ and $C$ over the sphere is the
orientation cover of $C$. Indeed the one-form on $E$ pulls
back to a square root and the two branch sets are different.
The third double quotient $T_0\to\PP^1$ is branched just at
$X,W$ and has genus zero. The two distinct quadratic subfields
for $E$ and $T_0$ generate the function field of $Y$.
Their branch sets are disjoint, so $Y\to E$ is the base
change of $T_0\to\PP^1$ and has branch values $\pm z,\pm w$.
The anti-invariant summand of the direct image of
$\cO_{T_0}$ is $\cO_{\PP^1}(-1)$. By base change the root
on each elliptic fiber is $x^*\cO_{\PP^1}(1)=\cO_E(2[0])$, since the
fiber of $x$ over $x(0)$ is $2[0]$. Denote the corresponding zeros
by $P_X^\pm,P_W^\pm$. The elliptic Hodge class equals $h$,
since the differential pulls back from $E$. This extends over
admissible covers by pullback in logarithmic frames and descent
over contracted bridges.

Use $P_X^-$ as reference. The three remaining values in the
relative kernel are $u,v,u-v$, in the order
$P_X^+,P_W^+,P_W^-$. The first two and the last two give
bases of the same integral dual lattice. We compare the two
cotangent products on the sphere. Up to a common factor
they are $\psi_X\psi_W$ and $\psi_W^2$. The square refers to
the two distinct zeros $P_W^+,P_W^-$ with equal cotangent classes.

On $\M_{0,6}$ write $\Delta_I$ for the
boundary with one side $I$ and put
\[
\begin{array}{lll}
 A_0=\sum_{i<j}\Delta_{p_i p_j},&
 B_X=\sum_i\Delta_{Xp_i},& B_W=\sum_i\Delta_{Wp_i},\\
 G=\Delta_{XW},& T=\sum_i\Delta_{XWp_i},&
 J=\sum_{i<j}\Delta_{Xp_i p_j}.
\end{array}
\]
Set $B=B_X+B_W$. Use the admissible Klein four covers of the
six-pointed sphere, with lifts ordered after a finite cover.
We first allow $z$ and $w$ to move independently.
The identities will then pull back when a relation is imposed. Each equality below concerns
classes, with node multiplicities computed relative to the
smoothing order on the sphere.

\begin{lemma}\label{sphere}
On this correspondence one has
\begin{equation}\label{classes}
 \lambda_Y=2h+B/4,\qquad
 \delta_Y=18h+5B/2-2(G+T).
\end{equation}
\end{lemma}
\begin{proof}
In the elliptic quotient the class $12h$ is twice the sum
of the three boundary fibers after forgetting $X,W$ on the
sphere. Each node there has two unramified lifts. Thus
$6h=A_0+J$. A second relation is
\[
              A_0+6G+3T=3B/2+2J .
\]
To see it, pull back the equality of the two boundary points
$XW\mid p_i p_j$ and $Xp_i\mid Wp_j$ on $\M_{0,4}$.
Sum over ordered $i\ne j$ and divide by two. The left
partitions give $A_0+6G+3T$, and the right ones $3B/2+2J$.

For $C$ the genus-two relation $10\lambda_C=\delta_{\irr}
+2\delta_1$ \cite{Mum} gives
\[
                 10\lambda_C=2(A_0+B+G)+T+J .
\]
A two-point side gives two unramified nodes, with smoothing
orders adding on contraction of the rational bridge. A
three-point side gives a separating node of half the order.
Pullback identifies the Hodge bundles from $E,C$ with the
two nonzero character summands upstairs. This holds on nodal
fibers too, since logarithmic pullback is injective on each
space of dualizing forms, stabilization preserves those spaces
and the ranks add to three. Thus $\lambda_Y=h+\lambda_C$.

On $Y$ the node has trivial inertia when both types of branch
values occur an even number of times on its side. In that case
there are four unramified lifts. Otherwise there are two
ramified lifts, of total order one. This gives
\[
                       \delta_Y=4A_0+B+4G+T+J .
\]
Over $A_0$ the four nodes become two on contraction of unmarked
rational bridges, preserving total order. Over $B$ the tail
lifts to one rational component with two nodes and two zeros.
Over $G$ it lifts to two such components. The three-point
sides give components of positive genus. These computations
along the divisors suffice on the normal full correspondence,
which is proper and quasi-finite over the moduli stack of
six-pointed spheres. In particular no divisor lies over a
subset of codimension two. As a check, the cover $Y\to C$
is unramified on smooth fibers but has $\nu_\pi=B$. Precisely
over a mixed pair $Xp_i$ or $Wp_i$, the node inertia on the
sphere is generated by the product of the two involutions.
Its two lifts have thickness $1/2$ relative to the sphere.
Thus $\delta_Y=2\delta_C-3B$, in accord with \eqref{doublelaw}.
Substituting the two sphere relations gives \eqref{classes}.
\end{proof}

In the same notation the sphere cotangent classes satisfy
\begin{equation}\label{sixpsi}
 2\psi_{P_X^\pm}=\psi_X=h+B_X/2+G+T/2 ,
 \qquad
 2\psi_{P_W^\pm}=\psi_W=h+B_W/2+G+T/2 .
\end{equation}
The factors two come from ramification and the stabilization
just described. For the first identity, fix two poles on the
side opposite $X$ in the boundary expression for $\psi_X$.
Summing over the six pairs gives
$6\psi_X=A_0+J+3B_X+6G+3T$. Use $6h=A_0+J$ and then interchange
$X$ and $W$.

Here $a=2$ and the anti-invariant real cohomology is the
tautological plane, so $L^-=1$. There are no odd orders
downstairs, hence $L^+=1$ by \cite[Theorem~2(b)]{EKZ}.
The four simple zeros give $\kappa_\mu=6$ and hence $K=18$.
Write $\langle A\gamma\rangle$ for the pairing on the
correspondence. For any insertion $A$ with nonzero denominator,
\eqref{classes} gives
\begin{equation}\label{twoerrors}
 \begin{aligned}
 L[A]-2&=\frac{\langle AB\rangle}{4\langle Ah\rangle},\\
 K[A]-18&=\frac{5\langle AB\rangle-4\langle A(G+T)\rangle}
                  {2\langle Ah\rangle}.
 \end{aligned}
\end{equation}
Thus $\mathcal D_\mu=B/2+2(G+T)$ here. Both ratios are
correct precisely when the pairings with $B$ and $G+T$ vanish.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 comp/.style={draw=ink,fill=ink!4,thick,circle,minimum size=6mm,inner sep=0pt},
 edge/.style={draw=link,line width=1pt}]
\foreach \x/\l/\r/\g/\k in {0/2/4/0/1,7/3/3/1/1}{
 \begin{scope}[shift={(\x,0)}]
 \node[comp] (a) at (0,0) {$0$};
 \node[comp] (b) at (2.8,0) {$0$};
 \draw[edge] (a)--node[below] {$t$} (b);
 \node[below] at (0,-.33) {$\l$ points};
 \node[below] at (2.8,-.33) {$\r$ points};
 \node[comp] (c) at (0,1.6) {$\g$};
 \node[comp] (d) at (2.8,1.6) {$\k$};
 \foreach \u/\v in {c/a,d/b}
   \draw[-{Stealth[length=1.6mm]},thin,ink!65] (\u)--(\v);
 \ifnum\l=2
   \draw[edge] (c) to[bend left=24] node[above] {$t$} (d);
   \draw[edge] (c) to[bend right=24] node[below] {$t$} (d);
 \else
   \draw[edge] (c)--node[above] {$u$} node[below] {$u^2=t$} (d);
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{The genus-two double cover of a six-pointed sphere at a two-point and a three-point split, before stabilization. Vertex labels give genera. Edge labels compare smoothing parameters up to units.}\label{fig:six}
\end{figure}

By \eqref{sixpsi} we can write the two changes together.
Omitting the factor $1/4$ common to both products gives
\[
       (u,v)\longmapsto(v,u-v),\qquad
       \psi_X\psi_W\longmapsto\psi_W^2 .
\]
Put $T_2=A_0+B+G$ and $T_3=T+J$.
Up to the common degree, the intersections on $\M_{0,6}$ are
\[
\begin{array}{c|rrrrrr|rr}
 & h & T_2 & T_3 & B & G & T & K[A]&L[A]\\ \hline
 \psi_X\psi_W &3&12&6&0&0&0&18&2\\
 \psi_W^2     &1&10&0&4&0&0&28&3
\end{array}
\]
Indeed a two-point tail must avoid both marks for the mixed
product. There are six choices, each of weight
$\int_{\M_{0,5}}\psi_X\psi_W=2$. For the square the tail need
only avoid $W$, giving ten choices of weight one. A three-point
split requires the two marks on opposite sides, giving six
terms for the mixed product and none for the square. The column
for $h$ follows from $6h=A_0+J$. Thus the same relative lattice
admits two bases giving different predictions in \eqref{source}.

The first row also checks the normalization downstairs.
On the genus-two cover of Figure~\ref{fig:six},
$\delta_C=2T_2+T_3/2$ and $10\lambda^+=2T_2+T_3$.
The stack of admissible double covers with the six points
ordered has degree $1/2$ over the sphere moduli space and
degree $4!$ over the ordered quadratic stratum from ordering
the poles. The hyperelliptic involution occurs on both sides
of the latter map. To extend the four-pole differential,
apply the ordinary-marking construction of
Section~\ref{sec:ordinary} twice. The resulting differential
on the six-pointed sphere is nonzero on some component of
every fiber. Its pullback is regular at the ramification
sections and extends at the nodes in squared logarithmic
frames. In stabilizing the cover with the two zeros marked,
only unmarked rational bridges can contract.
Indeed a connected rational lifted component has exactly two
branch points including ramified nodes. If such a rational component lies over a one-node tail,
the tail has at least two branch marks. These exhaust the two
branch points, leaving two unramified attaching points upstairs. A component with two
or more nodes has at least as many node branches upstairs.
Unbranched split components are stable. On a contracted
bridge the dualizing line is trivial and the differential
descends by matching residues, or by the projection formula
for the contraction. These facts give the map to $\bar B$
and preserve the cotangent lines at both zeros. Thus with
$c=1/(2\cdot4!\cdot 2^2)$,
\[
 \pair{\zeta}=-6c,\qquad \pair{\delta_C}=27c,\qquad
 \pair{\lambda^+}=3c .
\]
Theorems~\ref{main} and~\ref{dynamics} give $\Vol=2\pi^2/3$,
$L^+=1$ and $\pi^2\cA(C)=9/4$. The volume agrees with
\cite[(30) and Remark~3]{Gou} after division by the symmetry
of the third hyperelliptic type.

\smallskip\noindent\emph{Restricting the relative motion.}
Impose $w=mz+u$, with $m\ge1$ an integer and $u$ now a point
of order three on $E$. The branch values $\pm z,\pm w$ have
the form \eqref{points}. Only one relative direction remains,
so the product in Corollary~\ref{adapted} has codimension two
where we need a divisor. For $m=1$ each of the four zeros
can be an endpoint of a primitive path coordinate, yet all
four give $(41/2,9/4)$ in place of $(18,2)$. We prove this in
Proposition~\ref{oratio} using the collision sections of the
elliptic family.

\section{Double covers of elliptic curves}\label{sec:family}

Eskin, Masur and Schmoll \cite[Section~3.1]{EMS} use a lattice and
a relative displacement to parametrize torus covers in genus two.
We use period coordinates and modular fibers as in
Schmoll \cite{Schmoll,SchmollMod}. For cyclic covers with freely varying branch
values on a torus, the degree-two area constant $15/(4\pi^2)$
also occurs in the work of Aulicino, Calderon, Matheus,
Salter and Schmoll \cite[Corollary~F and the discussion following it]{ACMSS}.
The linear relations among our branch values reduce the
intersection problem to a surface. Sections over the modular curve record
collisions, while the components of a singular fiber sample the
monodromy of a cylinder at equally spaced heights.

In this section $h$ on the elliptic surface denotes $h_E$.
Its pullback agrees with that of $-\xi$ on the source.
Here $b=2g-2$ counts the branch values, $\cT$ denotes the set
of collision parameters and $\cT_i$ the subset involving mark
$i$. Let $D_t$ be the section $z=t$ and write
$H_U=h+\sum_{t\in U}D_t$. On a common correspondence we will
compare the source, the original pointed elliptic target and
the auxiliary target $(E,0,Nz)$ by the identities
\[
  2\psi_i^Y=\psi_i^E=H_{\cT_i},\qquad
  \Theta_N=H_{E[N]},\qquad
  \Theta_N-2\psi_i^Y=\sum_{t\in E[N]\setminus\cT_i}D_t .
\]
For nonempty $U\subseteq E[N]$, Proposition~\ref{test} gives
two conditions for $H_U$ to recover both invariants. It must
include every collision, and its sections must sample the
correct mean cylinder weight at the cusps. The first condition
alone determines whether the error in \eqref{diagnostic}
vanishes. In the four-root average used for
Theorem~\ref{counter} every section gives the same weight.

\subsection{Covering data and the affine measure}

For the branch values \eqref{points} fix an even level $n\ge4$
over which all $t_i$ are given, with a fixed Weil pairing for
the ordered basis. The full level curve is connected. Write
$s_{\rm br}=\sum_i a_i$ and $t_*=\sum_i t_i$.
A cover is determined by a square root of the line bundle of
the branch divisor. Identify $\pic^{b/2}(E)$ with $E$ by adding
the points of a divisor. The root has coordinate $R$ with
\begin{equation}\label{roots}
                        2R=s_{\rm br}z+t_* .
\end{equation}
This follows by decomposing the direct image of the structure
sheaf into its invariant and anti-invariant lines. Conversely,
the branch section constructs the double cover from a root.
The cover is connected since it ramifies. Riemann--Hurwitz
gives genus $g$, and each branch value lifts to one simple zero.

Suppose first that $s_{\rm br}$ is even. After a finite
level change the roots split into four sections
$R=(s_{\rm br}/2)z+\rho$, where $2\rho=t_*$. At the original
level each connected component corresponds to an orbit of
these sections under monodromy. When $s_{\rm br}$ is odd,
choose one such $\rho$ after base change and write
\[
            z=2\widetilde z,\qquad R=s_{\rm br}\widetilde z+\rho .
\]
The inverse is $\widetilde z=R-\rho-\tfrac12(s_{\rm br}-1)z$,
where the coefficient of $z$ is integral. The four choices of
$\widetilde z$ above $z$ thus give all four roots. They belong to
one connected family even on a fixed smooth elliptic curve,
since removing the finitely many collision points leaves the
parameter curve connected.

Choose a multiple $N$ of $n$ over which the halves of $t_*$
are defined and all solutions of
\[
                  (a_i-a_j)z=t_j-t_i\qquad(a_i\ne a_j)
\]
are $N$-torsion. For instance one can take a common multiple
of $2n$ and the numbers $n|a_i-a_j|$ for unequal coefficients.
Any larger multiple works. Write $E[N]$ for the set of
sections in the chosen frame, $\cT\subseteq E[N]$ for the set
of distinct solutions of all these equations, and $\cT_i$ for
the subset where $P_i$ meets another mark. These sets depend
only on the branch values.

For even $s_{\rm br}$ each linear root at level $N$ dominates
its original component at level $n$. We may use any one of
these roots to compute ratios of classes from the image, or
average over the full inverse image of the component. A section
introduced only at higher level can distinguish the roots.
For odd $s_{\rm br}$ the connected parameter curve still has
degree four over $z$ at every higher level.

Here is a sufficient condition for transitivity before raising
the level.

\begin{lemma}\label{transitive}
At level $n$ the four roots are in one orbit if $s_{\rm br}$ is odd or if
$t_*\notin 2E[n]$.
\end{lemma}
\begin{proof}
Only the case of even $s_{\rm br}$ remains. Represent $t_*$ by a vector
$v$ modulo $n$ with at least one odd entry. The four halves
are the lifts of $v$ modulo $2n$. For a primitive integral
column $d$ the transformation
$x\mapsto x+n\det(d,x)d$ belongs to $\Gamma(n)$. When
$\det(d,v)$ is odd it adds $nd$ to each lift modulo $2n$.
The two nonzero vectors modulo two distinct from the reduction
of $v$ form a basis and can be lifted to primitive columns.
The resulting translations act transitively. These transformations
are realized by loops of the family with collisions deleted.
On the upper half-plane the deleted points in the flat torus
frame form a fixed finite set, and its complement is connected.
\end{proof}

\smallskip\noindent\emph{The image in the stratum.}

Let $e_1,e_2$ be periods of an oriented basis on $E$ and let
$Z$ be a lift of the period of $z$. The absolute periods upstairs
generate the lattice $\Z e_1+\Z e_2$. A loop representing a
given homology class downstairs may be made to lift to a closed
loop by adjoining a small circle around one branch point.
The period is unchanged. A path from zero $j$ to zero $i$ has period
\[
              (a_i-a_j)Z+\alpha e_1+\beta e_2,
              \qquad \alpha,\beta\in\mathbb Q .
\]
The three parameters vary freely locally. The locus is therefore
locally given by real linear equations, with absolute dimension
two and relative dimension one. An endpoint is allowed with a
reference in any different velocity group. By a velocity group
we mean the labels with one common coefficient $a_i$.

We verify closedness in the smooth stratum. The
period lattice recovers the elliptic curve and integration
recovers the map up to translation. The difference of two branch
values with unequal coefficients determines $z$ up to
finitely many choices. In a convergent sequence the elliptic
area tends to half the positive limiting area. A shortest lattice
vector gives a regular closed lift of length at most twice its
length with nonzero period. Such lengths are bounded below
locally, by a triangulation and a bounded distortion
identification. Hence one can choose converging lattice bases
on a subsequence. Integer coordinates of the periods on a fixed
homology basis are then bounded and can be held constant.
Integration gives a limiting map of degree two by the area
identity. Distinct simple zeros cannot have the same image
under this map, since each has local degree two. The torsion
and root conditions persist by compactness of the elliptic
fibers and finiteness of the root choices over distinct branch
values. This also shows that the parametrization is generically
finite after projectivization.

These local charts give an immersed locus. Indeed the
discrete data have only finitely many choices over a limiting
surface, and the preceding argument puts every approaching
branch in one of the corresponding period charts. The real
linear action preserves the cover data. Along a deformation the
transported root and the continuous solution of \eqref{roots}
with the same initial value differ by a locally constant
two-torsion point. They therefore agree throughout. At area one
the elliptic lattice has covolume $1/2$. On the level cover the invariant
measure is the product of the lattice measure and normalized
flat area for $z$, or for $\widetilde z$ when $s_{\rm br}$ is odd. Indeed the
Lebesgue measure in $(e_1,e_2,Z)$ has just this disintegration
up to a constant. The parameter $\widetilde z$ changes the
Jacobian by a constant. This measure is finite. It is ergodic
since an invariant function on the suspension over
$\SL_2(\R)/\Gamma(N)$ gives a $\Gamma(N)$-invariant function
on the two-torus. Every nonzero Fourier frequency has infinite
orbit under the two integral shears of step $N$. Thus an
invariant square-integrable function is constant.
This also gives ergodicity of the diagonal flow. Indeed, if
$f\in L^2$ is fixed by $a_t=\operatorname{diag}(e^t,e^{-t})$,
then $\|uf-f\|_2=\|(a_tua_t^{-1})f-f\|_2$.
For an upper or lower unipotent $u$, the right side tends to
zero by strong continuity in one of the two time directions.
These subgroups generate $\SL_2(\R)$, so $f$ is constant.
The measure has full support, and its normalized pushforward
is the affine probability on the locus. Almost every orbit is
dense there. Indeed, the saturations of the nonempty sets of a
countable open basis all have full measure.

For odd $s_{\rm br}$,
Haar measure for $\widetilde z$ gives conditional weight $1/4$
to each point over $z$. For even $s_{\rm br}$, the extensions
of the level-$n$ frame to level $N$ have equal measure.
Their permutations of a chosen root are transitive on its
original orbit. Hence the conditional measure over $(E,z)$
in the original frame is uniform on that orbit in either case.

\subsection{Collisions and smoothing orders}\label{sec:collision}

Let $X(N)$ be the compact modular curve for our frame and
$Z_N\to X(N)$ the regular semistable elliptic surface
parametrizing $(E,z)$, with $N$-gons at the cusps. Use $h$
for the pullback of the elliptic Hodge class and $D_t$ for the
section $z=t$. In rational divisor classes put
\[
                    H_U=h+\sum_{t\in U}D_t
                    \qquad (U\subseteq E[N]).
\]
With $\ell$ the degree of the Hodge class on $X(N)$ and
$\mathfrak C$ the set of cusps, we have
\begin{equation}\label{sect}
 12\ell=N|\mathfrak C|,\qquad
 h^2=0,\qquad hD_t=\ell,\qquad D_tD_{t'}=-\ell\,{\bf1}_{t=t'} .
\end{equation}
Indeed $12h$ is the pullback of the irreducible boundary
on $\M_{1,1}$ and each cusp has width $N$. In the Tate description
with parameter $q=\epsilon^N$ the sections are
$\zeta_N^j\epsilon^k$, $0\le j,k<N$, for a primitive $N$th
root of unity $\zeta_N$. They are disjoint in the smooth group
of the polygon \cite[Section~2]{CC}. Their normal lines are dual
to the line of invariant differentials. Write $F_{c,k}$ for
component $k$ at the cusp $c$ in such a chart. A section $D_t$
meets exactly one of these components transversely, at the index
$k_c(t)$ given by the exponent $k$.

\smallskip\noindent\emph{The graph and its two degrees.}
Let $U^\circ$ be the part of $Z_N$ over the smooth elliptic
fibers with all $N$-torsion sections removed. In the finite
\'etale solution space of \eqref{roots} over $U^\circ$ choose
a connected component $U_R$ dominating the chosen component
at level $n$. Its degree $d_R$ over $U^\circ$ is one for a
linear root and four for odd $s_{\rm br}$. The point $R$ is
a relative Picard class. To obtain the actual cover, use the
$\mu_2$-gerbe over $U_R$ of line bundles $M$ equipped with
$M^{\otimes 2}\simeq\cO_E(\sum_i[P_i])$ in this root class.
The sign on $M$ acts by the deck involution. Removing the
torsion sections outside $\cT$ merely gives a common domain
where the two auxiliary markings are distinct. Its closure
restores these sections.

Compactify $U_R$ by normalizing $Z_N$ in its function field.
Over this compactification take the normalization $\mathcal G_N$
of the closure of the graph of the cover data and the auxiliary
curve $(E,0,Nz)$. More precisely, take the image of the gerbe
in the product of the compactified parameter space, the proper
stack of admissible $\Z/2$-covers with labelled branch values
and $\M_{1,2}$, then close and normalize. We use balanced
twisted covers as in
\cite[Corollary~3.0.5 and Theorem~4.3.2]{ACV}.
The original pointed target and the source with its zeros
are part of the admissible cover. The projective source
form is induced by pullback of the elliptic differential,
as verified below. This gives proper generically finite maps
\[
             Z_N\xleftarrow{\ p\ }\mathcal G_N
                   \xrightarrow{\ q\ } S .
\]
Generically the pointed targets have trivial automorphisms,
since two of the original marks have nontorsion difference
and $Nz$ is nontorsion. The graph retains one deck group
of order two, so $\deg p=d_R/2$ in stack degrees.

For a cycle class $\alpha$ on the graph write
\[
 \operatorname{Tr}_p(\alpha)=\frac{p_*\alpha}{\deg p},\qquad
 \frac{1}{\deg p}\int_{\mathcal G_N}p^*A\,\alpha
       =\int_{Z_N}A\,\operatorname{Tr}_p(\alpha)
\]
in complementary degrees. Unless indicated otherwise we
normalize graph integrals this way. A finite cover or a
proper modification used to work with families carries the
corresponding degree factor. For a union of components we
sum before dividing by the total degree. This takes the
uniform mean over the selected roots. For insertions pulled
back from $S$, the projection formula instead gives
\[
 \frac{1}{\deg p}\int_{\mathcal G_N}q^*(A\gamma)
      =\frac{\deg q}{\deg p}\int_S A\gamma .
\]
This common factor cancels in \eqref{source}, since here $a=2$.
For a mixed insertion from $Z_N$ we take the ratios on the
graph itself. The trace need not preserve products, so in
general we must multiply before taking a trace.

At $t\in\cT$ let $\mathcal P_t$ consist of the groups of
labels with equal value at $t$, omitting singletons. Two
groups at the same $t$ can lie at different points of $E$.
For a group of size $d$ define
\[
  \alpha(d)=
  \begin{cases}2&d\text{ even},\\ 1/2&d\text{ odd},\end{cases}
  \qquad \gamma(d)=3d/2-2 .
\]
Sum the two weights over $\mathcal P_t$ to get
$\alpha_t,\gamma_t$. Each $D_t$ occurs at most once in $H_U$.
For example, two separate pairs colliding at one parameter
give $(\alpha_t,\gamma_t)=(4,2)$, whereas a single group of
four gives $(2,4)$.

\smallskip\noindent\emph{The pointed target.}

Denote by $\delta_E$ the total nodal class of the elliptic
curve with its $b$ markings, and by $\psi_i^E$ its cotangent
classes. We use the same symbols for classes and their
pullbacks.

\par\Needspace{9\baselineskip}
\begin{lemma}\label{target}
On the graph one has
\begin{equation}\label{targetid}
 \psi_i^E=H_{\cT_i},\qquad
 \delta_E=12h+\sum_{t\in\cT}|\mathcal P_t|D_t .
\end{equation}
The cotangent class at either marking of $(E,0,Nz)$ pulls
back to $\Theta_N=H_{E[N]}$ in the notation of \eqref{theta}.
\end{lemma}
\begin{proof}
On $\M_{1,b}$ the cotangent line class is the Hodge class
plus the sum of the rational tail divisors carrying the given
mark. This follows by forgetting the other marks one at a
time. The irreducible boundary pulls back from $\M_{1,1}$
with coefficient one along each nonseparating node. We must
identify the tail divisors with multiplicity, including over
points where the graph modifies $Z_N$.

Test on a disk through a general point of any divisor, with
generic point in the open family. After finite base change
let $e=\operatorname{ord}_\eta(\epsilon)$ at a cusp and
$m_t=\operatorname{ord}_\eta(z-t)$ at contact with $D_t$,
where $\eta$ is the disk parameter and the latter order
uses a local coordinate at the identity. At a cusp we may
take $\epsilon=\eta^e$ and use the regular
$Ne$-gon. Each section meets its smooth group, since locally
at a node the equation is $xy=\eta$. The $N$-torsion sections
remain distinct, on components with indices divisible by $e$.
For $d=|a_i-a_j|>0$, the kernel of multiplication by $d$ on
the special smooth group has size $d^2$. There are $d$ choices
of component and $d$ choices on each, since $d\mid N$
(the differences of the solutions contain $E[d]$). Thus
the $d^2$ solutions of the collision equation already listed
in Section~\ref{sec:family} exhaust the special solutions.
Equal slopes never collide. In particular a section specializing
to an inserted component over a node of $Z_N$ cannot cause a
collision. The argument on a smooth fiber is the same.

Suppose $z$ meets $t$ on this disk.
In the smooth group all differences within a colliding group
have order $m_t$. Indeed in an additive local coordinate the
displacements from the common section are $a_i(z-t)$ with
distinct coefficients. After $m_t$ successive blowups the
marks lie at distinct points on the last component. Contracting
the intervening unmarked bridges adds their smoothing orders,
leaving one attaching node of thickness $m_t$. Distinct
groups at the same parameter separate independently. The only
other contractions on a polygon remove unmarked two-valent
components of the cycle and create no separating edges.
If all marks move to a tail, its attachment still marks the
cycle. These computations give precisely the pullbacks of the
Cartier divisors in \eqref{targetid}. Applying the argument to
$0,Nz$ uses all $N^2$ solutions of $Nz=0$, each with unit
multiplicity in the parameter. This proves the last assertion.
\end{proof}

\smallskip\noindent\emph{The source curve.}

Write $\pi:Y\to E$ also for the admissible map in a family. A component upstairs
has positive logarithmic canonical degree, since this degree
is the covering degree times that on the pointed component
below. Here the special points are the marks and the node
branches. Thus the source with its zeros is already stable.
The Hodge class of the pointed target is $p^*h$.
Indeed stabilization to one marking preserves dualizing
forms, and the resulting $j$-map agrees with that from $X(N)$
by density. The Hodge class on $\M_{1,1}$ is the pullback
of the cusp class on the coarse $j$-line divided by twelve.
At nodes logarithmic pullback multiplies the residues on both
branches by the same local degree. It gives a dualizing form
on the source, nonzero over a component where the target form
is nonzero. Thus the line extends fiberwise without a zero
and gives the asserted map $q$ to the incidence closure, with
$q^*(-\xi)=p^*h$. By ramification and Lemma~\ref{target},
\[
      2q^*\psi_i^Y=\psi_i^E=p^*H_{\cT_i},\qquad
      \Theta_N=p^*H_{E[N]} .
\]
We henceforth write $\psi_i$ for the source class and omit
pullbacks when the map is clear. An endpoint records just the
parameters at which its own branch value collides.

For velocities zero and one, composition with $[N]$ gives the
two distinct branch values $0,Nz$ on $U^\circ$. Several
ramification points may lie over the same value. The target
insertion in \cite[Theorem~4.3 and the following paragraph]{CMZ}
then uses the auxiliary pointed curve. Passing to a source
with just its zeros marked can contract components carrying
extra unramified lifts, which can change cotangent classes.
Lemma~\ref{double} concerns forgetting ramification markings
on a double cover. With general velocities the branch values
of the composite are $a_iNz$, and $Nz$ need not occur.

\par\Needspace{10\baselineskip}
\begin{proposition}\label{defect}
For every nonempty $U\subseteq E[N]$,
\begin{equation}\label{obstruction}
  12L[H_U]-K[H_U]-3b/2
       =\frac{1}{|U|}\sum_{t\in\cT\setminus U}\gamma_t .
\end{equation}
In particular, simultaneous equality in the two formulas at
a zero requires that it participate in a collision at every
parameter in $\cT$.
\end{proposition}
\begin{proof}
Apply the second identity of \eqref{doublelaw} with $Z=E$,
and substitute \eqref{targetid}. A tail with $d$ marks
contributes $-2$ from the nodal term and $3d/2$ from the
sections. Therefore
\begin{equation}\label{RH}
 12\lambda_Y-\delta_Y
  =2(12h-\delta_E)+\tfrac32\sum_i\psi_i^E
  =\tfrac{3b}{2}h+\sum_{t\in\cT}\gamma_tD_t .
\end{equation}
Thus $\mathcal D_\mu=\sum_t\gamma_t D_t$ in \eqref{diagnostic}.
This computes the full pullback of \eqref{ambientD} without
separating its levels on the covering surface.
Now $H_Uh=|U|\ell$ and $H_UD_t$ is zero for $t\in U$
and $\ell$ otherwise, by \eqref{sect}. This gives
\eqref{obstruction}. On the dynamical side the formula of
Eskin, Kontsevich and Zorich \cite[Theorem~1]{EKZ} for $b$
simple zeros reads
\begin{equation}\label{EKZ}
                         12L-K=3b/2 .
\end{equation}
The regularity condition holds directly. Two nonparallel
cylinder vectors lie in a lattice of covolume $1/2$, so their
absolute determinant is at least $1/2$. As $\gamma(d)>0$
for every $d\ge2$, \eqref{obstruction} with $U=\cT_i$ gives
the necessary condition at a zero. It leaves the value of
the area ratio undetermined.
\end{proof}

\subsection{Cylinder monodromy at the cusps}\label{sec:cusp}

Choose an oriented primitive direction on $E$ and complete it
to a positive basis. In the coordinates $\C/(\Z+\tau\Z)$
of that basis the direction is horizontal. Use height modulo
one, so a point $x+y\tau$ has height $y$. The heights of the
$t_i$ are denoted by $\beta_i$. For $z$ of height $y$ the
branch heights have lifts $s_i=a_i y+\beta_i$.

At a height $v$ avoiding these values modulo one, the
horizontal circle either has two lifts of the same length or
one lift of twice the length. Give it weight $1$ in the first
case and $1/4$ in the second. For a linear root when
$s_{\rm br}$ is even, let $f_c(y)$ be the integral of this
weight over $0\le v<1$. Here $c$ denotes the cusp of the
framed primitive direction, with a choice of sign. For odd
$s_{\rm br}$ define $f_c$ by the normalized trace over the four
roots above $z$. In this case $f_c=5/8$. Indeed twisting by
$E[2]$ gives all four unramified characters, exactly two of
which are nontrivial on a primitive circle. We also use this
mean for the full inverse image of a single four-root orbit
when $s_{\rm br}$ is even.

The next formula computes the sheet change for one root.
The periodicity assertion concerns $f_c$ with the preceding
choice of root or trace.

\par\Needspace{9\baselineskip}
\begin{lemma}\label{circle}
Let $s_R$ be a lift of the height of $R$ and put
$B=\sum_i s_i-2s_R\in\Z$. The sheet change around the circle
is given modulo two by
\begin{equation}\label{winding}
                  B+\sum_i\lfloor v-s_i\rfloor .
\end{equation}
The function $f_c$ is continuous and periodic. It is affine
on each interval $[k/N,(k+1)/N]$.
\end{lemma}
\begin{proof}
Take an elliptic function $F$ with divisor
$\sum_i[P_i]-2[R]-(b-2)[0]$, which exists by \eqref{roots}.
Its square root gives the specified cover. Take a fundamental
parallelogram with bottom edge at height $v$ whose edges miss
the divisor. If $H,V$ are the winding numbers of $F$ along
the bottom and left edges in the positive coordinate
directions, integration of $w\,\dd\log F/(2\pi i)$ around
the boundary gives $V-\tau H$. By residues this is the sum
of the divisor in the parallelogram with multiplicities.
The coefficient of $\tau$ in the real basis $1,\tau$ is
\[
 B+\sum_i\lceil v-s_i\rceil-2\lceil v-s_R\rceil
                                  -(b-2)\lceil v\rceil .
\]
Reduction modulo two gives \eqref{winding} since $b$ is even.
Heights meeting auxiliary even poles can be handled by a
small displacement. The same calculation defines the weight
away from branch heights even when some branch values coincide.

For even $s_{\rm br}$ and a fixed linear root choose
$s_R=(s_{\rm br}/2)y+\beta_\rho$,
where $\beta_\rho$ is a lift of the height of $\rho$.
Then $B$ is constant. The parity is periodic in $y$ and $v$,
and is unchanged by changing consistent lifts. At any fixed
$y$ only finitely many heights $v$ can be discontinuities.
Dominated convergence gives continuity of the integral.
Between crossings the lengths of the intervals between
successive heights are affine, with constant weights on their
interiors. A moving cut on the circle avoids changes of order
at height zero. Equal slopes can give permanently coincident
heights, which are kept together. All other crossings occur
at multiples of $1/N$, since their heights solve the height
equations of the collisions and every such height lifts to
a solution on $E$. For odd $s_{\rm br}$ the assertion follows
from the constant value of the trace.
\end{proof}

For example, take branch values $0,z$ and locally choose
$R=z/2$. For $0<y<1$ and $s_R=y/2$, \eqref{winding} gives a
sheet change precisely on $0<v<y$. The integral for this
local root is $1-3y/4$, with limits $1$ and $1/4$ at the two
ends. Following $z$ around the period changes the root.

Changing the complementary basis vector by a horizontal
multiple preserves the heights, and reversing direction
reverses both height coordinates. Full level frames with
fixed pairing form a torsor for $\SL_2(\Z/N\Z)$. The cusps
are parametrized by primitive vectors modulo $N$ up to sign,
since completions of a primitive column differ by a shear.
Thus a uniform frame gives each cusp the same weight. In
particular $k_c(t)/N$ is the height of $t$ with the sign
chosen in the Tate chart.

\smallskip\noindent\emph{The area mean.}

Every cylinder projects in a primitive lattice direction.
For almost every height in that direction the lift through a
given point has circumference determined by its sheet change.
Cutting at all branch heights gives annuli. Each lift is
maximal since a boundary trajectory meets a branch point
with a unique, ramified preimage. The first return to a
regular point requires one or two primitive periods according
to the sheet change. The weighted count up to length $T$ in a direction with
primitive length $l$ therefore uses the two cutoffs $l\le T$
and $2l\le T$. The proportions of area are just the proportions
of heights, since the covering has constant degree off the
branch locus.

For lattices of covolume $1/2$, Siegel's mean value formula
\cite{Siegel} and primitive-vector inversion give mean density
$1/\zeta(2)$ for unoriented primitive vectors. Conditional on
the lattice and the primitive vector the frame is uniform, and
$y$ is uniform on the circle. The second cutoff multiplies the
area of the counting disk by $1/4$. Thus
\begin{equation}\label{flat}
 K=24\,\av_{c\in\mathfrak C}\int_0^1 f_c(y)\,\dd y .
\end{equation}
Here and below $\av$ denotes the arithmetic mean. The factor
$24$ is $4\pi^2/\zeta(2)$.

\smallskip\noindent\emph{The endpoint discrepancy.}
We can now compute the failure of the Hodge ratio using only
the trace of the ramification divisor. This also gives the
area ratio for the stable nodal class.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\draw[thin,gray] (3.45,.45)--(3.45,2.95);
\foreach \x/\y/\name in {0/2.4/{0},0/.85/{u},2.25/2.4/{z},2.25/.85/{z+v}}{
\fill[ink] (\x,\y) circle (2.1pt);
}
\draw[ink,dashed] (0,.85)--(2.25,.85) (0,.85)--(2.25,2.4);
\draw[link,line width=1.3pt] (0,2.4)--(2.25,2.4) (0,2.4)--(2.25,.85);
\fill[link] (0,2.4) circle (2.9pt);
\node[left] at (-.06,2.4) {$0$};
\node[left] at (-.06,.85) {$u$};
\node[right] at (2.31,2.4) {$z$};
\node[right] at (2.31,.85) {$z+v$};
\node[above,text=link] at (1.125,2.4) {$0$};
\node[below] at (1.125,.85) {$u-v$};
\node[fill=white,inner sep=1pt,text=link] at (.51,2.05) {$-v$};
\node[fill=white,inner sep=1pt] at (.52,1.21) {$u$};
\draw[ink,thick] (5.15,1.62) to[bend left=39] (8,1.62)
       (5.15,1.62) to[bend right=39] (8,1.62);
\draw[ink] (4.45,2.12)--(5.15,1.62)--(4.45,1.12)
   (8.7,2.12)--(8,1.62)--(8.7,1.12);
\foreach \x/\g in {5.15/2,8/0}{
\node[draw=ink,circle,inner sep=3pt,fill=white] at (\x,1.62) {$\g$};
}
\node[above] at (6.58,2.19) {order $1$};
\node[below] at (6.58,1.05) {order $1$};
\node[left] at (4.45,2.12) {$0$};
\node[left] at (4.45,1.12) {$z$};
\node[right] at (8.7,2.12) {$u$};
\node[right] at (8.7,1.12) {$z+v$};
\end{tikzpicture}
\caption{The solid edges on the left show the collisions of
the first mark at $z=0,-v$. The dashed edges show the two
it misses at $z=u,u-v$. On the right is the stable source at $z=u-v$.
Vertex labels are genera. Both nodes contribute to the
boundary, although there is just one collision parameter.}\label{fig:blocks}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{counter}]
Put $k=g-1\ge2$. Choose an even $n>k+1$ and a level-$n$
basis $u,v$. Take the branch values
\[
       ju\quad(j\in\mathcal A),\qquad z+j'v\quad(j'\in\mathcal B).
\]
Start with $\mathcal A=\mathcal B=\{0,\ldots,k-1\}$ and, if the
sum in $\mathcal A$ is even, replace $k-1$ there by $k$.
Thus the four roots lie in one orbit by Lemma~\ref{transitive}.
The resulting connected locus has $(a,r)=(2,1)$.
The velocity vector, zero in the first group and one in the
second, generates the saturated integral line modulo constants.
Differences within a group vanish on that line. Every difference
between groups takes the value $\pm1$ on the generator, so each
zero can be used with any reference zero in the other group.

Twisting a root by the four points of $E[2]$ changes its
monodromy by the four characters of $H_1(E,\Z/2)$.
A primitive circle has nonzero mod-two class, so exactly
two roots give each sheet monodromy.
The mean weight is $(1+1/4)/2=5/8$. Equations \eqref{flat}
and \eqref{EKZ} give $K=15$ and $L=(5+k)/4$.

Write $C$ for the sum of the $k^2$ distinct collision sections
$z=ju-j'v$, and $C_i$ for the sum of the $k$ involving mark $i$.
We compute normalized traces on $Z_N$, using all components over
the original orbit with their degrees. At a simple collision
the tail carries two branch points, so its attaching node is
unramified. At the generic point of a cusp component the marked
values lie in the smooth locus of the polygon and are distinct.
Each of the $N$ gaps contributes one primitive vanishing circle.
Half of the roots ramify there, with half the thickness downstairs.
Under base change of order $e$ these thicknesses are multiplied
by $e$, which cancels in the normalized trace. For odd total
slope we take a disk on which the roots split. A branch of
index $d$ occurs $d$ times in this trace, so the four roots
still have equal weight. Contracting a chain
of unmarked bridges adds thicknesses, and its circles have the
same monodromy. Curves over points of $Z_N$ push forward to zero.
Writing $F_c=\sum_j F_{c,j}$ for the whole fiber, we obtain
\[
 \operatorname{Tr}_p\nu_\pi=\frac N4\sum_c F_c=3h
\]
by the cusp relation $N\sum_c F_c=12h$.
Since $\sum_i\psi_i^E=2kh+2C$, Lemma~\ref{double} gives
\[
 \operatorname{Tr}_p\lambda_Y
   =2h+\tfrac18(2kh+2C)-\tfrac34 h
   =\tfrac{5+k}{4}h+\tfrac14 C .
\]
Now $2\psi_i$ comes from $h+C_i$. Thus we can take the trace
of the Hodge class alone. By \eqref{sect}, $h^2=0$, $hD_t=\ell$, $D_t^2=-\ell$
and different sections are disjoint. Thus
$(h+C_i)h=k\ell>0$ and $(h+C_i)C=(k^2-k)\ell$.
After division by $\ell$, the second product counts the missed collisions
(Figure~\ref{fig:blocks}). It follows that
\[
 L[\psi_i]-L=\frac{k(k-1)\ell}{4k\ell}=\frac{g-2}{4}.
\]
In genus three the right side of \cite[(39)]{CMS} is $2$ at
every endpoint, while $L=7/4$. The calculation involves no
choice of boundary class.

For the total nodal class, \eqref{targetid} and \eqref{doublelaw}
give $\operatorname{Tr}_p\delta_Y=2(12h+C)-9h=15h+2C$.
The same two products yield $K[\psi_i]-K=2(g-2)$.
Linearity gives both ratios also for any linear combination
of the endpoint classes with nonzero denominator.
\end{proof}

\smallskip\noindent\emph{The nodal class.}

Set
\[
             V_N=2N\sum_{c\in\mathfrak C}\sum_{k=0}^{N-1}
                             f_c(k/N)F_{c,k}.
\]
This divisor is supported over the cusps. Its coefficients
come from all the gaps in a polygon, including gaps adjacent
to components which disappear under stabilization.

\begin{proposition}\label{nodes}
With the above choice of a linear root or normalized trace,
one has on $Z_N$
\begin{equation}\label{nodeclass}
       \operatorname{Tr}_p(q^*\delta_Y)
                     = V_N+\sum_{t\in\cT}\alpha_tD_t .
\end{equation}
For even $s_{\rm br}$ and a fixed linear root one has the
stronger equality on $\mathcal G_N$
\[
      q^*\delta_Y=p^*\left(V_N+\sum_{t\in\cT}\alpha_tD_t\right).
\]
For odd $s_{\rm br}$ only the trace identity is asserted.
\end{proposition}
\begin{proof}
Over a collision the node attaching a tail with $d$ marks
has monodromy $d\bmod 2$. At an unramified node there are two
lifts of the same thickness. At a ramified node there is one
lift of half the thickness, by the local squaring map on the
two branches. These are the two weights $\alpha(d)$. The
orders may be computed after base change to make them integral,
then divided by the ramification degree. The tail calculation
in Lemma~\ref{target} applies on every test disk.

First take a fixed linear root. On the $Ne$-gon of that proof,
suppose $z$ has component index $j$. The branch marks lie on
components with indices $a_i j+Ne\beta_i$ modulo $Ne$. The
$Ne$ gaps between successive components give the primitive
horizontal vanishing circles. More explicitly, in the annulus
of the Tate parameter each such circle can be taken at height
$(l+1/2)/(Ne)$ for $0\le l<Ne$. As the disk parameter tends
to zero the heights of the sections tend to their component
indices divided by $Ne$. Formula \eqref{winding} therefore
gives the sheet change in each gap using $y=j/(Ne)$.
A chain of unmarked two-valent components has constant sheet
change along it. Upon contraction the node thicknesses add.
The contribution of the cycle to the nodal order upstairs
is consequently
\[
                             2Ne\,f_c(j/(Ne)).
\]
Indeed the contribution of each unit gap is twice the weight
of its circle, and all branch heights in the limit are at
endpoints of gaps.

If $j=ek+r$ with $0\le r<e$, the orders of the two component
divisors at the corresponding node of $Z_N$ are $e-r,r$.
This follows from the local parameters $X/\epsilon^k$ and
$\epsilon^{k+1}/X$ with product $\epsilon$, where $X$ is
the multiplicative coordinate of $z$. For $r=0$ there is
just the smooth component with order $e$. By the affine
interpolation in Lemma~\ref{circle},
\[
  2Ne\,f_c(j/(Ne))
    =2N\big((e-r) f_c(k/N)+r f_c((k+1)/N)\big).
\]
This is the pullback order of $V_N$, including along every
exceptional divisor. Together with the tail calculation it
proves the stronger assertion.

For odd $s_{\rm br}$ take the trace over the four roots. On a general
transversal disk at a component of the polygon, make a common
base change splitting the roots and the admissible covers.
At each gap, twisting by the four points of $E[2]$ changes
the monodromy by evaluation of the four characters on the
primitive vanishing circle. The two parities occur twice
each. The mean contribution is twice $5/8$ per gap. Dividing by
the degree after this base change computes the normalized
pushforward, since a branch of ramification index $d$ occurs
$d$ times in the split trace. Over the smooth elliptic locus
only the collisions contribute. Divisors mapping to points
do not enter the pushforward. For an orbit of several linear
roots the pushforward formula follows by averaging the
individual identities with the covering degrees.
\end{proof}

We can now separate the effect of the collisions from that of
the cusp values. For $t\in E[N]$ set
\[
                  q_t=24\,\av_{c\in\mathfrak C}f_c(k_c(t)/N).
\]
Thus $q_t$ is the cusp mean sampled by $D_t$. Use the same
linear root or the same normalized trace in $q_t$ and in the
pairings. For each insertion $A$ with nonzero denominator put
$\Delta K=K[A]-K$ and $\Delta L=L[A]-L$.

\begin{proposition}\label{test}
Let $A=v_h h+\sum_{t\in E[N]}v_tD_t$ and put $s_A=\sum_t v_t\ne0$.
Then
\begin{equation}\label{spliterror}
\begin{aligned}
 s_A(12\Delta L-\Delta K)
    &=\sum_{t\in\cT}(v_h-v_t)\gamma_t ,\\
 s_A\Delta K
    &=\sum_{t\in\cT}(v_h-v_t)\alpha_t+\sum_t v_t(q_t-K).
\end{aligned}
\end{equation}
\nopagebreak[4]%
For $A=H_U$ with $\varnothing\ne U\subseteq E[N]$ both
ratios are correct if and only if
\[
           \cT\subseteq U,\qquad \av_{t\in U}q_t=K .
\]
\end{proposition}

\begin{proof}
By \eqref{sect},
$Ah=s_A\ell$ and $AD_t=(v_h-v_t)\ell$. Moreover $hV_N=0$
and $D_tV_N=\ell q_t$ since $12\ell=N|\mathfrak C|$.
Pair \eqref{RH} with $A$ and apply \eqref{diagnostic} to
obtain the first identity. Pairing \eqref{nodeclass} with
$A$ gives the second. In particular, for $H_U$ we find
\[
 \begin{aligned}
  12\Delta L-\Delta K
    &=\frac1{|U|}\sum_{t\in\cT\setminus U}\gamma_t,\\
  \Delta K
    &=\frac1{|U|}\sum_{t\in\cT\setminus U}\alpha_t
      +\frac1{|U|}\sum_{t\in U}q_t-K .
 \end{aligned}
\]
Here every omitted parameter contributes strictly positively
to the first sum. Thus all collisions must be included, and
the second line then reduces to the condition on the mean.
For general coefficients the differences $v_h-v_t$ can have
either sign.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{correction}]
On the common correspondence Lemma~\ref{target} gives
$\Theta_N=H_{E[N]}$, with denominator $N^2\ell>0$ by
\eqref{sect}. Our choice of $N$ gives $\cT\subseteq E[N]$.
At each cusp each height $k/N$ occurs $N$ times. Thus
\[
 \frac1{N^2}\sum_{t\in E[N]}q_t
  =24\,\av_c\frac1N\sum_{k=0}^{N-1}f_c(k/N)
  =24\,\av_c\int_0^1 f_c(y)\,\dd y=K .
\]
The trapezoidal rule is exact on each interval of the grid
by Lemma~\ref{circle}, and periodicity identifies the two
endpoints. The last equality is \eqref{flat}. Both conclusions
now follow from Proposition~\ref{test}.
\end{proof}

An individual torsion section introduced by raising the level
can distinguish the roots within an orbit. For example,
take a level-eight basis $U,V$ and branch values
$0,2U,z,z+2V$. Over the level-four frame $2U,2V$ the roots
form one orbit by Lemma~\ref{transitive}. At level eight take
$R=z+rU+s'V$, where $r,s'\in\{1,5\}$. For the section $t=U+V$
the two roots with $r=1$ give $q_t=57/4$, and the other two
give $63/4$. One can check these numbers directly. For a
primitive row $(i,j)$ modulo eight set $k=i+j$ and
$M=(0,2i,k,k+2j)$. By \eqref{winding} the number of intervals
of length $1/8$ with a sheet change is the number of
$l=0,\ldots,7$ for which
\[
 \frac{(1-r)i+(1-s')j}{4}+
                   \sum_{m\in M}\left\lfloor\frac{l-m}{8}\right\rfloor
 \quad\text{is odd}.
\]
Count entries of $M$ with repetitions. For $r=1$ the counts
$2,4,6$ occur respectively $8,24,16$ times among the $48$
primitive rows, for either $s'$. For $r=5$ the frequencies
are reversed. Each interval with a sheet change subtracts
$18/8$ from $24$. Thus the four-root mean $15$ does not
give the sample at any one of the four roots.

\subsection{Examples in genus three and higher}\label{sec:blocks}

Assume first that the four roots are in one orbit over the
original level. After raising the level we compute on all
components above that orbit, with their covering degrees.
Write $n_i=|\cT_i|$, which is positive because some coefficient
differs from $a_i$.

\begin{corollary}\label{averaged}
In this case $K=15$ and $L=5/4+b/8$. The two errors at a
zero are
\begin{align*}
 K[\psi_i]-K&=\frac{1}{n_i}
                     \sum_{t\in\cT\setminus\cT_i}\alpha_t ,\\
 L[\psi_i]-L&=\frac{1}{4n_i}
   \sum_{t\in\cT\setminus\cT_i}
       \sum_{C\in\mathcal P_t}\left\lfloor |C|/2\right\rfloor .
\end{align*}
Each equality predicted at $i$ holds exactly when
$\cT_i=\cT$. Both ratios are correct for $H_{\cT}$.
\end{corollary}
\begin{proof}
Since all four roots belong to one orbit at the original
level, the trace gives two weights $1$ and two weights $1/4$
on every primitive circle. Thus $f_c=5/8$ and $q_t=K=15$
by \eqref{flat}. Now use \eqref{EKZ}, \eqref{spliterror} with
$H_{\cT_i}=2\psi_i$, and
$\alpha(d)+\gamma(d)=3\lfloor d/2\rfloor$.
\end{proof}

When every collision parameter gives just one coincident pair,
\[
         H_{\cT}=\sum_i\psi_i+(b/2-1)\xi .
\]
Indeed each parameter occurs twice among the sets $\cT_i$.
In this case $n_i=\sum_j(a_i-a_j)^2$ and
$|\cT|=\sum_{i<j}(a_i-a_j)^2$, since multiplication by an
integer $d\ne0$ has degree $d^2$. With simultaneous collisions
the coefficient of a section in $\sum_i\psi_i$ can exceed one.

The genus restriction in Theorem~\ref{counter} is natural for
these covers. With just two branch values, translate the first
to zero and denote their difference by $z'$. The new root
coordinate $R'$ satisfies $2R'=z'$. On any component the map
to $R'$ is a translate of a nonzero isogeny on each elliptic
fiber, by \eqref{roots} and the inequality of the slopes.
Thus the labelled image is the full family with branch values
$0,z'$ and all four roots. For that presentation
Lemma~\ref{transitive} applies and each endpoint sees the
unique collision. Both predictions hold in this genus-two
case.

For two groups of sizes $b_0,b_1$ with slopes zero and one,
suppose the roots form one orbit and all $b_0b_1$ pair collisions
are distinct. An endpoint in group $i\in\{0,1\}$ is involved
in $b-b_i$ collisions and misses $(b_i-1)(b-b_i)$ of them.
Corollary~\ref{averaged} gives
\begin{equation}\label{blocks}
 K[\psi]=15+2(b_i-1),\qquad
 L[\psi]=5/4+b/8+(b_i-1)/4 .
\end{equation}
Taking $b_0=b_1=g-1$ in \eqref{blocks} recovers
Theorem~\ref{counter}.

\smallskip\noindent\emph{The restricted orientation covers.}
Return to the six-pointed sphere of Section~\ref{sec:bridges}.
Take the elliptic double cover with branch values $\pm z,\pm w$,
where $w=mz+u$, $m\ge1$ is an integer and $u$ has order three.
The root is $\cO_E(2[0])$, so we use a single linear root in
\eqref{roots}. Let $X=x(z)$ and $W=x(w)$ be the two images
under the quotient by negation.
\begin{proposition}\label{oratio}
This family has $K=18$ and $L=2$. At a zero $P$ write
\[
 e_P=\begin{cases}
 m^2/(m^2+3)&\text{over }X,\\
 1/(1+3m^2)&\text{over }W .
 \end{cases}
\]
Then $K[\psi_P]=18+10e_P$ and $L[\psi_P]=2+e_P$.
Both ratios are correct with the insertion
\begin{equation}\label{orientfix}
                  \tfrac12\sum_P\psi_P+\lambda_Y+2\xi .
\end{equation}
\end{proposition}

\begin{proof}
Keep the sphere quotient of Section~\ref{sec:bridges} on
the level cover of this family. For $w=mz+u$ use the
probability of Section~\ref{sec:family}, namely normalized
lattice measure and flat probability for $z$. Push it to
the Abelian locus and to the corresponding locus in
$\QQ_2(2,2)$, rescaling each to area one. The two probabilities
are invariant and we have the Hodge splitting on the common
cover, without choosing a quotient on the image. A cylinder waist curve downstairs lifts after
at most two turns to a closed curve on $Y$. Its period lies
in the elliptic lattice. Thus, up to the fixed area rescaling,
the determinant bound in Proposition~\ref{defect} applies to
the lifted curves and gives regularity downstairs.
The anti-invariant real cohomology still has dimension two
and equals the tautological plane, so $L^-=1$. There are no
odd orders downstairs, giving $L^+=1$ by
\cite[Theorem~2(b)]{EKZ}. Thus $L=2$, and $12L-K=6$ gives
$K=18$.

Take a common proper graph as in Section~\ref{sec:collision},
including the sphere correspondence of Section~\ref{sec:bridges}.
Choose the level divisible by six and sufficiently large to
split all collision parameters.

Write $D_X,D_W,D_G$ for the sums of the distinct sections
with $2z=0$, $2w=0$, and $w=\pm z$, respectively. These three
sets are disjoint, since simultaneous two-torsion would force
$2u=0$. On the graph we claim
\begin{equation}\label{spherecontacts}
      T=0,\qquad B_X=2D_X,\qquad B_W=2D_W,\qquad G=D_G .
\end{equation}
Indeed specialize on a disk as in Lemma~\ref{target}. Even
at a cusp $u$ retains order three. The polygon has even length
and negation reverses the component indices. No edge is fixed,
since $2i=-1$ is impossible modulo that length. The quotient
is a chain with two branch marks at each end. The images
of sections meet its smooth locus. Contracting unmarked
two-valent components can create no new marked tail.
Consequently a tail carrying precisely the two marks
$X,p_i$ after forgetting $W$
requires specialization of $z$ to two-torsion, and likewise
for $W$. This excludes $T$ and simultaneous tails of the two
kinds. At the branch mark the quotient coordinate is a unit
times the square of a local parameter. This accounts for
each factor two. Away from the branch marks $x$ is unramified,
and the two equations $(m\pm1)z=-u$ have simple solutions
when the coefficient is nonzero. A zero coefficient gives
no solution. All such specializations are accounted for by
the level sections as in Lemma~\ref{target}. This proves
\eqref{spherecontacts}, including on exceptional divisors.

There are $4,4m^2,2(m^2+1)$ sections in $D_X,D_W,D_G$.
Each parameter in $D_G$ gives two pairs of colliding marks
on $E$ but only one section. Equation~\eqref{sixpsi} gives
$2\psi_P=h+D_X+D_G$ over $X$, and $h+D_W+D_G$ over $W$.
It follows from \eqref{sect} and \eqref{spherecontacts} that
\[
 \begin{array}{c|ccc}
           &h&B&G\\ \hline
 2\psi_P\text{ over }X &(6+2m^2)\ell&8m^2\ell&0\\
 2\psi_P\text{ over }W &(2+6m^2)\ell&8\ell&0
 \end{array}
\]
Thus \eqref{twoerrors} gives the asserted errors. Finally
$\lambda_Y+2\xi=B/4=(D_X+D_W)/2$, so \eqref{orientfix}
pulls back to $h+D_X+D_W+D_G=H_{\cT}$. It pairs to zero
with $B$ and $G$ and positively with $h$. Applying
\eqref{classes} once more gives the two correct ratios.
\end{proof}

For $m=1$ the four predictions are all $(41/2,9/4)$. For
$m=2$ the two pairs are $(166/7,18/7)$ and $(244/13,27/13)$.
In the latter case the four velocities $1,-1,2,-2$ are
distinct, and the path from $z$ to $w$ even gives an integral
coordinate of coefficient one. Neither changing the reference
nor restricting to primitive coordinates repairs the formulas.

In general the velocities at the four zeros are proportional
to $(1,-1,m,-m)$ modulo constants. The primitive generator
is obtained by subtracting the first entry and dividing by
$\gcd(2,m-1)$. When $m=4$ no single difference is primitive.
When $m=1$ every nonzero difference is primitive. Thus the
failure at $m=1$ persists even with that requirement.

There is a direct check of the area constant which uses only
the cylinder mean \eqref{flat}. Write
$\|s\|$ for distance to the nearest integer and
$B_2(s)=\{s\}^2-\{s\}+1/6$.
Let $y,\alpha$ be the heights of $z,u$ in a primitive direction,
and put $v=my+\alpha$. In the quotient sphere the height folds
to the interval $[0,1/2]$. Except at the two end heights, a
horizontal circle maps homeomorphically to a circle there.
It separates $X,W$ precisely when its folded height lies
between $\|y\|$ and $\|v\|$. This is exactly when the lifted
circumference doubles. The fraction of such circles is
\[
 2\big|\|y\|-\|v\|\big|
   =\tfrac13+B_2(2y)+B_2(2v)-2B_2(y-v)-2B_2(y+v),
\]
by expansion on the folded interval. When $m>1$ all four
periodic terms have zero integral in $y$. When $m=1$ the
constant term $B_2(-\alpha)$ among them has mean zero over
the cusps. Indeed the heights $0,1/3,2/3$ occur with weights
$2,3,3$ among the eight nonzero vectors modulo three, and
$B_2$ is even. The mean fraction
is $1/3$. Equations \eqref{flat} and \eqref{EKZ} give
$K=24(1-3/12)=18$ and $L=2$.

\subsection{Boundary conventions}\label{sec:alt}

We keep the Hodge ratio fixed and vary the boundary divisor
in the numerator of the area ratio. Chen and Mullane
\cite[(22) and Problem~3.12]{CM} discuss the endpoint formula
on the multi-scale compactification and the more general
problem of identifying a transverse class. The following
comparisons concern the specified boundary cycles and source
endpoints. They leave open other choices of transverse class.

\smallskip\noindent\emph{Horizontal nodes and the ambient boundary.}

On the ambient multi-scale space \cite{BCGGM} let $D_h$ be the
horizontal boundary. The pullback of the stable nodal class is
\[
       D_h+\sum_\Gamma \ell_\Gamma
                  \Big(\sum_{e\in E(\Gamma)}1/p_e\Big)D_\Gamma ,
\]
where the sum uses two-level boundary divisors, the $p_e$ are
prong numbers and $\ell_\Gamma$ is their least common multiple
\cite[Lemma~6.4]{CCM}. In particular the reduced ambient
boundary counts a two-level divisor once. To compare these
classes we may take a common graph with the multi-scale closure.

In the four-point example of Figure~\ref{fig:blocks} the generic cusp
degenerations have nonzero residues at every node. Over each
collision the two vertical edges have regular upper ends and
hence prong number one. Thus the coefficient two in the
stable nodal class becomes one for the reduced ambient class
and zero for the horizontal class. Exceptional curves over
points of $Z_N$ pair to zero with $\psi_i$ by
Lemma~\ref{target}. Consequently the stable nodal class, the
reduced ambient boundary and the horizontal boundary give the
respective area predictions $17,16,15$. The last agrees with
$K$, while the Hodge prediction remains $2$ in place of $7/4$.
Even using only the stable nonseparating boundary gives $17$.
Each collision edge is nonseparating since the remaining two
branch points keep the upper cover connected, and horizontal
nodes have nonzero residues.

On the restricted locus of Proposition~\ref{oratio} the
horizontal class alone gives too large a number. We can compute both ambient ratios by
looking only at divisors over curves in $Z_N$, since again
$\psi_P$ is pulled back from $Z_N$. At a general point of a
cusp component the branch marks are distinct in the smooth
group of the polygon. The invariant differential is nonzero
on each component and has nonzero residues at every node.
Its pullback has the same properties. Thus all these nodes
are horizontal. Over $D_X$ or $D_W$ a single pair collides
and we have the same two vertical edges as in Figure~\ref{fig:blocks}.
Over $D_G$ both pairs collide, but $\psi_P D_G=0$ at every
zero. Consequently, when paired with $\psi_P$ we can replace
the horizontal class by $\delta_Y-2D_X-2D_W$, and the reduced
ambient multi-scale boundary by $\delta_Y-D_X-D_W$.
By \eqref{spherecontacts} and the table in the proof of
Proposition~\ref{oratio}, the predictions are respectively
\[
                        18+6e_P,\qquad 18+8e_P .
\]
Both exceed $18$.

The cotangent class $\psi_P$ is nef. On the graph this follows
also from $2\psi_P=H_{\cT_P}$, since $h$ is nef and the sum
of sections pairs nonnegatively with every curve other than
its own components, on which $H_{\cT_P}$ has degree zero.
Nefness descends by the projection formula. Thus any effective
ambient boundary whose multi-scale pullback dominates $D_h$
coefficientwise gives at least the horizontal prediction, provided it is
$\mathbb Q$-Cartier where the pullback is taken. We do not
assume that an arbitrary Weil divisor on the incidence
compactification has this property.

\smallskip\noindent\emph{The boundary of the locus.}

On the normalization of the incidence closure of the orientation
family consider instead its own reduced boundary cycle, in
stack charts. Every boundary curve there parametrizes sources
with at least two nodes. Indeed the counts in the proof of
Lemma~\ref{sphere} give at least two after stabilization over
each one-edge sphere, and specialization cannot decrease that
number. Smooth six-point data give a smooth cover and the
torsion relation persists there. Each node has smoothing order
at least one on a transverse disk in a chart of the normalization.
The total nodal divisor therefore dominates twice this reduced
cycle, coefficient by coefficient on the normalization. This
is an inequality of Weil cycles. We intersect it with the nef
cotangent line, obtaining the upper bound
$(18+10e_P)/2<18$. The reduced cycle on the locus and the
pullback of an ambient boundary thus lead to different
comparisons. The correction in Theorem~\ref{correction} uses
the stable nodal class throughout.

\par\Needspace{18\baselineskip}
\section{Intersection numbers and dynamical invariants}\label{sec:single}

For the following two roots every collision gives the same
sample $q_t$. The mean over the full torsion grid distinguishes
the roots. Even the pairwise intersections of the seven
divisors below fail to determine that mean.
\begin{theorem}\label{tworoots}
There are two loci in $\HH_3(1^4)$ on whose labelled incidence
closures the intersection matrices of the seven divisors
$\xi,\lambda_Y,\delta_Y,\psi_1,\ldots,\psi_4$ agree.
Their respective pairs $(K,L)$ are
\[
                (123/8,57/32),\qquad (117/8,55/32).
\]
On either locus all four zeros give $(17,2)$ and $H_{\cT}$
gives $(15,7/4)$. Even on the parameter surface no linear
combination of $h$ and the individual collision sections with
nonzero denominator gives both true values.
\end{theorem}
\begin{proof}
Let $u$ be of exact order twelve and take, in order,
\[
             0,\quad u,\quad z,\quad z+3u,\qquad
             R=z+2u\quad\text{or}\quad R=z+8u .
\]
Both roots and all four simple collisions are already defined
at level twelve. We therefore use $N=12$.
The collision sections occur at $0,-3u,u,-2u$. Write $D$ for
their sum and $D_i$ for the sum of the two involving mark $i$.
With $V=V_{12}$, Proposition~\ref{nodes} and \eqref{RH} give
\begin{equation}\label{twelve}
 \delta_Y=V+2D,\qquad
 \lambda_Y=V/12+h/2+D/4,\qquad
 \psi_i=(h+D_i)/2,\qquad \xi=-h .
\end{equation}

To compute both kinds of invariants we need the mean in each
cusp, the four values at collisions and the sum of squared
successive differences. Let $j/12$ be the height of $u$ and
put $G_j(k)=24 f_c(k/12)$ for the first root. With
$x_l=(l+1/2)/12$, formula \eqref{winding} with $B=0$ gives
\[
 G_j(k)=24-\frac32\#\left\{0\le l<12:
 \sum_{b'\in(0,j,k,k+3j)}
              \lfloor x_l-b'/12\rfloor\ \text{is odd}\right\}.
\]
Here $l$ is integral and the sum counts repetitions.
For example, for $j=1$ the value is $21$ at $k=0,10,11$
and $18$ elsewhere. Negating $j$ reverses the indices $k$.
Count the residues $b'$ with $\gcd(j,b',12)=1$ and divide
by two at $j=0,6$ to obtain the cusp counts $n_j$ up to sign.
Thus $\sum_j n_j=48$ and $\ell=48$. Write
\[
 \overline G_j=\frac1{12}\sum_{k\bmod 12}G_j(k),\qquad
 s_j=\sum_{k\bmod 12}\bigl(G_j(k+1)-G_j(k)\bigr)^2 .
\]
\begin{center}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$j$&$n_j$&$\overline G_j$&$G_j(0)$&$G_j(-3j)$&$G_j(j)$&$G_j(-2j)$&$s_j$\\
\midrule
0 & 2 & 24 & 24 & 24 & 24 & 24 & 0\\
1 & 12 & 75/4 & 21 & 18 & 18 & 21 & 18\\
2 & 6 & 15 & 18 & 12 & 12 & 18 & 36\\
3 & 8 & 51/4 & 15 & 6 & 6 & 15 & 54\\
4 & 6 & 12 & 12 & 12 & 12 & 12 & 0\\
5 & 12 & 57/4 & 9 & 18 & 18 & 9 & 54\\
6 & 2 & 15 & 6 & 24 & 24 & 6 & 108\\
\bottomrule
\end{tabular}
\end{center}
For the second root $B$ changes by $-j$, so in the odd rows
we replace $G_j$ by $30-G_j$. By the periodic trapezoidal
rule in the proof of Theorem~\ref{correction}, the cusp-weighted
mean of $\overline G_j$ is $K$ in \eqref{flat}. It is $123/8$
for the first root and $117/8$ for the second. Equation
\eqref{EKZ} gives the stated values of $L$.

For either root each collision column has weighted mean $15$.
Thus $q_t=15$ and $VD_t=15\ell$ at every collision. Moreover
$V$ has coefficients $G_j(k)$ on the polygon, so
$V^2=-\sum_{j=0}^6 n_js_j=-1728$. Here we used the
intersection matrix of a cycle of rational curves, each of
self-intersection $-2$ since the entire fiber pairs to zero
with it. The change of root preserves all these squares. As
$hV=0$, \eqref{sect} and \eqref{twelve} now give identical
matrices on $Z_{12}$. For example,
$\delta_Y^2/\ell=188$, $\lambda_Y^2/\ell=3$ and
$\lambda_Y\delta_Y/\ell=24$.

The degree factors for the two images also agree. Integration
of the projective form recovers the torus up to isomorphism,
with origin the first branch point. The labels then recover
$u,z$, and the cover recovers its square root. For either
choice there are twelve completions of $u$ to a level basis
with prescribed pairing. Generically the elliptic curve has
only the two origin-preserving automorphisms $\pm1$, of which
only the identity fixes $u$. Every automorphism preserving
the labelled projective form descends by integration, so the
only remaining stabilizer is the deck group of order two in
both families. The two loci are distinct, and the projection
formula gives equality of the intersection numbers on their
closures. In the notation of Section~\ref{sec:collision},
the deck stabilizer is present on both $\mathcal G_{12}$ and
the image. Thus $\deg q=12$, whereas $\deg p=1/2$ since
$Z_{12}$ has trivial generic stabilizer. We divide the
normalized integrals on $Z_{12}$ by $\deg q/\deg p=24$.
For example, $\int_S\delta_Y^2=188\cdot48/24=376$.
In the order $\xi,\lambda_Y,\delta_Y,\psi_1,\ldots,\psi_4$
the common matrix on the two images is
\[
 \begin{pmatrix}
 0&-2&-16&-2&-2&-2&-2\\
 -2&6&48&4&4&4&4\\
 -16&48&376&34&34&34&34\\
 -2&4&34&1&2&3/2&3/2\\
 -2&4&34&2&1&3/2&3/2\\
 -2&4&34&3/2&3/2&1&2\\
 -2&4&34&3/2&3/2&2&1
 \end{pmatrix}.
\]

Finally \eqref{twelve} gives the claimed ratios at a zero
and for $H_{\cT}$. For any $A$ in the indicated span,
the first identity of \eqref{spliterror} requires
$\sum_{t\in\cT}(v_h-v_t)=0$ for both ratios to hold, since
each $\gamma_t=1$. All $\alpha_t=2$, so the second identity
would then give $K[A]=15$, different from either true value.
\end{proof}

For $A=H_{\cT}$ both rows of the following table satisfy
$12\Delta L-\Delta K=0$. Neither satisfies the cusp mean
condition of Proposition~\ref{test}.
\[
 \begin{array}{c|ccc}
 R & (K,L) & (K[A],L[A]) & (\Delta K,\Delta L)\\ \hline
 z+2u & (123/8,57/32)& (15,7/4)&(-3/8,-1/32)\\
 z+8u & (117/8,55/32)& (15,7/4)&(\phantom{-}3/8,\phantom{-}1/32)
 \end{array}
\]

The cotangent class at an original branch value pulls back
to twice the class at the corresponding zero, so the ratios
agree. The class $\Theta_N=\varphi_N^*\psi_2$ at the auxiliary
mark $Nz$ also samples the monodromy between collisions.
The grid class on $Z_{12}$ is the same for both roots.
Its pairings with the root-dependent cusp divisor distinguish
them, even though $q_t=15$ for both at every collision.

\subsection{An arbitrary number of distinct values}

We can fix the genus and zero orders and prescribe the size
of a finite collection. The common matrix may depend on that size.

\begin{proposition}\label{many}
\interlinepenalty=10000
For every positive integer $d$ there are $d$ loci in
$\HH_3(1^4)$ with the same intersection matrix as one another
for the seven indicated classes, and pairwise distinct values
of $K$ and of $L$.
\end{proposition}

\begin{proof}
Fix $d$ distinct odd integers $m\ge3$. We will choose a
single sufficiently large power of two $N$ for this finite
set. For now assume $N>1+\max m$, take $u$ of order $N$ and use
\[
           0,\quad u,\quad z,\quad z+mu,\qquad
           R=z+\tfrac{m+1}{2}u .
\]
As above there are four distinct simple collisions and $N$
choices of a complementary frame vector. Formula
\eqref{twelve} holds with $V=V_N$, and the ratio of stack degrees
is $\deg q/\deg p=N/(1/2)=2N$ for every $m$. We show that $VD_t$ for every collision
and $V^2$ are independent of $m$.

At a collision of two marks at $P$ remove their repeated
contribution and replace $R$ by $R-P$. This leaves the
parity in \eqref{winding} unchanged. Translating the new
root to zero, the two remaining marks are $Q,-Q$ for a
torsion point of exact order $e>2$, since they are distinct.
For height $x$ of $Q$ the fraction of circles changing sheets
is $2\|x\|$, where $\|x\|$ denotes distance to the nearest
integer. The cusp average is the average over points of
exact order $e$, since the full frame acts transitively on
these points and the distance is invariant under sign.
Over all $e^2$ torsion points the sum of the distances is
$e^2/4$ for even $e$. Subtracting the sum for $e/2$ gives
mean $1/4$ on the exact-order points, since $e\ge4$ is a
power of two. Thus $VD_t=15\ell$.

For the self-intersection put $a,b'$ equal to the heights of
$u,mu$ in $[0,1)$. As $y$ moves, the two endpoints $y,y+b'$
move past $0,a$. Away from crossings, the derivative of $f_c$
has absolute value
$3/2$ when the arc from $y$ to $y+b'$ contains just one of
$0,a$, and is zero otherwise. Indeed passing each mark toggles
the weight between $1$ and $1/4$, and the two moving jumps
add precisely in the first case. Coincident endpoints cancel.
The symmetric difference of the two arcs of length $b'$
ending at $0,a$ has length $2\min(\|a\|,\|b'\|)$. It follows
from the polygon intersection matrix and linearity on the grid
that
\[
 \frac{V^2}{\ell}=-48\,\av_c\int_0^1 f_c'(y)^2\,\dd y
        =-216\,\av_c\min(\|a\|,\|b'\|).
\]
Recall the periodic Bernoulli polynomial $B_2$ from
Section~\ref{sec:blocks}. Folding both
arguments into $[0,1/2]$ and expanding gives
\begin{equation}\label{min}
 \min(\|a\|,\|b'\|)=\tfrac16-B_2(a)-B_2(b')
                         +\tfrac12(B_2(a+b')+B_2(a-b')) .
\end{equation}
The sum of $B_2$ of the heights over all $e$-torsion points
is $1/6$ for every $e$, by summing squares. Subtracting the
contributions of proper divisors inductively shows that the
mean over the cusps vanishes for every nonzero point of $E[N]$.
All four arguments in \eqref{min} come from such points.
Hence $V^2=-36\ell$. The intersection matrices now agree
as in Theorem~\ref{tworoots}.

It remains to distinguish the flat means. For uniform independent
$v,y$ modulo one the two variables $v,v-y$ are independent and
uniform. Group the first two and last two terms of the floor
sum in \eqref{winding}, using the lift $ma$ for the last
translation. The mean sign of the sheet change is the product
of the mean signs of these pairs. The first changes sign on
an interval of length $a$ and the second on an interval of
length $\{ma\}$, with the additional sign $(-1)^{\lfloor ma\rfloor}$.
Thus
\[
 K=15+9\,\av_c F_m(a),\qquad
 F_m(x)=(-1)^{\lfloor mx\rfloor}(1-2x)(1-2\{mx\}).
\]
We define $F_m$ on $[0,1)$ and extend periodically.
For odd $m$ it is continuous and even. If $A_M$ is its mean
on the grid of denominator $M$, the mean over primitive rows
modulo $N$ is $(4A_N-A_{N/2})/3$, by exclusion of the even rows.
On substituting $x=(j+t)/m$ the $j$th interval contributes
$(-1)^j/(3m^2)$ to the integral. The integral is therefore
$1/(3m^2)$. We estimate the two grid errors together. Let $\nu$ be the
distributional second derivative of $F_m$ on $(0,1)$.
The smooth pieces have $|F_m''|=8m$. The derivative jumps at
$j/m$, $1\le j<m$, have absolute values $4m|1-2j/m|$.
Their sum is $2(m-1)^2$, so $\|\nu\|=2(m+1)^2$.

Put $b(x)=\{x\}(1-\{x\})/2$. On a mesh interval $[a,a+1/M]$
the trapezoidal rule minus the integral is the integral of
$(x-a)(a+1/M-x)/2$ against $\nu$, by integration by parts.
This kernel vanishes at both endpoints. Since $F_m(1)=F_m(0)$,
\[
 A_M-\int_0^1 F_m(x)\,\dd x=M^{-2}\int_{(0,1)} b(Mx)\,\dd\nu(x).
\]
Put $I=\int_0^1 F_m(x)\,\dd x$. The two kernels have the same
prefactor in $4(A_N-I)-(A_{N/2}-I)$. Since $0\le b\le 1/8$,
\[
 \left|K-15-\frac{3}{m^2}\right|
 =\frac{12}{N^2}\left|\int_{(0,1)}
 \big(b(Nx)-b(Nx/2)\big)\,\dd\nu(x)\right|
 \le\frac{3(m+1)^2}{N^2}.
\]
For $d>1$ let $\Delta$ be the smallest gap between the chosen
values of $3/m^2$. A common power of two $N>1+\max m$ with
$N^2>6(1+\max m)^2/\Delta$ separates all $d$ values of $K$.
Equation~\eqref{EKZ} then separates the values of $L$.
\end{proof}

The order $N^{-2}$ is attained for a fixed slope. Take $m=5$
and $N=4^j$ with $j\to\infty$. The continuous part of $\nu$
has piecewise constant density, so its integral against
$b(Nx)-b(Nx/2)$ is $O(N^{-1})$ by periodicity.
The four jumps of $F_5'$ are $12,-4,-4,12$. Since
$N\equiv\pm1\bmod 5$ and $N/2\equiv\pm2\bmod 5$, their
contribution gives
\[
 N^2\left(K-15-\frac{3}{25}\right)
 =12\cdot32\big(b(1/5)-b(2/5)\big)+O(N^{-1})
 =-\frac{384}{25}+O(N^{-1}).
\]

The level needed to distinguish the means can exceed the
level needed to keep the collisions distinct. For instance,
$m=7,9$ both give $K=483/32$ at $N=16$ and at $N=32$.
At $N=64$ the same grid sums give $30825/2048$ and
$30759/2048$, respectively.

\subsection{Sharp bounds for four branch values}

In the following four-point family the endpoint error is
bounded away from zero. To determine it we keep track of the root.
Take $0,U,z,z+W$, where $U,W,U+W,U-W$ are nonzero torsion points.
Write $R=z+\sigma$, with $2\sigma=U+W$, and put
$P=\sigma$, $P'=U-\sigma$. Then $2P=U+W$, $2P'=U-W$
and $P\ne\pm P'$. We work on the level defining the indicated root.

\par\Needspace{9\baselineskip}
\begin{proposition}\label{bounds}
For every such root,
\[
                         14\le K\le 78/5 .
\]
Equality on the left holds precisely when $P,P'$ form a basis of
$E[3]$. Equality on the right holds precisely when $\ord(P)=5$
and $P'=\pm2P$. At every zero the endpoint ratios are $17$ and $2$.
\end{proposition}
\begin{proof}
Remove the colliding pair and translate the remaining root to zero
as in the preceding proof. At $z=0,U-W$ the two remaining marks
are $\pm P'$, and at $z=-W,U$ they are $\pm P$. In either case
the order exceeds two. The cusp mean distance of the height
to the nearest integer is $1/4$ by
$\|x\|=1/4+B_2(2x)/2-2B_2(x)$ and the torsion average in
the preceding proof. Hence $V_ND_t=15\ell$ for each of the
four sections, giving the two ratios by \eqref{twelve}.

Choose $2Q=U$ and $Q'=\sigma-Q$, so $2Q'=W$. Increase the
level to include both points. On the finite probability
space of cusps write $s,t$ for the two heights
with a common sign choice at each cusp and put
\[
  X_0=1-4\|s\|,\quad Y_0=1-4\|t\|,\qquad
  x=\|s+t\|,\quad y=\|s-t\| .
\]
Fix the cusp, so that $s,t,x,y$ are fixed, and write
$\eta=\operatorname{ht}(z)$. The torus automorphism
$(v,\eta)\mapsto(v,v-\eta)$ has determinant $-1$ and
preserves Haar measure. Thus $v$ and $v-\eta$ are independent
and uniform modulo one. Choose real lifts with branch heights
$0,2s,\eta,\eta+2t$ and root height $\eta+s+t$,
so $B=0$ in \eqref{winding}. Integrating first at this cusp
and then averaging gives $K=15+9\,\mathbb E(X_0Y_0)$.
Indeed each pair contributes
the mean sign $(-1)^{\lfloor 2s\rfloor}(1-2\{2s\})=X_0$
or its counterpart for $t$. Each variable has second moment
$1/3$, since $X_0^2=1/3+4B_2(2s)$ and similarly for $Y_0$.

The points $\sigma$ and $U-\sigma$ have orders greater than
two, and their sum and difference are nonzero. Thus $x,y$
have mean $1/4$, and \eqref{min} gives means $1/6,1/3$
for their minimum and maximum. Folding $s,t$ into $[0,1/2]$
shows that
\[
 |X_0-Y_0|=4\min(x,y),\qquad |X_0+Y_0|=2-4\max(x,y).
\]
Squaring and taking means gives the two expressions
\[
 K=14+72\operatorname{Var}(\max(x,y))
  =16-72\operatorname{Var}(\min(x,y)).
\]
Some frame makes $\sigma$ horizontal, so the minimum is not
constant. For the lower equality the maximum must be identically
$1/3$. A point of order $e>3$ admits a frame in which its
height is $\lfloor e/2\rfloor/e>1/3$. Thus both orders must
be three. Dependent points can be made horizontal together.
Conversely for a basis of $E[3]$ at least one height is
nonzero modulo one at each cusp, so the maximum is always
$1/3$.

\smallskip\noindent\emph{An average over primitive rows.}
Put $F(x)=1-4\|x\|$ and $C=\E[F(s)F(t)]$, so the upper bound
amounts to $C\le1/15$. A common shift of $Q,Q'$ by a point of
order two does not affect their product of weights, since
$F(x+1/2)=-F(x)$. We shall first evaluate the correlation when
one half is three times the other, then prove strict inequality
in all remaining cases.

Write $\operatorname{ht}(T)$ for the height of a torsion point $T$.
We use all primitive rows of the level, including both signs.
This leaves the mean of $F(s)F(t)$ unchanged.
For a point of order $e$, the height has the distribution of the first
coordinate of a uniform primitive pair modulo $e$, divided by $e$.
Indeed the special linear group is transitive on primitive vectors, and
primitive rows reduce uniformly prime power by prime power. Thus for any
one-periodic $g$, inclusion and exclusion give
\begin{equation}\label{mean}
 \E g(\operatorname{ht}(T))=\frac{1}{J_2(e)}
 \sum_{b\mid e}\mu(e/b)b^2\left(\frac1b\sum_{j=0}^{b-1}g(j/b)\right),
 \qquad J_2(e)=e^2\prod_{\ell\mid e,\ \ell\ {\rm prime}}(1-\ell^{-2}).
\end{equation}
With $B_j$ denoting the periodic Bernoulli polynomials, the grid mean of
$B_j(x+t)$ is $b^{-j}B_j(bt)$ for $j=2,3$, by the multiplication formula.
In particular $\E B_2(\operatorname{ht}(T))=0$ for $T\ne0$.

\par\Needspace{6\baselineskip}\smallskip\noindent\emph{The triple relation.}
We prove $C\le1/15$. If one of $Q,Q'$ is $\pm3$ times the other,
we may arrange $Q'=3Q$ by exchange and sign. These operations preserve
$C$ and act on $P,P'$ by signs and exchange. Let $n=\ord(U)$.
Since $U,3U,4U,2U$ are nonzero, $n\ge5$. Put $u=\operatorname{ht}(U)$. The function
$F(u/2)F(3u/2)$ is one-periodic. Expanding on the three intervals
cut out by $1/3,2/3$ gives
\[
 \begin{aligned}
 F(u/2)F(3u/2)={}&\tfrac1{27}+10B_2(u)-\tfrac23B_2(3u)\\
 &+8\bigl(B_3(u-1/3)-B_3(u+1/3)\bigr).
 \end{aligned}
\]
Indeed the left side is $(1-2u)$ times $1-6u$, $6u-3$ and
$5-6u$ on these intervals, respectively. The quadratic terms
in the Bernoulli expansion have mean zero. Write $\chi_3(b)=0,1,-1$
according as $b$ is $0,1,2$ modulo three. Since
$B_3(b/3)=\chi_3(b)/27$, formula \eqref{mean} yields
\begin{equation}\label{triple}
 C=\frac1{27}-\frac{16}{27J_2(n)}
                  \sum_{b\mid n}\frac{\mu(n/b)\chi_3(b)}b .
\end{equation}
The sum in absolute value is at most
$n^{-1}\prod_{\ell\mid n,\ \ell\ {\rm prime}}(1+\ell)$.
After division by $J_2(n)$ this is at most $1/(n\varphi(n))$,
since the product of the distinct prime divisors is at most $n$.
For $n\ge7$ we have $\varphi(n)\ge4$, so $C<1/15$.
Equation~\eqref{triple} gives $C=0$ at $n=6$ and $C=1/15$ at $n=5$.

In the equality case $P=2U$ and $P'=-U=2P$. The condition
$\ord(P)=5$, $P'=\pm2P$ is invariant under signs and exchange,
since $2^2=-1\bmod 5$. Conversely, after exchanging $P,P'$ if
necessary, let $P'=2P$ with $P$ of order five. Then $2Q=3P$,
so $4Q=P$ and $Q'=3Q$, giving equality.

\smallskip\noindent\emph{The remaining relations.}
Assume henceforth that neither half is $\pm3$ times the other.
For $e\ge1$ put $c(e)=\mu(e)/J_2(e)$. Apply \eqref{mean} to the
first Fourier character. Its mean at a point of order $e$ is $c(e)$.
For $e>1$ a positive value requires a squarefree product of an even
number of primes. Hence $c(e)\le1/24$, with $c(6)=1/24$.
For $e\ne1,6$ we have $c(e)\le1/72$, and for odd $e>1$
we have $c(e)\le1/192$.

The absolutely convergent series
$F(x)=\sum_{j\ {\rm odd}}4e^{2\pi ijx}/(\pi^2j^2)$ follows by
integrating on the two half intervals. Thus $C$ is a weighted
average of $c(\ord(jQ+kQ'))$ with weights
$16/(\pi^4j^2k^2)$ for signed odd $j,k$. The weights sum to one.
Let $\mathcal W$ be the weight of the zero relations $jQ+kQ'=0$.
Set $B=32/\pi^4$, $e=\ord(P)$, $f=\ord(P')$, and $s_0=c(e)+c(f)$.
Keeping the four terms $|j|=|k|=1$ gives
\begin{equation}\label{principal}
 C\le\frac1{24}-B\left(\frac1{12}-s_0\right)+\frac{23}{24}\mathcal W .
\end{equation}
If both $e,f$ are twice odd integers, $\mathcal W=0$.
Indeed $jQ+kQ'=\frac{j+k}{2}P+\frac{j-k}{2}P'$ has coefficients
of opposite parity. Multiplication by $\operatorname{lcm}(e,f)/2$
sends $P,P'$ to nonzero points of order two, so the sum cannot vanish.
In this case $C\le1/24$.

If neither half is an odd multiple of the other, any zero relation
has $|j|,|k|\ge3$, giving $\mathcal W\le(1-8/\pi^2)^2$.
Otherwise arrange $Q'=dQ$ for odd $d$. Put $n=\ord(2Q)$.
We may assume $\ord(Q)=2n$, adding the same nonzero two-torsion
point to both halves if $\ord(Q)$ is odd. This preserves all odd
relations. Up to sign take $1\le d\le n$. None of $d,d-1,d+1$ is divisible by $n$,
since $W,2P',2P$ are nonzero. Also $d\ne3$ and $3d\not\equiv\pm1\bmod 2n$.
Thus $5\le d\le n-2$ and $n\ge9$, since $d=5$ is excluded at $n=7,8$.
If $d$ is invertible, the least absolute value of an inverse is also
at least five. Moreover $n=\operatorname{lcm}(e,f)$, since $P,P'$
are multiples of $2Q$ and sum to $2Q$.

\par\Needspace{6\baselineskip}\smallskip\noindent\emph{Bounding the weight of zero relations.}
For $0<a\le n$ put $S_n(a)=\sum_{l\in\Z}(a+2nl)^{-2}$.
It decreases with $a$ by pairing indices $l$ and $-l-1$ for $l\ge0$.
For $1\le a\le5$, pairing $l$ and $-l$ instead gives
\[
 S_n(a)-a^{-2}
 \le\frac{\pi^2}{12n^2}\frac{1+(5/18)^2}{(1-(5/18)^2)^2}
 <\frac{21}{20n^2}=:\varepsilon_n .
\]
Indeed the paired summand is $2(2nl)^{-2}(1+z^2)/(1-z^2)^2$
with $z=a/(2nl)$.

Pair opposite frequencies and take $k>0$. Each weight is now
$B/(j^2k^2)$ and the congruence is $j+dk\equiv0\bmod 2n$.
Terms with $k=1$ have total weight at most $BS_n(5)$. The same
holds for $|j|=1$ by exchanging the variables and allowing both
signs of $k$ with $j=1$. This group is empty if $d$ is not
invertible. For $k\ge3$ fixed and $|j|\ge3$, the reciprocal squares
in $j$ sum to at most $1/9+\varepsilon_n$. The nearest representative
has absolute value at least three, or it has absolute value one
and is omitted. In the latter case only the tail remains.
Consequently, with $A=\pi^2/8$,
\[
 \mathcal W\le B\left(\frac2{25}+\frac{A-1}{9}+(A+1)\varepsilon_n\right).
\]

Recall that we have already excluded the case where both $e$ and $f$
are twice odd integers. For $b\le n$ in the cyclic case, and for any
$b>0$ in the other case, the two estimates give $\mathcal W/B\le H(b)$, where
\[
 H(b)=\max\left\{\frac{(\pi^2-8)^2}{32},\,
 \frac2{25}+\frac{A-1}{9}+\frac{21(A+1)}{20b^2}\right\}.
\]
When one order is six, say $e=6$, the cyclic case has $6\mid n$,
so $n\ge12$. If also $c(f)>0$, then $f$ is odd, since a multiple of
four has zero M\"obius function. Thus $f\ge15$ and $n\ge30$.

By \eqref{principal}, it suffices to show that
\[
 s_0+\frac{23}{24}H(b)<\frac1{12}+\frac{\pi^4}{1280}.
\]
The right side is greater than $159/1000$ since $\pi>3.14$.
Both entries of the maximum increase with $\pi$. Substitution of
$22/7$ for $\pi$ gives the following rational upper bounds.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Condition & $b$ & Bound for $s_0$ & Bound for $s_0+23H(b)/24$\\
\midrule
$e,f\ne 6$ & 9 & $1/36$ & $332753/2116800$\\
$e=6,\ c(f)\le0$ & 12 & $1/24$ & $5383093/33868800$\\
$e=6,\ c(f)>0$ & 30 & $1/24+1/192$ & $70277/460992$\\
\bottomrule
\end{tabular}
\end{center}
All three fractions are less than $159/1000$. This proves strict
inequality in the absence of a triple relation.
\end{proof}

Since $12L-K=6$ and every endpoint gives $(17,2)$, we obtain
\[
  \frac75\le K[\psi_i]-K\le3,\qquad
  \frac15\le L[\psi_i]-L\le\frac13 .
\]
Both lower errors occur for $U=3P$, $W=-P$, $\sigma=P$ with
$P$ of order five. Both upper errors occur for $U=P+P'$,
$W=P-P'$, $\sigma=P$ with $P,P'$ a basis of $E[3]$.

\clearpage
\begingroup
\linespread{1.00}\fontsize{10pt}{12pt}\selectfont

\endgroup

\end{document}